\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-> eufb10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Inverse histories and critical values of nonlinear Mahler equations}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newtheorem{question}[lemma]{Question}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\dist}{\operatorname{dist}}

\begin{document}
\title{Inverse histories and critical values of nonlinear Mahler equations}
\author{Sean Litsey}
\date{December 29, 2026}

\begin{abstract}
Let $P(z,T)\in\Qbar[z,T]$ be monic of degree $t\ge2$ in $T$, and let $d\ge2$. A
solution of $H(z)=P(z,H(z^d))$ is determined by a backward orbit of
$p=P(0,\cdot)$, its center history, and its values at the points $\alpha^{d^i}$
form a marked history. We classify the algebraic families of solutions for all
$d$ and $t$. Outside a global polynomial translation there are at most $t-1$ of
them, all periodic and polynomial. For $d>t^6$, a family with an algebraic center
and an algebraic marked value at one algebraic mark is on this list. For $p=T^t$
the endpoint set contains no other algebraic curves, and it meets every other
curve in a set of Hausdorff dimension zero. At the zero history the marked value
becomes an entire function of $\log u_0$. Its critical values are explicit
algebraic numbers that accumulate only at the normalized value $F(\alpha)$, and
for additive laws local inverse monodromy at $F(\alpha)$ selects the normalized
history. The positions of the critical values determine two further numbers
$K(\alpha)$ and $A(\alpha)$, and at least two of $F(\alpha),K(\alpha),A(\alpha)$
are algebraically independent for $F(z)=z+F(z^7)^4$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The results}
In Mahler's method a function satisfies an equation that gives $f(z^d)$ as a
rational function of $z$ and $f(z)$. Then the values along the orbit
$\alpha,\alpha^d,\alpha^{d^2},\dots$ are rational functions of the value at
$\alpha$. This paper studies the other orientation,
\[
  H(z)=P\bigl(z,H(z^d)\bigr),
\]
where $P(z,T)\in\Qbar[z,T]$ is monic of degree $t\ge2$ in $T$ and $d\ge2$. Put
$p(T)=P(0,T)$. A solution is no longer determined by its constant term. Setting
$z=0$ shows that the constant terms $u_i=H_i(0)$ of a chain of solutions
$H_i(z)=P(z,H_{i+1}(z^d))$ form a backward orbit $u_i=p(u_{i+1})$ of $p$, which
we call a \emph{center history}. Conversely, every center history determines a
unique chain of holomorphic functions on the unit disc
(Proposition~\ref{his:prop:interp}). Fix a complex number $\alpha$ with
$0<|\alpha|<1$ and put $x_i=\alpha^{d^i}$. The values $y_i=H_i(x_i)$ form a
\emph{marked history}, $y_i=P(x_i,y_{i+1})$, and every marked history arises from
exactly one center history. We write $\cP_0$ and $\cP_\alpha$ for the two sets of
histories, $\Phi_\alpha:\cP_0\to\cP_\alpha$ for this bijection, and, for
algebraic $\alpha$, $\cA_0$ and $\cA_\alpha$ for the histories whose first entry
is algebraic.

The questions are when such a family is algebraic, and what its arithmetic is at
the two ends. The answers form one chain. A special role is played by the
\emph{translation case}, in which there is $B\in\Qbar[z]$ with $B(0)=0$ and
\begin{equation}\tag{T}
  P\bigl(z,T+B(z^d)\bigr)=p(T)+B(z).
\end{equation}
Write $P=T^t+\sum_{j<t}p_j(z)T^j$ and
$C=\lfloor\max(\{0\}\cup\{\deg p_j/(d(t-j)):p_j\ne0\})\rfloor$.

\begin{maintheorem}\label{thm:A}
Let $\cE$ be the set of center histories $u\in\cP_0$, with arbitrary complex
entries, whose first function $H_0$ is algebraic over $\C(z)$. Exactly one of the
following holds.
\begin{enumerate}
\item \textup{(T)} holds. Then $H_i=u_i+B$ for every history, and $\cE=\cP_0$.
\item \textup{(T)} fails. Then $\cE$ has at most $t-1$ elements, each phase of a
cycle counted as one history. They are algebraic and periodic. If
$\cE\ne\varnothing$, there is one polynomial $B$ with $B(0)=0$ such that
$H_i=u_i+B$ for every $u\in\cE$, and $\cE$ is exactly the set of periodic
histories with all entries in
$S_B=\{c\in\Qbar:P(z,c+B(z^d))=p(c)+B(z)\}$.
\end{enumerate}
In case (2) every $H_i$ of a history in $\cE$ is a polynomial with algebraic
coefficients, so $\Phi_\alpha(\cE)\subset\cA_\alpha$ for every algebraic
$\alpha$. Moreover:
\begin{enumerate}
\item[(a)] The only candidate for \textup{(T)} is given by
$tB(z^d)=[T^{t-1}](p(T)-P(z,T))$. In case (2) every polynomial family on a cycle
has degree at most $C$, and $\cE$ is computed by testing the cycles of $p$ of
length at most $t-1$.
\item[(b)] For every monic $p$ and every union $S$ of cycles of $p$ with
$|S|<t$, the law $P=p(T)+z\prod_{c\in S}(T-c)$ has $\cE=S$. The bound $t-1$ is
attained for $p=T^t$.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:A} needs no relation between $d$ and $t$. The next theorem
imposes algebraicity at both ends of one family.

\begin{maintheorem}\label{thm:B}
Let $d>t^6$. For every algebraic $\alpha$ with $0<|\alpha|<1$,
\[
  \cA_0\cap\Phi_\alpha^{-1}(\cA_\alpha)=\cE\cap\cA_0.
\]
\end{maintheorem}

So a family with an algebraic center that takes an algebraic value at one
nonzero algebraic mark is polynomial, and it is algebraic at every algebraic
mark of the disc. No bound on the period, the fields or the degrees of the
centers is assumed. Section~\ref{sec:arithmetic} draws three consequences outside
the translation case. The algebraic points of the set of endpoint pairs
$(u_0,y_0)$ are the at most $t-1$ pairs coming from $\cE$
(Corollary~\ref{ari:cor:pairs}). Changing the history while keeping the law, the
center and any finite number of Taylor coefficients makes the marked value
transcendental, and the same holds with the roles of the two ends exchanged
(Corollary~\ref{ari:cor:switch}). Finally, one algebraic line
$y_0-c=s(u_0-c)$ selects a unique history in a disc of escaping centers, and
both of its ends are transcendental with exactly that relation between them
(Corollary~\ref{ari:cor:line}).

The geometric form of the question lets the history change from point to point.
For $p=T^t$ the \emph{endpoint set} is
\[
  \cT=\{(x,u,y)\in\C^3:0<|x|<1,\ u=u_0,\ y=H_0(x)\ \text{for some center history}\}.
\]

\begin{maintheorem}\label{thm:C}
Let $p=T^t$. If \textup{(T)} holds, $\cT$ is the surface $y=u+B(x)$. Otherwise
the only irreducible complex algebraic curves with a relatively open arc in
$\cT$ are the curves $u=c$, $y=c+B(x)$, where $c$ is the first entry of a history
in $\cE$. There are at most $t-1$ of them, and each lies in $\cT$ over the
punctured disc. Every other irreducible complex algebraic curve, with arbitrary
complex coefficients, meets $\cT$ in a set of Hausdorff dimension $0$.
\end{maintheorem}

There is no condition relating $d$ and $t$. The theorem asserts neither
discreteness nor finiteness of the intersections. Corollaries~\ref{cur:cor:trdeg}
and~\ref{cur:cor:match} give transcendence degree at least two for analytic
families of triples off the listed curves, and functional transcendence of the
solutions selected by a line.

Next we let the center history degenerate to the zero history. Let $p=T^t$ and
let $F$ be the normalized solution, $F(z)=P(z,F(z^d))$ with $F(0)=0$. For roots
of unity $\eta_0=1$, $\eta_{j+1}^t=\eta_j$, the histories $u_j(s)=\eta_je^{s/t^j}$
have marked values $h(s)$, an entire function of $s$, which we call a
\emph{logarithmic leaf}. Put $P_j(T)=P(x_j,T)$ and
$Q_n=P_0\circ\dots\circ P_{n-1}$.

\begin{maintheorem}\label{thm:D}
\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}%
Let $p=T^t$ and $0<|\alpha|<1$. Every leaf satisfies $h(s)\to F(\alpha)$ as
$\Re s\to-\infty$, $e^{-s}h(s)\to1$ as $\Re s\to+\infty$, and
$|h(s)|\le C\max(1,e^{\Re s})$, uniformly in the labels.
\begin{enumerate}
\item $F(\alpha)$ is the only finite asymptotic value of $h$. If \textup{(T)}
holds, $h=F(\alpha)+e^s$.
\end{enumerate}
Suppose that \textup{(T)} fails.
\begin{enumerate}
\setcounter{enumi}{1}
\item Every leaf and each of its tails takes every complex value infinitely often.
\item The critical values of every leaf are exactly the elements of
\[
  \cB=\bigcup_{j\ge0}Q_{j+1}(\Crit P_j),
\]
independently of the labels. They are algebraic when $\alpha$ is algebraic.
The set $\cB$ is infinite and $F(\alpha)$ is its unique accumulation point.
\item On each leaf there are nonzero centers $e^s\to0$ with $h(s)=F(\alpha)$
exactly, whose marked prefixes equal the normalized one through arbitrarily
large depth.
\item Let $m<t$ be the least index with $b_m\ne0$ in
$P(z,F(z^d)+W)-F(z)=\sum_kb_k(z)W^k$, and $\beta=\log(dm)/\log(dt)$. For
$\lambda\in(0,1)$ outside a countable set and
$R_N=\lambda\log(1/|\alpha|)(dt)^N$ there are $C>c>0$ with
\[
  \exp(-CR_N^\beta)\le|h(s)-F(\alpha)|\le\exp(-cR_N^\beta)
  \quad\text{on}\quad\Re s=-R_N,
\]
uniformly in the leaves and in $\Im s$, for large $N$. If $m>1$, then $F$ is a
polynomial.
\end{enumerate}
\end{maintheorem}

The lower bound in (v) holds on a sequence of radii only, which is compatible
with the exact returns in (iv). The returns need not occur at algebraic centers.

\begin{maintheorem}\label{thm:E}
\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}%
Let $p=T^t$, let \textup{(T)} fail, let $h$ be a logarithmic leaf at $\alpha$,
and $S=\{F(\alpha)\}\cup\cB$.
\begin{enumerate}
\item Every local inverse of $h$ at a point $y_*\notin S$ continues along every
path in $\C\setminus S$. For each $n$ the map $h^{-1}(y_*)\to Q_n^{-1}(y_*)$,
$s\mapsto y_n(s)$, is surjective and intertwines continuation. Every monodromy
permutation of $Q_n$ is attained, and the action on the rooted tree of marked
prefixes is faithful.
\item Let $P=T^t+R(z)$ with $R\in\Qbar[z]$, $R(0)=0$, let $0<\alpha<1$ and
$R(x_j)>0$ for all $j$. The numbers $b_j=Q_{j+1}(0)$ increase to $F(\alpha)$. Let
$N\ge1$ and $F(\alpha)-b_N<\delta<F(\alpha)-b_{N-1}$. The positive circuit of the
circle of radius $\delta$ about $F(\alpha)$, based on the real axis, fixes every
subtree at depth $N$ except the one below the normalized prefix
$(F(x_1),\dots,F(x_N))$, and acts on that subtree by a single cycle of length
$t^k$ at every further depth $k$. The local monodromy group on that subtree
through $k$ levels is the iterated wreath product of $k$ copies of $C_t$. As
$N\to\infty$ the nested supports select the normalized history, which no finite
$s$ realizes.
\end{enumerate}
\end{maintheorem}

The monodromy data in Theorem~\ref{thm:E} are the same for the law $z+T^t$, whose
normalized solution is transcendental, and for $z-z^{dt}+T^t$, whose normalized
solution is $F=z$ (Example~\ref{mon:ex:matched}). The positions of the critical
values distinguish them. Let $P=T^t+R(z)$ as in Theorem~\ref{thm:E}(ii), with
$\alpha$ algebraic, and let $C_{i,n}=P_i\circ\dots\circ P_{n-1}(0)$ be the
positions. Put $\rho=\log_dt$ and $\theta=\rho/(1+\rho)$.

\begin{maintheorem}\label{thm:F}
\textup{(F1)} Let $R(z)=zg(z)$ with $g\in\Qbar[z]$, $g=1+O(z^{dt-1})$ and
$g(x_j)>0$ for all $j$. Put $U=F/z$, $c_n=C_{0,n}/\alpha$,
$l_j=t^j\alpha^{(dt-1)(d^j-1)/(d-1)}$, $c=(t-1)/2$ and
$K(z)=\prod_{j\ge1}U(z^{d^j})^{t-1}$. Then
\[
  K(\alpha)=\lim_n\frac{t(c_{n+1}-c_n)}{l_n},\qquad
  cA(\alpha)=\lim_n\Bigl(\frac{K(\alpha)}{c_{n+1}-c_n}-\frac t{l_n}
  -c\sum_{j=1}^{n-1}\frac1{l_j}\Bigr),
\]
where $A(z)=\sum_{j\ge1}(K(z^{d^j})/U(z^{d^j})-1)/l_j(z)$ and
$l_j(z)=t^jz^{(dt-1)(d^j-1)/(d-1)}$.
\begin{enumerate}
\item[(a)] If $F$ is not a polynomial, then $U$, $K$, $A$ are algebraically
independent over $\C(z)$.
\item[(b)] If $F$ is not a polynomial and
$s=\trdeg_{\Qbar}\Qbar(F(\alpha),K(\alpha),A(\alpha))$, then
$3-s\le\rho(1+3\theta)$. Hence $s\ge2$ when $4\rho^2-\rho-2<0$, in particular for
$(d,t)=(7,4)$: if $F(\alpha)$ is algebraic, then $K(\alpha)$ and $A(\alpha)$
are algebraically independent. For $d=t=2$, $s\ge1$. If $2\rho^2<1$, for
instance for $(d,t)=(8,4)$, then $s=3$.
\end{enumerate}
\textup{(F2)} Let $R$ have lowest term $r_0z^\ell$, let $B\in\Qbar[z]$ have the
same lowest term with $B(x_i)\ne0$ for all $i$, and $U=F/B$. The positions
$C_{0,n}$ determine the array $C_{i,n}$, and the limits $M_i[B]$ of
\eqref{pos:eq:M} equal $\prod_{j>i}U(x_j)^{t-1}$. For periodic nonnegative integer
weights $w$ put $D_w(z)=\prod_{j\ge1}U(z^{d^j})^{w_j}$, so that the weighted
product of the ratios $M_{j-1}[B]/M_j[B]$ equals $D_w(\alpha)^{t-1}$. Suppose
$F$ is not a polynomial.
\begin{enumerate}
\item[(a)] For linearly independent $w_1,\dots,w_k$ the functions
$F,D_{w_1},\dots,D_{w_k}$ are algebraically independent over $\C(z)$.
\item[(b)] $\trdeg_{\Qbar}\Qbar(F(\alpha),D_{w_1}(\alpha),\dots,D_{w_k}(\alpha))
\ge r-\rho(1+r\theta)$ with $r=k+1$.
\item[(c)] For the indicators of the $k$ residue classes modulo $k$, the products
alone have transcendence degree at least $(k+1)(1-\rho^2/(1+\rho))-\rho-1$, which
is $(k-3)/2$ for $d=t=2$.
\item[(d)] If $\rho<(1+\sqrt5)/2$, then $F$, now arbitrary in this class, is a
polynomial if and only if some admissible $B$ gives finite transcendence degree
to the field generated by all periodic products at $\alpha$.
\item[(e)] If $\rho<1$ and $F(\alpha)$ is algebraic, every nonempty periodic
product $D_w(\alpha)$ is transcendental. If $\rho=1$ and $F(\alpha)$ is
algebraic, one of the products over the even and over the odd indices is
transcendental.
\end{enumerate}
\end{maintheorem}

The estimates do not say that an algebraic $F(\alpha)$ makes $K(\alpha)$ or
$A(\alpha)$ algebraic. Section~\ref{sec:questions} lists three open questions.

\subsection{Background}
The classical theory concerns equations of the form $f(z^d)=R(z,f(z))$, and
their analogues $f(z^p)=P(f(z))$ with constant coefficients. Equations that are
polynomial in $f(z^d)$ form a special case of a problem posed by Mahler
\cite{Mahler69}. Kubota \cite{Kubota77} and Nishioka \cite{Nishioka90acta,Nishioka96}
developed the algebraic independence theory and its
zero estimates, Töpfer \cite{Topfer95acta,Topfer98} extended it to generalized
equations, and Greuel \cite{Greuel} treated implicit equations. Nishioka \cite{Nishioka82} and Becker \cite{Becker93} proved the
transcendence of one value of a normalized solution of an equation polynomial
in the deeper iterate, such as $G(z)=z+G(z^d)^t$, for $d>t^2$. Becker
and Bergweiler studied the transcendence of local conjugacies and of their values
\cite{BB93} and their hypertranscendence \cite{BB95}. Zannier
\cite{Zannier98} studied the equation relating a Laurent series $f(x)$ to
$f(x^m)$. Adamczewski's survey \cite{Adamczewski19} describes the current state
of the method. These works treat one normalized solution at a time. Here a solution is a whole
history, and all histories of one law are considered together.

The companion paper \cite{MT} proves, for equations of the present orientation
with a fixed normalized center, that one value $G(\alpha)$ is transcendental for
$d>t^{\sqrt2}$ \cite[Theorem~1.2]{MT}, that all derivatives of
$G(z)=z+G(z^d)^t$ are algebraically independent at algebraic points for
$d>t^{\sqrt2}$ \cite[Theorem~1.1]{MT}, and the full independence theorem for
triangular systems \cite[Theorem~2.18]{MT}. Theorem~\ref{thm:B} lets the center history vary
freely, imposes algebraicity at both ends, and needs no normalization. We know of
no earlier statement about two algebraic ends of one history.

The classification of invariant curves and varieties of split polynomial maps
is due to Medvedev and Scanlon \cite{MedvedevScanlon14}, with refinements for
skew-invariant curves by Medvedev, Nguyen and Scanlon \cite{MNS} and for
semiconjugacies by Pakovich \cite{Pakovich}. Nguyen \cite{Nguyen13,Nguyen21} and
Xie \cite{Xie22} study algebraic independence and transcendence in polynomial
dynamics, Saleh \cite{Saleh26} the bialgebraic geometry of Böttcher coordinates,
and the author \cite{Litsey05010,Litsey04497} Ax--Schanuel statements and
transcendence measures for Böttcher coordinates and their inverses. All of these
concern maps whose fibers do not depend on the input. Remark~\ref{alg:rem:mns}
compares Theorem~\ref{thm:A} with the skew-twist curves of \cite{MNS}. We know of
no classification of algebraic histories, and no Hausdorff dimension statement
for an endpoint set, in this literature.

The singular values of an entire function, the closure of its critical and
asymptotic values, control its inverse branches \cite{EremenkoLyubich92}.
Theorems~\ref{thm:D} and~\ref{thm:E} compute them for the logarithmic leaves.
Iterated monodromy groups and arboreal representations of autonomous polynomials
are treated by Nekrashevych \cite{Nekrashevych05}, Pink \cite{Pink13} and in
Jones's survey \cite{Jones13}. Theorem~\ref{thm:E} concerns nonautonomous
histories and loops about an asymptotic value. For the arithmetic of
Theorem~\ref{thm:F} the tools are those of \cite{MT}, with Töpfer, Nishioka and
Zorin \cite{Topfer98,Nishioka90acta,Zorin13} as background. Sadahiro
\cite{Sadahiro} recovers a tail coefficient from critical-value gaps for a
different sequence of positions, without arithmetic.

\subsection{What is needed beyond the existing methods}
The Mahler method transports a relation along the orbit $\alpha^{d^n}$ and
compares it with the Taylor expansion of the functions at $0$. For a family of
histories both sides move. The Taylor coefficients of $H_n$ depend on the
unknown tail of the center history, and the value $y_n$ depends on the chosen
inverse branches. Neither is controlled by a fixed number field. The geometric
statements need a mechanism that sees all histories at once, including those
that change from point to point. The critical-value statements need an entire
function attached to the degenerate history, and the arithmetic of
Theorem~\ref{thm:F} needs functions of the input that are visible at one mark
and that the monodromy does not determine.

\subsection{The new ideas}
\begin{enumerate}
\item The interpolation of Proposition~\ref{his:prop:interp} pairs whole
histories at the center and at the mark, so arithmetic conditions can be imposed
at both ends of one analytic family.
\item An algebraic family is polynomial by bounds at every place, averaged over
the complex embeddings by Parseval's identity and the product formula. No bound
on the fields of the centers is needed.
\item A Siegel lemma keeps the terminal center as a variable, so one auxiliary
polynomial serves every possible tail of the center history. An exact contact
identity holds on consecutive levels: the product over the $d$ rotations of a
curve, transported by the law, has the same order of contact one level down. A
resultant then forces a nonincreasing sequence of contact orders.
\item The number of paired prefixes in a fiber of the transport is
subexponential, by the first varying coefficient of the universal family. This
gives a winding obstruction for curves.
\item In the universal family, the order at which the exponents of the center
first acquire a further power of a prime dividing $t$ in their denominators is
multiplied by $d$ at each step. One valuation at that prime reads this growth in
the Taylor coefficients of a moving center, and a Vandermonde argument excludes
cancellation for arbitrary complex constants.
\item The logarithmic leaf makes the marked value an entire function of
$\log u_0$. Its critical values are given by the finite polynomials
$Q_{j+1}(\Crit P_j)$, it returns exactly to $F(\alpha)$, and its rate of
approach comes from the two extreme Newton slopes of the recentered law.
\item Finite remainders of divergent sums of reciprocal gaps, and periodic
products of measured ratios, are new functions of the input. The moving critical
positions make them algebraically independent, and a rank estimate at one mark,
in which the level degree is paid once, evaluates them.
\end{enumerate}

\subsection{Organization and notation}
Section~\ref{sec:histories} constructs the families. Section~\ref{sec:algebraic}
proves Theorem~\ref{thm:A} and Section~\ref{sec:arithmetic} proves
Theorem~\ref{thm:B} and its corollaries. Section~\ref{sec:fibers} counts the
prefixes in a fiber, Section~\ref{sec:curves} proves Theorem~\ref{thm:C}, and
Section~\ref{sec:unit} proves the local case it needs.
Sections~\ref{sec:center} and~\ref{sec:monodromy} prove Theorems~\ref{thm:D}
and~\ref{thm:E}. Section~\ref{sec:rank} proves the rank estimate at one mark,
and Section~\ref{sec:positions} proves Theorem~\ref{thm:F}.
Section~\ref{sec:questions} states open questions.

Throughout, $d,t\ge2$, $\rho=\log_dt$, $\theta=\rho/(1+\rho)$, $x_j=\alpha^{d^j}$,
$P_j(T)=P(x_j,T)$, $Q_{i,n}=P_i\circ\dots\circ P_{n-1}$ and $Q_n=Q_{0,n}$. The
letter $h$ denotes the absolute logarithmic Weil height in
Sections~\ref{sec:arithmetic}, \ref{sec:rank} and~\ref{sec:positions}, and a
logarithmic leaf in Sections~\ref{sec:center} and~\ref{sec:monodromy}. The letter
$s$ is the slope of a line in Section~\ref{sec:arithmetic}, a local parameter in
Section~\ref{sec:unit}, the logarithmic parameter in Sections~\ref{sec:center}
and~\ref{sec:monodromy}, and a transcendence degree in Sections~\ref{sec:rank}
and~\ref{sec:positions}.
\section{Histories and their interpolation}\label{sec:histories}

This section fixes the setting and proves that the center histories and the
marked histories of a monic law are paired by one analytic family. Everything
here holds for an arbitrary complex mark in the punctured unit disc.

\subsection{Laws and histories}
Throughout, $d\ge 2$ and $t\ge2$ are integers and
\[
  P(z,T)=T^t+\sum_{j<t}p_j(z)T^j\in\Qbar[z,T]
\]
is monic of degree $t$ in $T$. We call $P$ a \emph{law} and put $p(T)=P(0,T)$.
For a complex number $\alpha$ with $0<|\alpha|<1$ we write $x_j=\alpha^{d^j}$,
\[
  P_j(T)=P(x_j,T),\qquad Q_{i,n}=P_i\circ P_{i+1}\circ\cdots\circ P_{n-1}
  \quad(i\le n),\qquad Q_n=Q_{0,n},
\]
with $Q_{i,i}$ the identity. A \emph{center history} is a sequence
$u=(u_i)_{i\ge0}$ of complex numbers with $u_i=p(u_{i+1})$ for all $i$, and a
\emph{marked history} at $\alpha$ is a sequence $y=(y_i)_{i\ge0}$ with
$y_i=P(x_i,y_{i+1})=P_i(y_{i+1})$. We write $\cP_0$ and
$\cP_\alpha$ for the two sets of histories, with the topology induced from the
product topology of $\C^{\mathbb N}$. When $\alpha$ is algebraic, $\cA_0$ and
$\cA_\alpha$ denote the histories whose first entry $u_0$, respectively $y_0$, is
algebraic.

If $y_0$ is algebraic, then so is every $y_i$, because $y_{i+1}$ is a root of the
monic polynomial $P(x_i,T)-y_i$ with algebraic coefficients. Conversely $y_0$ is
a polynomial in $y_i$. The same holds for center histories. No single number
field need contain all the entries.

All statements of this paper concern monic scalar laws over $\Qbar$ on the base
$z\mapsto z^d$, and compare a history at a nonzero mark with a history at the
input $0$. Nothing is asserted for two arbitrary nonzero inputs.

\subsection{Bounded inverse choices}
\begin{lemma}\label{his:lem:bound}
There is $R_0\ge1$ such that $|P(z,T)|\ge 2|T|$ for $|z|\le1$ and $|T|\ge R_0$.
Let $(b_j)_{j\ge0}$ be complex numbers with $|b_j|\le1$ and let $(w_j)$ satisfy
$w_j=P(b_j,w_{j+1})$ for all $j$. If $|w_0|\le R$, then $|w_j|\le\max(R,R_0)$ for
all $j$. In particular the histories in $\cP_0$ or $\cP_\alpha$ with
$|u_0|\le R$, respectively $|y_0|\le R$, form a compact set.
\end{lemma}

\begin{proof}
The first assertion holds because $P$ is monic in $T$ and its other coefficients
are bounded on $|z|\le1$. Put $M=\max(R,R_0)$. If $|w_j|\le M$ and
$|w_{j+1}|>M$, then $|w_j|\ge2|w_{j+1}|>M$, a contradiction. Induction on $j$
gives the bound. The set of histories with $|w_0|\le R$ is closed in the product
of the discs of radius $M$, which is compact.
\end{proof}

\subsection{Interpolation}
For a polynomial $P$ define $P^{[m]}$ by $P^{[0]}(z,T)=T$ and
\[
  P^{[m+1]}(z,T)=P\bigl(z,P^{[m]}(z^d,T)\bigr).
\]
Then
\[
  P^{[m]}(z,T)=P\bigl(z,P(z^d,\ldots,P(z^{d^{m-1}},T))\bigr),\qquad
  P^{[m]}(x_j,T)=Q_{j,j+m}(T).
\]

\begin{proposition}\label{his:prop:interp}
Let $0<|\alpha|<1$. For every $u\in\cP_0$ there is a unique sequence of
functions $H_i$ holomorphic on the unit disc $\mathbb D$ with
\begin{equation}\label{his:eq:family}
  H_i(0)=u_i,\qquad H_i(z)=P\bigl(z,H_{i+1}(z^d)\bigr)\qquad(i\ge0).
\end{equation}
The functions $H_i$ are bounded on a disc $|z|\le r_0$ uniformly in $i$, and
uniformly over histories with $|u_0|$ bounded. The map
\[
  \Phi_\alpha:\cP_0\to\cP_\alpha,\qquad u\mapsto\bigl(H_i(x_i)\bigr)_{i\ge0},
\]
is a homeomorphism. The $H_i$ depend continuously on $u$, uniformly on compact
subsets of $\mathbb D$. If $y=\Phi_\alpha(u)$, then
\begin{equation}\label{his:eq:limit}
  u_i=\lim_{n\to\infty}p^{\circ(n-i)}(y_n)\qquad(i\ge0).
\end{equation}
Moreover a sequence of holomorphic functions on $\mathbb D$ satisfying the
functional equation in \eqref{his:eq:family} is determined by its centers
$H_i(0)$, and also by its marks $H_i(x_i)$.
\end{proposition}

We call $(H_i)$ the \emph{family} of the history $u$, or of $y=\Phi_\alpha(u)$.
The value $y_0=H_0(\alpha)$ is the \emph{marked value}.

\begin{proof}
\emph{Construction.} Let $b_j$ be either $x_j$ for all $j$ or $0$ for all $j$,
and let $w$ satisfy $w_j=P(b_j,w_{j+1})$ with $|w_0|\le R$. By
Lemma~\ref{his:lem:bound} all $|w_j|\le M=\max(R,R_0)$. Choose $L\ge1$ with
\[
  |P(z,T)-P(z',T')|\le L\bigl(|z-z'|+|T-T'|\bigr)
  \qquad(|z|,|z'|\le1,\ |T|,|T'|\le M+1).
\]
Since $|b_{j+h}|\le|\alpha|^{d^{j+h}}$, there are $r\in(0,1)$ and $j_0$,
depending only on $M$, $L$ and $|\alpha|$, with
\begin{equation}\label{his:eq:lip}
  \sigma_j:=\sum_{h\ge0}L^{h+1}\bigl(r^{d^h}+|b_{j+h}|\bigr)<1\qquad(j\ge j_0).
\end{equation}
For $n\ge j$ define polynomials $H_{j,n}$ by $H_{n,n}=w_n$ and
$H_{j,n}(z)=P(z,H_{j+1,n}(z^d))$. We claim that for $j_0\le j\le n$ and
$|z|\le r$,
\[
  |H_{j,n}(z)-w_j|\le\sum_{h=0}^{n-j-1}L^{h+1}\bigl(r^{d^h}+|b_{j+h}|\bigr).
\]
This holds for $j=n$. If it holds for $j+1$, then $|H_{j+1,n}(z^d)-w_{j+1}|<1$
for $|z|\le r$, because $|z^d|\le r^d$ and the bound for $j+1$ at radius $r^d$ is at most
$\sigma_{j+1}$. So the Lipschitz bound applies to
$H_{j,n}(z)-w_j=P(z,H_{j+1,n}(z^d))-P(b_j,w_{j+1})$ and gives
$|H_{j,n}(z)-w_j|\le L(r+|b_j|)+L|H_{j+1,n}(z^d)-w_{j+1}|$. Inserting the bound
for $j+1$ at radius $r^d$ proves the claim. In the same way
$|H_{n,n+1}(z)-H_{n,n}(z)|=|P(z,w_{n+1})-P(b_n,w_{n+1})|\le L(|z|+|b_n|)$, and
propagation through $n-j$ steps gives
\[
  |H_{j,n+1}(z)-H_{j,n}(z)|\le L^{n-j+1}\bigl(r^{d^{n-j}}+|b_n|\bigr)
  \qquad(|z|\le r,\ j_0\le j\le n).
\]
The right side is summable in $n$. So $H_{j,n}$ converges uniformly on
$|z|\le r$ to a holomorphic $H_j$ with $|H_j-w_j|<1$, for every $j\ge j_0$, and
$H_j(z)=P(z,H_{j+1}(z^d))$ there. The convergence is uniform over all $w$ with
$|w_0|\le R$, and each $H_{j,n}$ depends continuously on finitely many entries
of $w$. Hence $H_j$ depends continuously on $w$, uniformly on $|z|\le r$.

For arbitrary $j$ and $k$ with $j+k\ge j_0$ put
$H_j(z)=P^{[k]}(z,H_{j+k}(z^{d^k}))$ for $|z|<r^{1/d^k}$. These definitions are
compatible, and letting $k\to\infty$ defines every $H_j$ on $\mathbb D$, with the
functional equation and continuity in $w$ on compact subsets. Since
$b_j^d=b_{j+1}$, induction from $H_{n,n}=w_n$ gives $H_{j,n}(b_j)=w_j$ whenever
$|b_j|\le r$. So $H_j(b_j)=w_j$ for large $j$, and then for all $j$ by the
functional equation.

\emph{Uniqueness from the centers.} Let $(H_i)$ and $(J_i)$ satisfy the
functional equation with $H_i(0)=J_i(0)$ for all $i$. If
$H_{i}\equiv J_{i}\bmod z^{d^m}$ for all $i$, then
$H_{i+1}(z^d)\equiv J_{i+1}(z^d)\bmod z^{d^{m+1}}$, and hence
$H_i\equiv J_i\bmod z^{d^{m+1}}$. Induction on $m$ gives $H_i=J_i$.

\emph{Uniqueness from the marks.} Let $H_i(x_i)=J_i(x_i)$ for all $i$. For
$m\ge0$ and $\zeta^{d^m}=1$ we have $(x_i\zeta)^{d^m}=x_{i+m}$, so
\[
  H_i(x_i\zeta)=P^{[m]}\bigl(x_i\zeta,H_{i+m}(x_{i+m})\bigr)
  =P^{[m]}\bigl(x_i\zeta,J_{i+m}(x_{i+m})\bigr)=J_i(x_i\zeta).
\]
These points accumulate on the circle $|z|=|x_i|$, so $H_i=J_i$ by the identity
theorem.

\emph{The homeomorphism.} Apply the construction with $b_j=0$ to $u\in\cP_0$.
It gives the family of \eqref{his:eq:family}, bounded on $|z|\le r$ uniformly in
$i$ and in $u$ with $|u_0|\le R$, and $\Phi_\alpha(u)\in\cP_\alpha$ because
$H_i(x_i)=P(x_i,H_{i+1}(x_{i+1}))$. Apply it with $b_j=x_j$ to $y\in\cP_\alpha$.
It gives a family with marks $y$, whose centers $H_i(0)=P(0,H_{i+1}(0))$ form a
center history $\Psi_\alpha(y)$. By the two uniqueness statements $\Psi_\alpha$
and $\Phi_\alpha$ are inverse to each other. Both are continuous by the
continuity of the construction. Finally, in the construction from $y$ we have
$H_{i,n}(0)=p^{\circ(n-i)}(y_n)$, which converges to $H_i(0)=u_i$. This is
\eqref{his:eq:limit}.
\end{proof}

The proof of uniqueness from the centers gives a formula that we use
repeatedly. Put
\begin{equation}\label{his:eq:D}
  D_0(z,U)=U,\qquad D_{r+1}(z,U)=P\bigl(z,D_r(z^d,U)\bigr).
\end{equation}
Then $D_r(z,U)=P^{[r]}(z,U)$ and, for every family,
\begin{equation}\label{his:eq:trunc}
  H_n(z)\equiv D_r(z,u_{n+r})\bmod z^{d^r}\qquad(n,r\ge0).
\end{equation}
Indeed $D_r(z,u_{n+r})$ is the value at $z$ of the family truncated at level
$n+r$ by the constant $u_{n+r}$, and the induction above compares it with $H_n$.
So the Taylor coefficients of every $H_i$ are polynomials in the centers with
coefficients in the field generated by the coefficients of $P$.
\section{Algebraic families}\label{sec:algebraic}

We now prove Theorem~\ref{thm:A}. The proof has three steps. First, an algebraic
family with an algebraic center is polynomial. This uses bounds at every place of
a number field and an average over the complex embeddings. Second, polynomial
families are compared with each other and with their shifts, which gives the
list. Third, a family with a transcendental center is specialized to infinitely
many algebraic centers, which the list does not allow outside the translation
case.

Recall the translation identity
\begin{equation}\label{alg:eq:T}
  P\bigl(z,T+B(z^d)\bigr)=p(T)+B(z),\qquad B\in\Qbar[z],\ B(0)=0. \tag{T}
\end{equation}
Comparing the coefficients of $T^{t-1}$ shows that \eqref{alg:eq:T} can hold
only for
\begin{equation}\label{alg:eq:Bcand}
  t\,B(z^d)=[T^{t-1}]\bigl(p(T)-P(z,T)\bigr).
\end{equation}

\subsection{Two elementary facts}
We use twice that a linear system with infinitely many equations and finitely
many unknowns has the same solutions over a field and over an extension field.

\begin{lemma}\label{alg:lem:descent}
Let $F\subset E$ be fields and let $f\in F[[z]]$. If $f$ is algebraic over
$E(z)$, then there is a nonzero $D\in F[z,T]$ with $D(z,f)=0$.
\end{lemma}

\begin{proof}
Let $D=\sum_{a\le A,\,b\le B}c_{ab}z^aT^b$ with $D(z,f)=0$ and some
$c_{ab}\in E$ nonzero. The conditions $[z^m]D(z,f)=0$, $m\ge0$, are linear
equations in the finitely many unknowns $c_{ab}$, with coefficients in $F$. A
finite subset of them has the same solutions as the whole system over $F$, and
the rank of a matrix over $F$ does not change over $E$. So the system has a
nonzero solution over $F$.
\end{proof}

\begin{lemma}\label{alg:lem:finite}
If a center history takes only finitely many values, it is periodic.
\end{lemma}

\begin{proof}
Let $F$ be the finite set of values taken for infinitely many indices. For
$c\in F$, $p(c)$ is taken infinitely often, so $p(F)\subset F$. Each $c\in F$ is
$u_i$ for infinitely many $i$, and $u_{i+1}$ takes some value $c'\in F$ for
infinitely many of these $i$, so $p(F)=F$. Thus $p$ permutes $F$. For large $i$
all $u_i$ lie in $F$, and then $u_{i+1}$ is the unique preimage of $u_i$ in $F$.
So a tail of $u$ is periodic for the permutation, and the earlier entries are
forward images of a periodic point. Hence $u$ is periodic.
\end{proof}

\subsection{Bounds at every place}
Let $k$ be a number field and $v$ a place of $k$. We fix an algebraically closed
complete field $\C_v$ containing the completion of $k$ at $v$, and consider all
embeddings $\iota:\Qbar\to\C_v$ over $k$. For a power series $f$ over $\C_v$ and
$0<\rho\le1$ let $\|f\|_\rho=\sup_m|[z^m]f|_v\rho^m$ be the Gauss norm when $v$ is
finite. It is multiplicative. Let $A_v=\max(1,\max|c|_v)$, the maximum over the
coefficients $c$ of $P$.

\begin{lemma}\label{alg:lem:local}
Let $u$ be a center history with $u_0\in k$, and assume $P\in k[z,T]$.
\begin{enumerate}
\item If $v$ is finite, then $|\iota(u_i)|_v\le\max(A_v,|u_0|_v)$ for all $i$ and
all $\iota$. For all but finitely many $v$ this bound is $1$ and all Taylor
coefficients of all $H_i$ are $v$-integral under every $\iota$.
\item If $v$ is finite, there are $r_v\in(0,1)$ and $i_v$, independent of
$\iota$, such that $\|\iota(H_i)-\iota(u_i)\|_{r_v}<1$ for $i\ge i_v$. Every
$\iota(H_i)$ converges on the open unit disc of $\C_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $|T|_v>A_v$ and $|z|_v\le1$, the term $T^t$ strictly dominates the other
terms of $P(z,T)$, so $|P(z,T)|_v=|T|_v^t>|T|_v$. The argument of
Lemma~\ref{his:lem:bound} gives the bound. If the coefficients of $P$ and $u_0$
are $v$-integral, the bound is $1$, and the Taylor coefficients are integral by
\eqref{his:eq:trunc}, since they are polynomials with integral coefficients in
the centers.

(2) Let $M$ be the bound of (1). For power series $S,S'$ with
$\|S\|_\rho,\|S'\|_\rho\le M+1$ the ultrametric inequality gives
$\|P(z,S)-P(z,S')\|_\rho\le L\|S-S'\|_\rho$, and
$\|P(z,c)-p(c)\|_\rho\le L\rho$ for constants $|c|_v\le M$, with
$L=A_v(M+1)^t$. The proof of Proposition~\ref{his:prop:interp} with $b_j=0$,
read in Gauss norms, shows that the truncations $D_r(z,u_{i+r})$ converge in
$\|\cdot\|_{r_v}$ for small $r_v$ and large $i$, with
$\|\iota(H_i)-\iota(u_i)\|_{r_v}<1$. By \eqref{his:eq:trunc} their limit is the
formal series $\iota(H_i)$. The functional equation then gives convergence on
$|z|_v<r_v^{1/d^m}$ for every $m$, hence on the open unit disc.
\end{proof}

\subsection{Polynomiality}
\begin{proposition}\label{alg:prop:poly}
Let $u$ be a center history with $u_0$ algebraic. If $H_0$ is algebraic over
$\C(z)$, then every $H_i$ is a polynomial.
\end{proposition}

\begin{proof}
Let $k$ be a number field containing $u_0$ and the coefficients of $P$. The
Taylor coefficients of $H_0$ are algebraic by \eqref{his:eq:trunc}. By
Lemma~\ref{alg:lem:descent} with $F=\Qbar$ there is a nonzero $D\in\Qbar[z,T]$
with $D(z,H_0)=0$. Enlarge $k$ to contain its coefficients. The Taylor
coefficients of the $H_i$, and the centers $u_i$, may still lie in number fields
of unbounded degree. The bounds below are uniform over all embeddings.

Write $D=\sum_{j=0}^mD_j(z)T^j$ with $D_m\ne0$. We claim: for every place $v$ of
$k$ there are $i_v$ and $B_v\ge1$ such that for $i\ge i_v$ every Taylor
coefficient $c$ of $H_i$ satisfies $|\iota(c)|_v\le B_v$ for all
$\iota:\Qbar\to\C_v$ over $k$, and $B_v=1$ for all but finitely many $v$.

\emph{Finite places.} For almost all $v$ this is
Lemma~\ref{alg:lem:local}(1) with $i_v=0$ and $B_v=1$. Let $v$ be one of the
remaining finite places and fix $\iota$. By Lemma~\ref{alg:lem:local}(2) the
Gauss norms $\|\iota(H_0)\|_\rho$ are finite for $\rho<1$. As $\rho\uparrow1$,
$\|D_m\|_\rho$ is bounded below by a positive constant and the $\|D_j\|_\rho$
are bounded above. If $\|\iota(H_0)\|_\rho$ were large, the term
$D_m\iota(H_0)^m$ would have strictly larger Gauss norm than every other term
of $D(z,\iota(H_0))=0$. So $\|\iota(H_0)\|_\rho\le B$ for all $\rho<1$, with $B$
depending only on $D$ and $v$. If $\|H_{i+1}(z^d)\|_\rho=\|H_{i+1}\|_{\rho^d}$
exceeds $A_v$, then the top term of $P$ dominates and
$\|H_i\|_\rho=\|H_{i+1}\|_{\rho^d}^t$. Hence
\[
  \|\iota(H_{i+1})\|_{\rho^d}\le\max\bigl(A_v,\|\iota(H_i)\|_\rho^{1/t}\bigr),
\]
and by induction $\|\iota(H_i)\|_{\rho^{d^i}}\le\max(A_v,B)$ for all
$\rho<1$. Letting $\rho\uparrow1$ bounds every coefficient of $\iota(H_i)$ by
$B_v=\max(A_v,B)$, for all $i$, so $i_v=0$.

\emph{Archimedean places.} Let $\sigma:\Qbar\to\C$ extend the embedding of $k$
belonging to $v$. By \eqref{his:eq:trunc} and uniqueness from the centers,
$\sigma(H_i)$ is the family of the conjugate law $P^\sigma$ and the conjugate
history $\sigma(u)$, so it is holomorphic on $\mathbb D$. Only $P^\sigma$,
$D^\sigma$ and $\sigma(u_0)$ enter the bounds below, and they depend only on
$\sigma|_k$. Choose a closed arc $I$ of the unit circle containing no zero of
$D_m^\sigma$, and $\rho_1<1$ such that $|D_m^\sigma|$ is bounded below on the
sector $S=\{z:z/|z|\in I,\ \rho_1\le|z|<1\}$. On $S$ all
roots in $T$ of $D^\sigma(z,T)$ are bounded by some $B'$, so
$|\sigma(H_0)|\le B'$ on $S$. On $|z|\le\rho_1$ we have $|\sigma(H_0)|\le B''$,
where $B''$ depends only on $P^\sigma$ and $|\sigma(u_0)|$ by
Proposition~\ref{his:prop:interp}. Let $i_v$ be such that $2\pi/d^{i}$ is less
than the length of $I$ for $i\ge i_v$. For $i\ge i_v$ and $\omega\in\mathbb D$ some
$z$ with $z^{d^i}=\omega$ has its argument in $I$. Then $z\in S$ or $|z|\le\rho_1$,
and $|\sigma(H_0)(z)|\le\max(B',B'')$. The numbers
$\omega_j=\sigma(H_j)(z^{d^j})$ satisfy $\omega_j=P^\sigma(z^{d^j},\omega_{j+1})$ with
$|z^{d^j}|\le1$, so Lemma~\ref{his:lem:bound} gives
$|\sigma(H_i)(\omega)|=|\omega_i|\le B_v:=\max(B',B'',R_0)$. This holds for all
$\omega\in\mathbb D$, and Cauchy's inequality bounds the coefficients by $B_v$.

\emph{Averaging.} Let $i\ge\max_vi_v$, the maximum over the archimedean places.
Let $F$ be a number field containing $k$ and the first $N+1$ Taylor coefficients
$c_0,\dots,c_N$ of $H_i$. For each embedding $\tau:F\to\C$, Parseval's identity
on circles of radius tending to $1$ gives
\[
  \sum_{m\le N}|\tau(c_m)|^2\le\sup_{\mathbb D}|\tau(H_i)|^2\le B_\infty^2,
\]
where $B_\infty$ is the largest archimedean $B_v$. Let $c=c_m\ne0$. By the claim
at the finite places and the product formula,
\[
  \frac1{[F:\Q]}\sum_{\tau:F\to\C}\log|\tau(c)|
  =-\sum_{w\nmid\infty}\frac{[F_w:\Q_w]}{[F:\Q]}\log|c|_w
  \ge-\beta,\qquad
  \beta=\sum_{v\nmid\infty}\frac{[k_v:\Q_v]}{[k:\Q]}\log B_v,
\]
and $\beta$ does not depend on $F$ or $N$. By the inequality between the
arithmetic and the geometric mean,
$[F:\Q]^{-1}\sum_\tau|\tau(c)|^2\ge e^{-2\beta}$. Averaging the Parseval bound
over $\tau$ shows that at most $B_\infty^2e^{2\beta}$ of $c_0,\dots,c_N$ are
nonzero. Since $N$ is arbitrary, $H_i$ is a polynomial. The functional equation
then makes every earlier $H_i$ a polynomial.
\end{proof}

\subsection{The list}
\begin{lemma}\label{alg:lem:div}
Let $(H_l)$ and $(J_l)$ be two families of polynomials satisfying the functional
equation \eqref{his:eq:family}. If $H_l\ne J_l$, then $H_{l+1}\ne J_{l+1}$ and
$H_{l+1}(z^d)-J_{l+1}(z^d)$ divides $H_l-J_l$. In particular
$H_l-J_l$ is a nonzero constant for all large $l$.
\end{lemma}

\begin{proof}
The polynomial $T-T'$ divides $P(z,T)-P(z,T')$ in $\C[z,T,T']$. Substitute
$T=H_{l+1}(z^d)$ and $T'=J_{l+1}(z^d)$. So
$\deg(H_l-J_l)\ge d\deg(H_{l+1}-J_{l+1})$, and the degrees of the differences
are eventually $0$.
\end{proof}

The shift of a family is again a family: $(H_{l+1})_l$ is the family of the
shifted history $(u_{l+1})_l$, by uniqueness from the centers. Similarly, if $u$
has period $q$, then $H_{l+q}=H_l$ for all $l$.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
\emph{The translation case.} If \eqref{alg:eq:T} holds, then for every history
\[
  P\bigl(z,u_{i+1}+B(z^d)\bigr)=p(u_{i+1})+B(z)=u_i+B(z).
\]
So the functions $u_i+B$ satisfy \eqref{his:eq:family}, and by uniqueness
$H_i=u_i+B$. Hence $\cE=\cP_0$.

\emph{Algebraic centers.} Let $u\in\cE$ with $u_0$ algebraic. By
Proposition~\ref{alg:prop:poly} all $H_l$ are polynomials. Suppose that $u$ is
not periodic. It is not constant, so some $H_l-H_{l+1}$ is nonzero. By
Lemma~\ref{alg:lem:div}, applied to the family and its shift, there are $l_1$
and constants $c_l$ with $H_l=H_{l+1}+c_l$ for $l\ge l_1$. Evaluating at $0$
gives $c_l=u_l-u_{l+1}$, so $B:=H_l-u_l$ does not depend on $l\ge l_1$, and
$B(0)=0$. The functional equation reads
$P(z,u_{l+1}+B(z^d))=p(u_{l+1})+B(z)$ for $l\ge l_1$. By
Lemma~\ref{alg:lem:finite} the history takes infinitely many values, so this
polynomial identity holds for infinitely many $T$, hence identically. This is
\eqref{alg:eq:T}.

So if \eqref{alg:eq:T} fails, every $u\in\cE$ with algebraic center is
periodic. Let $q$ be its period. If $q=1$, all $H_l$ are equal to one
polynomial $H$ and we put $B=H-u_0$. If $q\ge2$, consecutive centers on the
cycle differ, so $H_l-H_{l+1}$ is a nonzero constant for large $l$ by
Lemma~\ref{alg:lem:div}, hence for all $l$ by periodicity. In both cases
$H_l=u_l+B$ for all $l$, with one polynomial $B$ and $B(0)=0$.

A periodic history is determined by its first entry. Indeed, if $a$ and $b$ are
periodic points with $p(a)=p(b)=c$, then $a$ and $b$ lie on the cycle of $c$, and
both equal $p^{\circ(q-1)}(c)$, where $q$ is the period of $c$. Let $u\ne u'$ be
two periodic histories in $\cE$ with displacements $B$ and $B'$. Then
$u_l\ne u'_l$ for all $l$, since $u_0=p^{\circ l}(u_l)$. By
Lemma~\ref{alg:lem:div} the difference $H_l-H'_l=u_l-u'_l+B-B'$ is constant for
large $l$, hence for all $l$ by periodicity, and $B=B'$ because
$B(0)=B'(0)=0$. So all histories of $\cE$ with algebraic centers share one
displacement $B$, and each of their entries lies in
\[
  S_B=\{c\in\Qbar:\ P(z,c+B(z^d))=p(c)+B(z)\ \text{identically in}\ z\}.
\]
Conversely, if a periodic history has all its entries in $S_B$, the computation
of the translation case shows that $H_l=u_l+B$, so it lies in $\cE$. Since
\eqref{alg:eq:T} fails, the polynomial $P(z,T+B(z^d))-p(T)-B(z)$ is nonzero. As
$P$ is monic, each of its coefficients in $z$ is a polynomial in $T$ of degree at
most $t-1$, and $S_B$ lies in the zero set of a nonzero one. Thus
$|S_B|\le t-1$. Distinct histories of $\cE$ have distinct first entries in
$S_B$, so at most $t-1$ of them have algebraic centers.

\emph{Transcendental centers.} Suppose that \eqref{alg:eq:T} fails and that
$u\in\cE$ has transcendental $u_0$. Then every $u_i$ is transcendental, and
$\Qbar[u_i]\subset\Qbar[u_{i+1}]$ is an inclusion of polynomial rings in one
variable. Let $A=\bigcup_i\Qbar[u_i]$. By \eqref{his:eq:trunc} the Taylor
coefficients of $H_0$ lie in $A$. By Lemma~\ref{alg:lem:descent} with $F$ the
fraction field of $A$, and after clearing denominators, there is a nonzero
$D\in A[z,T]$ with $D(z,H_0)=0$. Its finitely many coefficients lie in
$\Qbar[u_h]$ for some $h$, and one of them, $c(u_h)$, is a nonzero polynomial.

Let $a\in\Qbar$ with $c(a)\ne0$. Put $a_h=a$, choose successive roots
$p(a_{j+1})=a_j$ for $j\ge h$, and put $a_j=p^{\circ(h-j)}(a)$ for $j<h$. The
assignments $u_j\mapsto a_j$ define compatible homomorphisms
$\Qbar[u_j]\to\Qbar$, hence a homomorphism $\varphi:A\to\Qbar$. By
\eqref{his:eq:trunc}, applying $\varphi$ to the coefficients of $H_0$ gives the
first function of the family of the history $(a_j)$. Applying $\varphi$ to the
coefficients of $D$ gives a nonzero polynomial, since $\varphi(c(u_h))=c(a)\ne0$,
and it vanishes at this function. So $(a_j)\in\cE$, and its center
$a_0=p^{\circ h}(a)$ is algebraic. Infinitely many choices of $a$ give
infinitely many distinct $a_0$, because $p^{\circ h}$ has finite fibers. This
contradicts the bound $t-1$. Hence $\cE\subset\cA_0$, and the list is complete.

\emph{Decision from finite data.} The only candidate for \eqref{alg:eq:T} is
\eqref{alg:eq:Bcand}. If \eqref{alg:eq:T} fails, every history of $\cE$ lies on a
cycle of length at most $t-1$ in $S_B$. Let $(H_l)$ be a polynomial family along
such a cycle, and let $m$ be the largest degree of its members, attained at
$H_{l+1}$. In $H_l=P(z,H_{l+1}(z^d))$ the term $H_{l+1}(z^d)^t$ has degree
$dtm$, and the term $p_j(z)H_{l+1}(z^d)^j$ has degree at most $\deg p_j+dmj$. If
$m>C$, all these are less than $dtm$, so $\deg H_l=dtm>m$, which contradicts the
choice of $m$. Hence $\deg B\le C$. The cycles of $p$ of length at most $t-1$
are finite in number and algebraic. For each of them we compute the Taylor
polynomials through degree $C$ by \eqref{his:eq:trunc} and test
\eqref{his:eq:family} exactly.

\emph{Realizability.} Let $S$ be a union of cycles of $p$ with $|S|<t$, and
$P=p(T)+z\prod_{c\in S}(T-c)$. Every $p_j$ has degree at most $1<d(t-j)$, so
$C=0$, and the degree argument applies to every polynomial family. If
\eqref{alg:eq:T} held, then $\deg B\le C=0$ would give $B=0$ and
$z\prod_{c\in S}(T-c)=0$, which is false. A periodic polynomial family is then
constant, $H_l=u_l$, and the functional equation reads
$z\prod_{c\in S}(u_{l+1}-c)=0$. So $\cE$ is exactly the set of periodic
histories in $S$. For $p=T^t$ and $S$ the $t-1$ nonzero fixed points,
$|\cE|=t-1$.
\end{proof}

\begin{remark}\label{alg:rem:mns}
The translation case has a dynamical meaning. Read the law as the family of maps
$T\mapsto P(z,T)$ from the fiber over $z^d$ to the fiber over $z$. Identity
\eqref{alg:eq:T} says that the fiber translations $T\mapsto T+B(z)$ conjugate
this family to the constant family $p$, so that the skew product becomes a split
map. For split maps $(x,y)\mapsto(P(x),P^\tau(y))$ over a
difference field, with $P$ a non-exceptional polynomial, Medvedev, Nguyen and
Scanlon proved that every skew-invariant curve is a horizontal or vertical line
or a skew-twist curve \cite[Theorem~1.3]{MNS}. A skew-twist curve is the graph of
a polynomial over one of the two state variables, and the translation
\eqref{alg:eq:T} plays the same role for our skew product. There the fibers have
constant coefficients and the curves lie in the plane of two state variables.
Here the fiber polynomial depends on $z$, and Theorem~\ref{thm:A} classifies
the invariant polynomial sections: outside the conjugacy \eqref{alg:eq:T} there
are at most $t-1$ of them, all periodic and all displaced by one polynomial $B$.
\end{remark}
\section{Two algebraic ends}\label{sec:arithmetic}

In this section $\alpha$ is algebraic with $0<|\alpha|<1$ and $d>t^6$. We prove
Theorem~\ref{thm:B} and deduce three corollaries. One inclusion is easy. If
$u\in\cE\cap\cA_0$, then by Theorem~\ref{thm:A} all $H_i$ are polynomials with
algebraic coefficients, so $y_0=H_0(\alpha)$ is algebraic. The content of the
theorem is the converse.

The idea is the following. An algebraic center history makes the Taylor
coefficients of the family arithmetically accessible at every depth, through the
polynomials $D_r$ of \eqref{his:eq:D}. An algebraic marked history makes the
values of auxiliary polynomials at the marks arithmetically accessible. If
$H_0$ were transcendental, the two together would force auxiliary curves to
have high contact with the graphs of the $H_n$. The law transports such a curve
from level $n$ to level $n+1$ with exactly the same order of contact, and this
is incompatible with the growth of the contact.

\subsection{Size of the two histories}
Fix $u\in\cA_0$ with $y=\Phi_\alpha(u)\in\cA_\alpha$, and a number field $k$
containing $u_0$, $y_0$, $\alpha$ and the coefficients of $P$. Write $h$ for the
absolute logarithmic Weil height, $N=d^n$, $\rho=\log_dt$ and
$\lambda=-\log|\alpha|$.

\begin{lemma}\label{ari:lem:size}
For all $n,r\ge0$,
\begin{equation}\label{ari:eq:size}
  [k(u_{n+r}):k]\le t^{n+r},\quad [k(y_n):k]\le t^n,\quad
  h(u_{n+r})=O(1),\quad h(y_n)=O(N).
\end{equation}
\end{lemma}

\begin{proof}
The degrees are bounded because each entry is a root of a monic polynomial of
degree $t$ over the field of the previous one. By
Lemma~\ref{alg:lem:local}(1) and Lemma~\ref{his:lem:bound} at the archimedean
places, $|u_i|_w$ is bounded at every place $w$ of $\Qbar$ by a constant
depending only on the place of $k$ below $w$, and equal to $1$ for all but
finitely many places of $k$. So $h(u_i)=O(1)$. For the marked history, the
roots of a monic polynomial $T^t+\sum_{j<t}a_jT^j$ have absolute value at most
$2\max_j|a_j|^{1/(t-j)}$, and at most $\max_j|a_j|^{1/(t-j)}$ at a finite place.
Applied to $P(x_i,T)-y_i$ this gives
$h(y_{i+1})\le h(y_i)+\deg_z(P)\,h(x_i)+O(1)$, and $h(x_i)=d^ih(\alpha)$.
Summing over $i<n$ gives $h(y_n)=O(N)$.
\end{proof}

By Proposition~\ref{his:prop:interp} there are $r_0\in(0,1)$ and $C_1\ge1$ with
$|H_n(z)|\le C_1$ for all $n$ and all $|z|\le r_0$.

\subsection{Auxiliary polynomials with a terminal variable}
For a polynomial $F$ with coefficients in $k$ and an embedding
$\sigma:k\to\C$, write $\ell_\sigma(F)$ for the sum of the absolute values of
the coefficients of $F^\sigma$. Let $\delta\ge1$ be an integer such that
$\delta P$ has integral coefficients.

\begin{lemma}\label{ari:lem:D}
The polynomial $D_r(z,U)$ of \eqref{his:eq:D} has degree $t^r$ in $U$, and
$\log\ell_\sigma(D_r)=O(t^r)$ for every $\sigma$. The number
$\Delta_r=\delta^{(t^r-1)/(t-1)}$ satisfies $\Delta_rD_r\in\mathcal O_k[z,U]$.
\end{lemma}

\begin{proof}
From $D_{r+1}(z,U)=P(z,D_r(z^d,U))$ we get
$\ell_\sigma(D_{r+1})\le\ell_\sigma(P)\max(1,\ell_\sigma(D_r))^t$, so
$\log^+\ell_\sigma(D_r)\le\frac{t^r-1}{t-1}\log^+\ell_\sigma(P)$. If
$\Delta_rD_r$ is integral, then $\delta\Delta_r^tD_{r+1}$ is integral, and
$\delta\Delta_r^t=\Delta_{r+1}$.
\end{proof}

\begin{lemma}\label{ari:lem:siegel}
There is $c\in(0,1]$, depending only on $[k:\Q]$, with the following property.
Let $J\ge2$ and $L\ge1$ be integers, let $r$ be the least integer with
$d^r>2JL^2+1$, and put $\tau=t^r$. There is a polynomial $W(z,Y,U)$ with integer
coefficients such that
\begin{enumerate}
\item $\deg_zW\le L$, $\deg_YW\le L$, $\deg_UW\le L\tau$, and $\log\ell(W)=O_J(L\tau)$;
\item $\ord_{z=0}W(z,D_r(z,U),U)\ge cL^2$;
\item $W(z,Y,u)$ is a nonzero polynomial in $(z,Y)$ for every complex $u$.
\end{enumerate}
\end{lemma}

The variable $U$ stands for the terminal center $u_{n+r}$. Keeping it as a
variable lets one polynomial serve every possible tail of the center history.

\begin{proof}
Consider the columns $z^iD_r(z,U)^jU^l$ with $0\le i,j\le L$ and $0\le l\le L\tau$.
Their $U$-degrees are at most $2L\tau$. By Lemma~\ref{ari:lem:D} the columns
multiplied by $\Delta_r^L=\exp(O(L\tau))$ have coefficients in $\mathcal O_k$ whose
conjugates are $\exp(O(L\tau))$. Fix an integral basis of $\mathcal O_k$. The
condition that the coefficients of $z^m$, $m<\lceil cL^2\rceil$, of
$\sum q_{ijl}z^iD_r^jU^l$ vanish as polynomials in $U$ is a system of at most
$[k:\Q]\lceil cL^2\rceil(2L\tau+1)$ linear equations with integer coefficients of
absolute value $\exp(O(L\tau))$ in the $(L+1)^2(L\tau+1)$ unknowns $q_{ijl}$. For $c$
small, depending on $[k:\Q]$, there are at most half as many equations as
unknowns. Let the unknowns range over the integers in $[0,X]$. The values of the
equations range over at most $(X\exp(C'L\tau))^{\#\text{equations}}$ integer
vectors, which is less than the number $(X+1)^{\#\text{unknowns}}$ of choices
when $X=\exp(CL\tau)$ with $C$ large. Two choices give the same values, and their
difference is a nonzero integer solution of absolute value at most
$\exp(CL\tau)$. This gives $W$ with (1) and (2).

Write $W=\sum_{a,b}q_{ab}(U)z^aY^b$ with $q_{ab}\in\Z[U]$, and divide by the
greatest common divisor $g$ of the nonzero $q_{ab}$ in $\Z[U]$. Since $k[U]$ is a
domain, the vanishing of the low coefficients in (2) survives division by $g$.
The new coefficients have no common complex zero, which is (3). Each
$q_{ab}/g$ is an integral factor of $q_{ab}$. Since the Mahler measure is
multiplicative, at least $1$ on nonzero integer polynomials, and satisfies
$M(f)\le\ell(f)\le2^{\deg f}M(f)$ \cite[\S1.6]{BombieriGubler}, we have
$\ell(q_{ab}/g)\le2^{L\tau}\ell(q_{ab})$. So (1) still holds.
\end{proof}

\subsection{The cost of two algebraic ends}
Suppose now that $H_0$ is transcendental. Then every $H_n$ is transcendental,
since $H_0(z)=P^{[n]}(z,H_n(z^{d^n}))$. Fix $J\ge2$. For each $n$ take
$L=L_n=\lfloor\sqrt N\rfloor$ and let $W$, $r$, $\tau$ be as in
Lemma~\ref{ari:lem:siegel}. Then
\begin{equation}\label{ari:eq:scale}
  r=n+O_J(1),\qquad \tau\asymp_JN^\rho,\qquad N^{1/2+3\rho}=o(N),
\end{equation}
the last because $\rho<1/6$, which is the hypothesis $d>t^6$. Put
\[
  W_n(z,Y)=W(z,Y,u_{n+r}),\qquad m_n=\ord_{z=0}W_n\bigl(z,H_n(z)\bigr).
\]
By Lemma~\ref{ari:lem:siegel}(3) the polynomial $W_n$ is nonzero, so $m_n$ is
finite because $H_n$ is transcendental. By \eqref{his:eq:trunc},
$W_n(z,H_n(z))\equiv W(z,D_r(z,u_{n+r}),u_{n+r})\bmod z^{d^r}$, and
$d^r>cL^2$, so $m_n\ge cL^2$.

\begin{lemma}\label{ari:lem:excess}
For each fixed $J\ge2$ and all large $n$, $m_n>JL_n^2$.
\end{lemma}

\begin{proof}
Suppose $m_n\le JL^2$. Then $m_n<d^r/2$, and the coefficient
$\beta=[z^{m_n}]W_n(z,H_n)$ equals $G(u_{n+r})$, where
$G(U)=[z^{m_n}]W(z,D_r(z,U),U)\in k[U]$. By Lemma~\ref{ari:lem:D} and
Lemma~\ref{ari:lem:siegel}(1), $G$ has degree at most $2L\tau$ and height
$O_J(L\tau)$. By \eqref{ari:eq:size}, $h(\beta)=O_J(L\tau)$, and $\beta$ lies in
$k(u_{n+r})$, a field of degree $O_J(N^{2\rho})$ over $\Q$. Liouville's
inequality $\log|\beta|\ge-[\Q(\beta):\Q]\,h(\beta)$ and \eqref{ari:eq:scale}
give
\begin{equation}\label{ari:eq:beta}
  -\log|\beta|\ll_JN^{2\rho}L\tau\ll_JN^{1/2+3\rho}=o(N).
\end{equation}
We also have $\log^+|\beta|=O_J(L\tau)$, since the centers are bounded.

Write $W_n(z,H_n(z))=\sum_{m\ge m_n}e_mz^m$ and evaluate at $x_n=\alpha^N$,
where $|x_n|=e^{-\lambda N}$ and $H_n(x_n)=y_n$. For $m_n\le m<d^r$ the
coefficient $e_m$ is again a polynomial of length $\exp(O_J(L\tau))$ in the bounded
number $u_{n+r}$, so $|e_m|\le\exp(O_J(L\tau))$. For $m\ge d^r$ Cauchy's estimate on
$|z|=r_0$, where $|W_n(z,H_n(z))|\le\ell(W)\max(1,|u_{n+r}|)^{L\tau}C_1^L$, gives
$|e_m|\le\exp(O_J(L\tau))r_0^{-m}$. Since $m-m_n>m/2$ for $m\ge d^r$, and
$L\tau=o(N)$, we obtain
\begin{align*}
  \Bigl|\frac{W_n(x_n,y_n)}{x_n^{m_n}}-\beta\Bigr|
  &\le\exp\bigl(O_J(L\tau)-\lambda N\bigr)
  \\&\quad+\sum_{m\ge d^r}\exp\bigl(O_J(L\tau)+m\log(1/r_0)-\lambda Nm/2\bigr)
  \\&=\exp(-\lambda N+o(N)).
\end{align*}
The proof keeps the Taylor prefix up to $d^r>2JL^2$ in the terminal variable,
twice the order $JL^2$ at which $\beta$ is read, so the terms beyond $d^r$ are
negligible. By \eqref{ari:eq:beta} the number $\gamma=W_n(x_n,y_n)$ is nonzero
and
\[
  0<|\gamma|\le\exp\bigl(-\lambda Nm_n+o(N)\bigr).
\]
On the other hand $\gamma=W(\alpha^N,y_n,u_{n+r})$ lies in $k(u_{n+r},y_n)$, of
degree $O_J(N^{3\rho})$ over $\Q$ by \eqref{ari:eq:size}. Its height is at most
$\log\ell(W)+L\,h(\alpha^N)+L\,h(y_n)+L\tau\,h(u_{n+r})=O_J(LN)$. Liouville's
inequality and $m_n\ge cL^2$ give
\[
  c\lambda NL^2\le\lambda Nm_n\le O_J\bigl(N^{3\rho}LN\bigr)+o(N),
\]
so $L\ll_JN^{3\rho}$. This is impossible for large $n$, since
$L\asymp N^{1/2}$ and $3\rho<1/2$.
\end{proof}

\subsection{Contact on consecutive levels}
This step uses no arithmetic. Fix $J$, to be chosen large below, and let $n$ be
large. The polynomial $W_n$ has total degree at most $2L_n$. Factor it into
irreducible factors over $\C[z,Y]$. The orders $\ord_{z=0}S(z,H_n)$ of the
factors, counted with multiplicity, add up to $m_n>JL_n^2$, and their total
degrees add up to at most $2L_n$. So some irreducible factor $S_n$, of total
degree $e_n\ge1$, satisfies
\[
  v_n:=\ord_{z=0}S_n\bigl(z,H_n(z)\bigr)>\tfrac J2L_ne_n.
\]
The factor $S_n$ depends on $Y$, since otherwise $v_n\le\deg S_n=e_n$. Put
\[
  \Pi_n(z^d,Y)=\prod_{\zeta^d=1}S_n\bigl(\zeta z,P(\zeta z,Y)\bigr).
\]
The right side is invariant under $z\mapsto\zeta z$, so $\Pi_n$ is a polynomial.
It is nonzero because $z$ and $P(z,Y)$ are algebraically independent, and its
total degree is at most $C_0e_n$ with $C_0=d\max(1,\deg P)$.

\begin{lemma}\label{ari:lem:contact}
$\ord_{z=0}\Pi_n\bigl(z,H_{n+1}(z)\bigr)=v_n$.
\end{lemma}

\begin{proof}
By the functional equation at the rotated points,
\[
  \Pi_n\bigl(z^d,H_{n+1}(z^d)\bigr)
  =\prod_{\zeta^d=1}S_n\bigl(\zeta z,P(\zeta z,H_{n+1}((\zeta z)^d))\bigr)
  =\prod_{\zeta^d=1}S_n\bigl(\zeta z,H_n(\zeta z)\bigr).
\]
Each factor on the right has order $v_n$, so the right side has order $dv_n$.
The left side is a series in $z^d$ whose order is $d$ times the order of
$\Pi_n(z,H_{n+1}(z))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Suppose $H_0$ transcendental, and let $n$ be large. If $S_{n+1}$ does not divide
$\Pi_n$, then, since $S_{n+1}$ is irreducible and depends on $Y$, the resultant
$\Res_Y(S_{n+1},\Pi_n)$ is a nonzero polynomial in $z$ of degree at most
$C_0e_ne_{n+1}$. It has the form $A_1S_{n+1}+A_2\Pi_n$ with $A_1,A_2\in\C[z,Y]$.
Substituting $Y=H_{n+1}$ and using Lemma~\ref{ari:lem:contact}, its order at
$0$ is at least $\min(v_n,v_{n+1})$. Since $e_n\le2L_n$ and $e_{n+1}\le2L_{n+1}$,
\[
  \min(v_n,v_{n+1})>\tfrac J4e_ne_{n+1}\min\Bigl(\frac{L_n}{L_{n+1}},
  \frac{L_{n+1}}{L_n}\Bigr),
\]
and $L_{n+1}/L_n\to\sqrt d$. For $J>8C_0\sqrt d$ and large $n$ the order exceeds
the degree, which is impossible. So $S_{n+1}$ divides $\Pi_n$, and by
Lemma~\ref{ari:lem:contact}
\[
  v_{n+1}\le\ord_{z=0}\Pi_n\bigl(z,H_{n+1}(z)\bigr)=v_n.
\]
Thus the positive integers $v_n$ are nonincreasing for large $n$, while
$v_n>\frac J2L_n\to\infty$. This contradiction shows that $H_0$ is algebraic,
so $u\in\cE$.
\end{proof}

The proof uses only upper bounds for the degrees of the entries of the two
histories. Each history may generate its own sequence of number fields, and no
compatibility between them is assumed beyond the analytic family.

\subsection{Consequences}
Assume for the rest of this section that \eqref{alg:eq:T} fails. By
Theorem~\ref{thm:A}, $\cE$ consists of at most $t-1$ periodic histories with a
common displacement $B$, and their marked values are $u_0+B(\alpha)$. Put
\[
  \Gamma_\alpha=\{(u_0,\Phi_\alpha(u)_0):u\in\cP_0\},\qquad
  E_\alpha=\{(u_0,u_0+B(\alpha)):u\in\cE\}.
\]

\begin{corollary}\label{ari:cor:pairs}
Let $d>t^6$ and let $\alpha$ be algebraic with $0<|\alpha|<1$. Then
$\Gamma_\alpha\cap\Qbar^2=E_\alpha$. On every irreducible plane curve over
$\Qbar$, a pair of $\Gamma_\alpha$ outside $E_\alpha$ is a generic point. If
both projections of the curve are nonconstant, both coordinates of such a pair
are transcendental.
\end{corollary}

\begin{proof}
The first assertion is Theorem~\ref{thm:B}. A point of a curve over $\Qbar$
that is not generic is algebraic, which proves the second. Let the curve be
$F(u,y)=0$ with $F$ irreducible and depending on both variables. If $u_0$ were
algebraic, then $F(u_0,Y)$ would be a nonzero polynomial, so $y_0$ would be
algebraic too. The same holds with the roles exchanged.
\end{proof}

The next corollary changes the history while the law stays fixed. Let
$(c_i)$ be a cycle in $\cE$, and put $b_i=c_i+B(x_i)$. Changing the history does
not preserve a stationary normalization. The original periodic history is the
unique solution of its own normalization.

\begin{corollary}\label{ari:cor:switch}
Let $d>t^6$ and let $\alpha$ be algebraic with $0<|\alpha|<1$.
\begin{enumerate}
\item Among all center histories with $u_0=c_0$, exactly one has an algebraic
marked value. If some phase of the cycle has a second preimage under $p$, then for
every $m$ there is another such history that agrees with $(c_i)$ through depth
$m$, whose first function agrees with the polynomial one modulo $z^{d^m}$, and
whose marked value is transcendental.
\item Among all marked histories with $y_0=b_0$, exactly one has an algebraic
center. For every $m$ there is another one that agrees with $(b_i)$ through depth
$m$, whose first function agrees with the polynomial one at every $\alpha\zeta$
with $\zeta^{d^m}=1$, and whose center is transcendental.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) If $u_0=c_0$ and $y_0$ is algebraic, then $u\in\cE$ by Theorem~\ref{thm:B}.
A periodic history is determined by its first entry, so $u=(c_i)$. Let $q$ be
the period, let the phase $c_j$ have a second preimage $c'\ne c_{j+1}$, and let
$l\ge m$ with $l\equiv j\bmod q$. Put $u_i=c_i$ for $i\le l$, $u_{l+1}=c'$, and
continue by arbitrary roots. This history lies in $\cA_0$ and differs from
$(c_i)$, so its marked value is transcendental. By \eqref{his:eq:trunc} both
first functions are congruent to $D_l(z,c_l)$ modulo $z^{d^l}$.

(2) If $y_0=b_0$ and $u_0$ is algebraic, then $u\in\cE$, and $u_0+B(\alpha)=b_0$
forces $u_0=c_0$, so $y=(b_i)$. We claim that for all large $l$ the polynomial
$P(x_l,T)-b_l$ has a root different from $b_{l+1}$. Otherwise
$P(x_l,T)-b_l=(T-b_{l+1})^t$ for infinitely many $l$, and we may take these $l$
with a fixed phase $(c_l,c_{l+1})=(c,c')$. Since $b_l=c+B(x_l)$ and
$b_{l+1}=c'+B(x_l^d)$,
\[
  P\bigl(x,T+B(x^d)\bigr)=c+B(x)+(T-c')^t
\]
at infinitely many distinct $x=x_l$, identically in $T$, hence as polynomials.
At $x=0$ this gives $p(T)=c+(T-c')^t$, and then the identity is
\eqref{alg:eq:T}, which we excluded. Choose such an $l\ge m$, put $y'_i=b_i$
for $i\le l$, let $y'_{l+1}\ne b_{l+1}$ be another root, and continue by
arbitrary roots. Then $y'\in\cA_\alpha$ and $y'\ne(b_i)$, so its center is
transcendental. For $\zeta^{d^l}=1$ both first functions take the value
$P^{[l]}(\alpha\zeta,b_l)$ at $\alpha\zeta$.
\end{proof}

\begin{remark}\label{ari:rem:branch}
The two directions have different hypotheses. A cycle none of whose phases has
a second preimage consists of a single fixed point $c$ with
$p(T)=c+(T-c)^t$, because $p(T)-c_j=(T-c_{j+1})^t$ makes $c_{j+1}$ a critical
point of multiplicity $t-1$, and $p'$ has degree $t-1$. On the marked side no
hypothesis is needed.
\end{remark}

\begin{example}\label{ari:ex:supply}
Let $S$ be a union of cycles of a monic $p$ with $1\le|S|\le t-1$, let $h\ge1$
with $d\nmid h$, and put $P=p(T)+z^h\prod_{c\in S}(T-c)$. The only polynomial
families are the constant histories on the cycles of $S$. Indeed, by the degree
bound of Theorem~\ref{thm:A} every polynomial family has $\deg B\le h/d<h$. In
the identity
\[
  p\bigl(u_{l+1}+B(z^d)\bigr)-p(u_{l+1})
  +z^h\prod_{c\in S}\bigl(u_{l+1}+B(z^d)-c\bigr)=B(z)
\]
the product term occupies only exponents congruent to $h$ modulo $d$, and starts
at degree $h$, where $B$ has no terms. So the product vanishes identically,
which forces $B=0$ and $u_{l+1}\in S$. The translation case would give a
polynomial family at a fixed point of $p$, so $B=0$ by the same argument, and
then $P=p$, which is false. For $p=T^t$ and $S$ a set of nonzero fixed points,
each phase has $t$ distinct preimages, so both parts of
Corollary~\ref{ari:cor:switch} apply.

For $P=T^t+z(T-1)$ the only polynomial history is $H_i=1$. Take
$u_0=\dots=u_m=1$, then $u_{m+1}=\zeta$ with $\zeta^t=1\ne\zeta$, and continue
by arbitrary roots. Then
\[
  H_0(z)=1+t^m(\zeta-1)z^{d^m}+O\bigl(z^{d^m+1}\bigr).
\]
Indeed $H_m=(\zeta+O(z^d))^t+z(\zeta-1+O(z^d))=1+(\zeta-1)z+O(z^2)$, and if
$H_{j+1}-1=az^e+O(z^{e+1})$ with $e\ge1$, then
$H_j-1=(H_{j+1}(z^d)^t-1)+z(H_{j+1}(z^d)-1)=taz^{de}+O(z^{de+1})$. For
$d>t^6$ the marked value of this history is transcendental at every algebraic
$\alpha$ with $0<|\alpha|<1$. Conversely, the polynomial $P(x_m,T)-1$ has the
simple root $1$, since its derivative there is $t+x_m\ne0$, so it has a root
different from $1$. Keeping $y_0=\dots=y_m=1$ and choosing that root gives a
transcendental center.
\end{example}

Finally we let one algebraic relation choose both ends. Here the mark is fixed
and the history varies.

\needspace{16\baselineskip}
\begin{corollary}\label{ari:cor:line}
Let $c\in\Qbar$ lie in the basin of infinity of $p$ and have a closed disc
neighborhood in the basin that is disjoint from the forward orbits
$\{p^{\circ j}(\omega):j\ge1\}$ of the critical points $\omega$ of $p$. Let $D$
be an open disc about $c$ whose closure lies in that neighborhood, and let
$s\in\Qbar\setminus\{0,1\}$. For every labeling of the inverse branches of the
iterates of $p$ over $D$ and all sufficiently small $|\alpha|>0$, the equation
\begin{equation}\label{ari:eq:line}
  y_0-c=s(u_0-c)
\end{equation}
has exactly one solution history with $u_0\in D$ along that labeling. It is a
simple solution and depends analytically on $\alpha$. If moreover $d>t^6$ and
$\alpha$ is algebraic, then $u_0$ and $y_0$ are transcendental and the ideal of
their algebraic relations over $\Qbar$ is generated by $y_0-c-s(u_0-c)$. If
\eqref{alg:eq:T} holds, the same rule gives the algebraic solution
$u_0=c+B(\alpha)/(s-1)$, $y_0=u_0+B(\alpha)$.
\end{corollary}

Such points $c$ exist. Beyond a large circle $p$ doubles the modulus, so each
critical orbit meets a far annulus $R<|w|<2R$ in finitely many points, and any
algebraic $c$ in the annulus off these points will do.

\begin{proof}
The critical values of $p^{\circ i}$ are among the excluded forward critical
orbits, so all $t^i$ branches of $p^{-i}$ are holomorphic on a simply connected
neighborhood of $\overline D$. A labeling is a compatible choice of these
branches, that is, holomorphic functions $u_i(w)$ with $u_0(w)=w$ and
$p(u_{i+1}(w))=u_i(w)$. They are uniformly bounded by Lemma~\ref{his:lem:bound}.
Let $Z(w,z)$ be the first function of the family of the history $u(w)$. The
truncations in the proof of Proposition~\ref{his:prop:interp} are holomorphic in
$(w,z)$ and converge uniformly near $\overline D\times\{|z|\le r\}$, with bounds
uniform over the labelings. So $Z$ is holomorphic, $Z(w,0)=w$, and
$|Z(w,z)-w|\le C|z|$ near $\overline D$ for $|z|\le r/2$, uniformly in the
labeling. At $z=0$ the function $Z(w,0)-c-s(w-c)=(1-s)(w-c)$ has one simple zero
in $D$. By Rouch\'e's theorem on $\partial D$, for $|\alpha|$ small
the function $Z(w,\alpha)-c-s(w-c)$ has exactly one zero in $D$, counted with
multiplicity. It depends analytically on $\alpha$. This proves the first part,
with $u_0=w$ and $y_0=Z(w,\alpha)$.

Let $d>t^6$ and $\alpha$ algebraic. The center $u_0$ lies in the basin of
infinity, so it is not periodic, and $(u_0,y_0)\notin E_\alpha$. By
Corollary~\ref{ari:cor:pairs} applied to the line \eqref{ari:eq:line}, both
coordinates are transcendental. So the prime ideal of relations of
$(u_0,y_0)$ over $\Qbar$ has height one and contains the irreducible
polynomial $y-c-s(u-c)$, which therefore generates it. In the translation case
$Z(w,\alpha)=w+B(\alpha)$, and \eqref{ari:eq:line} becomes
$(1-s)(w-c)=-B(\alpha)$.
\end{proof}

In the translation case the solution is algebraic for every labeling, although
the center histories are not periodic. With the matching rule, the mark, the
autonomous map and the labeling held fixed, the two cases of
Theorem~\ref{thm:A} lead to opposite arithmetic outcomes.
\section{Fibers of the transport}\label{sec:fibers}

This section prepares the proof of Theorem~\ref{thm:C}. Fix a complex number $x$
with $0<|x|<1$ and write $x_i=x^{d^i}$. Fix a center $u_0$ and a marked value
$y_0$, and consider all center histories $u$ with this first entry such that the
marked history $y=\Phi_x(u)$ starts at $y_0$. We show that, outside the
translation case, these histories have only subexponentially many distinct
prefixes. The count is for pairs of prefixes, before projection to either side.
The mark $x$ and the starts may be arbitrary complex numbers. Throughout this
section \eqref{alg:eq:T} fails.

\subsection{The universal family}
Let $K\subset\C$ be the field generated by the coefficients of $P$. Let
$U_0,U_1,\dots$ be symbols with $U_i=p(U_{i+1})$ and $U_0$ transcendental over
$K$, so that $K[U_0]\subset K[U_1]\subset\cdots$ are polynomial rings. The
formulas \eqref{his:eq:trunc} define a universal family $(H_i^{\rm u})$ with
coefficients in $\bigcup_jK[U_j]$, satisfying $H_i^{\rm u}(0)=U_i$ and the
functional equation \eqref{his:eq:family}. Every family is obtained from it by
specializing the $U_j$ to the entries of the history. Write
$C_k=[z^k]H_0^{\rm u}$. The coefficients of $H_i^{\rm u}$ are obtained from
those of $H_0^{\rm u}$ by shifting the indices of the $U_j$ by $i$.

\begin{lemma}\label{fib:lem:first}
There is a least $b\ge1$ such that $C_b$ is not constant. Then $C_b=R(U_1)$ with
$1\le r:=\deg R<t$. For $h\ge1$ put $L_h=bd^{h-1}$. Then
\begin{enumerate}
\item for $0<k<L_h$, $C_k$ lies in $K[U_{h-1}]$ and has degree less than
$t^{h-1}$ in $U_{h-1}$;
\item $C_{L_h}=A_h(U_h)$ with $\deg A_h=t^h-t+r$.
\end{enumerate}
Consequently
\begin{equation}\label{fib:eq:index}
  \bigl[K(T):K\bigl(p^{\circ h}(T),A_h(T)\bigr)\bigr]\le t-r.
\end{equation}
\end{lemma}

\begin{proof}
If all positive coefficients were constant, then $H_0^{\rm u}=U_0+B(z)$ and
$H_1^{\rm u}=U_1+B(z)$ with $B\in K[[z]]$, and the functional equation would give
$P(z,U_1+B(z^d))=p(U_1)+B(z)$. Since $U_1$ is transcendental, this is an
identity in $T=U_1$, and \eqref{alg:eq:Bcand} makes $B$ a polynomial. This is
\eqref{alg:eq:T}, which we excluded. So $b$ exists.

The coefficients of $H_0^{\rm u}=P(z,H_1^{\rm u}(z^d))$ of order at most $b$
involve only the coefficients of $H_1^{\rm u}$ of index at most $b/d<b$, which
are $U_1$ and constants. In the expansion of $P(z,S)$ with
$S=U_1+(\text{constant terms of positive order})$, the power $U_1^t$ occurs only
from $T^t$ at order $0$. So $C_b$ is a polynomial in $U_1$ of degree at most
$t-1$, and it is not constant. This proves the case $h=1$.

Suppose (1) and (2) hold for $h$. For $0<k\le dL_h$ the coefficient $C_k$ of
$P(z,H_1^{\rm u}(z^d))$ involves the coefficients of $H_1^{\rm u}$ of index at
most $L_h$. By the shifted form of (1), those of positive index below $L_h$ lie
in $K[U_h]$ and have degree less than $t^{h-1}$ in $U_h$, while the constant
coefficient $U_1=p^{\circ(h-1)}(U_h)$ has degree exactly $t^{h-1}$. A term of
$P(z,S)$ is a product of at most $t$ such coefficients. It reaches degree $t^h$
only if it is $U_1^t$, which occurs only at order $0$. So $C_k$ has degree less
than $t^h$ in $U_h$ for $0<k<dL_h=L_{h+1}$, which is (1) for $h+1$. At
$k=L_{h+1}$ the coefficient $A_h(U_{h+1})$ of $H_1^{\rm u}$ of index $L_h$ enters
for the first time. It can only be combined with factors of order $0$, and this
gives the term $p'(U_1)A_h(U_{h+1})$. All other terms lie in $K[U_h]$ with
degree less than $t^h$, so they have degree at most $t^{h+1}-t$ in $U_{h+1}$.
The new term has degree $(t-1)t^h+t^h-t+r=t^{h+1}-t+r$. This is (2) for $h+1$.

Finally $[K(T):K(f(T))]=\deg f$ for every nonconstant polynomial $f$. By the
tower law the index in \eqref{fib:eq:index} divides $t^h$ and $t^h-t+r$, hence
divides their difference $t-r$.
\end{proof}

\subsection{Pairs of blocks}
All histories considered now have the fixed center $u_0$ and the fixed marked
value $y_0$. By Lemma~\ref{his:lem:bound} and
Proposition~\ref{his:prop:interp} their centers and marks are bounded, and their
families satisfy $|H_i|\le C_1$ on $|z|\le r_0$ for constants $C_1,r_0$. In
particular $|y_i-u_i|\le C_2|x_i|$.

Fix a block length $h\ge1$. Let $i$ be a multiple of $h$, and fix a paired
prefix, that is, a pair of prefixes $(u_0,\dots,u_i)$ and $(y_0,\dots,y_i)$,
that occurs in the fiber. Its
\emph{children} are the pairs $(u_{i+h},y_{i+h})$ of histories of the fiber with
this prefix. A child determines the entries between $i$ and $i+h$, since
\[
  u_{i+j}=p^{\circ(h-j)}(u_{i+h}),\qquad y_{i+j}=Q_{i+j,i+h}(y_{i+h}).
\]
So there are at most $t^{2h}$ children. Put $f=p^{\circ h}$.

\begin{lemma}\label{fib:lem:blocks}
There are a finite set $S_h\subset\C$ and constants $C_h,\epsilon_h>0$ such that
a vertex at level $i$ has at most $t-r$ children unless
\begin{equation}\label{fib:eq:visit}
  \dist(u_i,S_h)\le C_he^{-\epsilon_hd^i}.
\end{equation}
\end{lemma}

\begin{proof}
Let $(U,Z)$ and $(V,Z')$ be two children, so $f(U)=f(V)=u_i$. The coefficients of
order at most $L_h$ of the $i$-th family of each child are obtained by
specializing the shifted universal coefficients, which lie in $K[U_{i+h}]$ by
Lemma~\ref{fib:lem:first}. Write them as polynomials $C_j(T)$ in the block
terminal $T=u_{i+h}$, so that $C_0(U)=C_0(V)=u_i$ and $C_{L_h}=A_h$.

Suppose the two children differ in some coefficient, and let $j>0$ be the first
index with $D:=C_j(U)-C_j(V)\ne0$. Both $i$-th families take the value $y_i$ at
$x_i$, and their coefficients of order $m$ are $O(r_0^{-m})$. So
$0<|D|\le C|x_i|$, with $C$ depending on $h$. The resultant
\[
  \Res_V\bigl(f(V)-f(U),\,W-C_j(U)+C_j(V)\bigr)
  =\pm\prod_{f(V')=f(U)}\bigl(W-C_j(U)+C_j(V')\bigr)
\]
is a polynomial in $U$ and $W$, monic in $W$. Divide it by the largest power of
$W$ dividing it, to obtain $G(U,W)$ with $G(U,0)$ not the zero polynomial. Then
$G(U,D)=0$, so $|G(U,0)|\le C'|D|\le C''|x_i|$, because $U$ and $D$ are bounded.
If $G(U,0)$ is a nonzero constant, this is impossible for large $i$. Otherwise
$U$ lies within $C'''|x_i|^{1/\deg G}$ of a zero of $G(\cdot,0)$, and $u_i=f(U)$
lies within a constant times this distance of the image of that zero under
$f$. Since $|x_i|=|x|^{d^i}$, this is \eqref{fib:eq:visit} for a suitable finite
set, after taking the union over the finitely many $j\le L_h$.

So, outside \eqref{fib:eq:visit}, all children $V$ satisfy $f(V)=f(U)$ and
$A_h(V)=A_h(U)$. Let $M(a,b,X)\in K[a,b][X]$ be a polynomial of degree
$e\le t-r$ in $X$ with $M(f(T),A_h(T),T)=0$, obtained from the minimal
polynomial in \eqref{fib:eq:index} by clearing denominators, and let $m_e$ be its
leading coefficient. If $m_e(f(U),A_h(U))\ne0$, then every child $V$ is a root of
the nonzero polynomial $M(f(U),A_h(U),X)$, so there are at most $t-r$ of them.
The finitely many $U$ with $m_e(f(U),A_h(U))=0$ have finitely many images
$f(U)$, which we add to $S_h$.

It remains to show that each $V$ has only one marked partner $Z'$. Let $Z'\ne Z''$
be two marked endpoints over $V$. Both lie within $C_2|x_{i+h}|$ of $V$, and
$Q_{i,i+h}(Z')=Q_{i,i+h}(Z'')=y_i$. The polynomial $Q_{i,i+h}$ differs from $f$
by a polynomial with coefficients $O(|x_i|)$. So the divided difference of
$Q_{i,i+h}$ at $Z',Z''$ vanishes, and comparing it with the divided difference
of $f$ gives $|f'(V)|\le C|x_i|$. Then $V$ is within $C|x_i|^{1/(t^h-1)}$ of a
critical point of $f$, and $u_i=f(V)$ is within a constant times this distance of
a critical value of $f$. Adding the critical values of $f$ to $S_h$ completes
the proof.
\end{proof}

\subsection{The count}
\begin{proposition}\label{fib:prop:count}
Suppose that \eqref{alg:eq:T} fails. For fixed $0<|x|<1$ and fixed starts
$(u_0,y_0)$, the number $N_n$ of distinct pairs of prefixes
$((u_0,\dots,u_n),(y_0,\dots,y_n))$ that extend to a history $u$ with
$\Phi_x(u)_0=y_0$ satisfies $\log N_n=o(n)$.
\end{proposition}

No rate uniform in the starts is claimed.

\begin{proof}
Fix $h$, and call a level $i$, a multiple of $h$, a \emph{visit} to $s\in S_h$
if $|u_i-s|\le C_he^{-\epsilon_hd^i}$.

\emph{Nonperiodic targets.} Let $s\in S_h$ be not periodic for $p$, and let
$G\ge1$. If $i$ and $i+q$ are visits to $s$ with $1\le q\le G$, then
$p^{\circ q}(u_{i+q})=u_i$ gives $|p^{\circ q}(s)-s|\le C_Ge^{-\epsilon_hd^i}$,
because the centers are bounded. Since $p^{\circ q}(s)\ne s$ for these $q$, this
fails for $i\ge i(G)$, uniformly over the fiber. So among the first $n$ levels
there are at most $n/G+i(G)$ visits to nonperiodic targets, on every history of
the fiber. This is $o(n)$ uniformly.

\emph{Periodic targets.} Let $s\in S_h$ be periodic. If $l$ is a visit to $s$,
then $u_j=p^{\circ(l-j)}(u_l)$ lies within $M^{l}C_he^{-\epsilon_hd^l}$ of the
point $p^{\circ(l-j)}(s)$ of the cycle of $s$, for every $j\le l$, where $M$ is a
Lipschitz constant of $p$ on a disc containing all centers. Distinct preimages
under $p$ of the finitely many cycle points are separated by some $\delta>0$.
For large $l$, the fixed center $u_0$ must therefore equal a cycle point, and
induction on $j$ shows that $u_j$ equals the cycle point $p^{\circ(l-j)}(s)$
for all $j\le l$. So a late visit to a periodic target lies inside the initial
segment of $u$ on which $u$ agrees with a periodic history.

We bound the marked prefixes that share such a periodic center segment
$u_0,\dots,u_l$. Let $u^*$ be the periodic history and $z^*$ its marked history.
Then $|y_l-z^*_l|\le2C_2|x_l|$, and propagating with a Lipschitz constant $M$ of
the maps $P_j$ gives $|y_j-z^*_j|\le2C_2M^{l-j}|x_l|$ for $j\le l$. If
$y_0\ne z^*_0$, this bounds $l$. Otherwise let $j\ge1$ be the first index with
$\tau:=y_j-z^*_j\ne0$. Both $y_j$ and $z^*_j$ are roots of
$P(x_{j-1},T)-y_{j-1}$. Write
$P(z,H^*_j(z^d)+T)-P(z,H^*_j(z^d))=\sum_{k\ge1}g_k(z)T^k$, where $(H^*_j)$ is the
family of $u^*$ and $g_t=1$. Only finitely many phases occur. Let $k_0$ be the
least $k$ with $g_k\ne0$. Since $H^*_j(x_{j-1}^d)=z^*_j$, we get
$|g_{k_0}(x_{j-1})|\le C|\tau|$, and hence $|\tau|\ge c|x_{j-1}|^B$ for some
$c>0$ and $B\ge1$, after adjusting the constants for finitely many early $j$.
Comparing with $|\tau|\le2C_2M^{l-j}|x_{j-1}|^{d^{l-j+1}}$ shows that $l-j$ is
bounded. So only boundedly many final marked entries can differ, and there are
boundedly many paired prefixes of length $l$ with a given periodic center
segment.

\emph{Counting.} Partition the paired prefixes of length $n$ according to the
length $l$ of their initial periodic center segment, including the cases where it
is absent or lasts through $n$. There are at most $n+2$ classes. In each class
the paired prefixes through $l$ are boundedly many, and the block containing
$l$ costs at most $t^{2h}$. After it, visits to periodic targets occur only at
boundedly many early levels, and visits to nonperiodic targets occur at $o(n)$
levels uniformly. By Lemma~\ref{fib:lem:blocks} every other vertex has at most
$t-r$ children. Choosing the positions of the exceptional blocks costs
$\exp(o(n))$, their children cost $(t^{2h})^{o(n)}$, and the other blocks cost
$(t-r)^{n/h+O(1)}$. Hence $\limsup_nn^{-1}\log N_n\le h^{-1}\log(t-r)$. Since
$h$ is arbitrary, $\log N_n=o(n)$.
\end{proof}
\section{Algebraic curves in the endpoint set}\label{sec:curves}

We prove Theorem~\ref{thm:C}, except for one local case that is treated in
Section~\ref{sec:unit}. The center of the law is now the power map,
$p(T)=T^t$, so a center history is a coherent sequence of roots
$u_{i+1}^t=u_i$. Recall the endpoint set
\[
  \cT=\{(x,u,y)\in\C^3:\ 0<|x|<1,\ u=u_0,\ y=H_0(x)
  \ \text{for some center history}\ (u_i)\}.
\]
Different points of $\cT$ may come from different histories. An algebraic curve
means an irreducible complex algebraic curve in $\C^3$, with arbitrary complex
coefficients.

The proof has three ingredients. A loop on a curve along which a coherent
choice of roots continues permutes the prefixes of the histories, and
Proposition~\ref{fib:prop:count} allows only subexponentially many of them in a
fiber. Constant centers are handled by Theorem~\ref{thm:A}. Finally, when no
single analytic choice of history works on a piece of the curve, the incidences
are covered by small discs, and their number is too small for positive
Hausdorff dimension.

\subsection{Loops}
Let $\Gamma$ be an algebraic curve and $W$ a connected open subset of its smooth
locus on which $x,u,y$ are holomorphic and $0<|x|<1$. A \emph{realizing choice}
on $W$ is a sequence of holomorphic functions $u_i$ on $W$ with $u_0=u$,
$p(u_{i+1})=u_i$, such that $y=H_0(x)$ for the family of the history
$(u_i(\gamma))$ at every $\gamma\in W$.

\begin{lemma}\label{cur:lem:loop}
Let $p$ be any monic polynomial, let \eqref{alg:eq:T} fail, and let $(u_i)$ be a
realizing choice on $W$. Let $\gamma_0\in W$ and let $G$ be a group of loops at
$\gamma_0$ in the smooth locus of $\Gamma\cap\{0<|x|<1\}$, along which $y$ is
holomorphic and all the $u_i$ continue analytically. Then the orbit of the prefix
$(u_0(\gamma_0),\dots,u_n(\gamma_0))$ under $G$ has $\exp(o(n))$ elements.
\end{lemma}

\begin{proof}
Along a path on which the $u_i$ continue, they stay bounded on compact sets by
Lemma~\ref{his:lem:bound}. The truncations
$P^{[k]}(x,u_k)$ of the proof of Proposition~\ref{his:prop:interp} are then
holomorphic and converge locally uniformly, so the transported value
$H_0(x)$ continues holomorphically. It equals $y$ on $W$, hence along the whole
path. After a loop of $G$ the continued sequence is again a realizing choice at
$\gamma_0$, with the same triple $(x,u,y)(\gamma_0)$. Its marked history is
determined by the history. So the orbit consists of center prefixes of histories
in one fiber of Proposition~\ref{fib:prop:count}, each giving a distinct paired
prefix.
\end{proof}

\begin{remark}\label{cur:rem:winding}
For $p=T^t$ all roots continue along every path on which $u$ has no zero or
pole. A loop along which $u$ winds $w$ times around $0$ multiplies $u_n$ by
$e^{2\pi iw/t^n}$, so the orbit of the prefix of length $n$ under the group it
generates has $t^n/\gcd(t^n,|w|)$ elements. If \eqref{alg:eq:T} fails,
Lemma~\ref{cur:lem:loop} therefore forces $w=0$ for every such loop.
\end{remark}

\begin{proposition}\label{cur:prop:realized}
Let $p=T^t$, let \eqref{alg:eq:T} fail, and let $\Gamma$ be an algebraic curve
with a realizing choice on some open set $W$. Then $u$ is constant on $\Gamma$,
and $\Gamma$ is the curve $u=c$, $y=c+B(x)$ for the first entry $c$ of a history
in $\cE$.
\end{proposition}

\begin{proof}
\emph{Constant center.} If $u=c$ on $\Gamma$, then each $u_i$ is a continuous
function on $W$ with values in the finite set of $t^i$-th roots of $c$, so it is
constant, and the history is fixed. If $x$ were constant on $\Gamma$, so would be
$y=H_0(x)$, and $\Gamma$ would be a point. So $x$ is not constant, and
$y=H_0(x)$ on $W$ makes $H_0$ algebraic over $\C(x)$, because $\Gamma$ lies in
the surface defined by one irreducible relation between $x$ and $y$. By
Theorem~\ref{thm:A} the history lies in $\cE$, $H_0=c+B$, and $\Gamma$ is the
stated curve.

\emph{Varying center.} Suppose that $u$ is not constant. Let $\tilde\Gamma$ be
the normalization of the projective closure of $\Gamma$, a compact Riemann
surface on which $x,u,y$ are meromorphic. Let $E\subset\tilde\Gamma$ be the
finite set of zeros and poles of $u$, poles of $y$, zeros of $x$ and points
over the singular locus. If $x$ is constant, equal to $x_0$ with
$0<|x_0|<1$, then $\tilde\Gamma\setminus E$ is connected and contains $W$, and
$u$ has a zero $\gamma^*$. A small loop about $\gamma^*$, joined to $W$ by a path
in $\tilde\Gamma\setminus E$, is a loop along which all the $u_i$ continue and
$u$ winds $\ord_{\gamma^*}u\ne0$ times. This contradicts
Remark~\ref{cur:rem:winding}.

So $x$ is not constant. Let $V$ be the connected component of
$x^{-1}(\mathbb D)$ that contains $W$. The map $x:V\to\mathbb D$ is proper and
open, hence surjective, and $V\setminus E$ is connected. If $u$ had a zero or a
pole $\gamma^*\in V$, possibly over $x=0$, a small loop about $\gamma^*$ would
give the same contradiction. So $u$ has no zero or pole in $V$. Pick
$\gamma_0\in V$ with $x(\gamma_0)=0$, and continue the realizing choice along a
path in $V\setminus E$ to a punctured disc about $\gamma_0$. Since $u$ is a unit
at $\gamma_0$, the roots $u_i$ extend holomorphically to the whole disc, with
coherent values $u_i(\gamma_0)$, $u_0(\gamma_0)=c\ne0$. The transported value
is bounded near $\gamma_0$, so $y$ has no pole there, and $y$ equals the
transported first entry on the disc. Now $x$ and $u$ are nonconstant algebraic
functions near $\gamma_0$, and $y$ is algebraic over their function field. This
contradicts Theorem~\ref{uni:thm:unit}.
\end{proof}

\subsection{Removing the single choice}
\begin{lemma}\label{cur:lem:cover}
Let $\Lambda$ be a compact space and $(g_\eta)_{\eta\in\Lambda}$ a family of
holomorphic functions on an open disc $\Delta$, continuous in $\eta$ for the
topology of local uniform convergence, with no $g_\eta$ identically zero. For
every compact $K\subset\Delta$ there are $C',m_0>0$ and integers $L,L'\ge1$ such
that for all $\eta$ and $0<\epsilon\le m_0$ the set
$\{s\in K:|g_\eta(s)|\le\epsilon\}$ is covered by $L'$ discs of radius
$C'\epsilon^{1/L}$.
\end{lemma}

\begin{proof}
Fix $\eta$. Choose a closed disc $\Delta_\eta\subset\Delta$ containing $K$ in its
interior, with $g_\eta$ zero-free on $\partial\Delta_\eta$. Let
$\mu_\eta=\min_{\partial\Delta_\eta}|g_\eta|$. For $\eta'$ in a neighborhood
$N_\eta$ of $\eta$, $|g_{\eta'}-g_\eta|<\mu_\eta/2$ on $\partial\Delta_\eta$, so
by Rouch\'e's theorem $g_{\eta'}$ has the same number $k_\eta$ of zeros
$a_1,\dots,a_{k_\eta}$ in $\Delta_\eta$, and $|g_{\eta'}|\ge\mu_\eta/2$ on
$\partial\Delta_\eta$. Write $g_{\eta'}=\prod_j(s-a_j)\varphi$. On
$\partial\Delta_\eta$ we have $|\varphi|\ge c_\eta$, where $c_\eta>0$ depends
only on $\mu_\eta$, $k_\eta$ and the diameter of $\Delta_\eta$, and by the minimum
modulus principle $|\varphi|\ge c_\eta$ on $\Delta_\eta$. So
$|g_{\eta'}(s)|\le\epsilon$ forces $|s-a_j|\le(\epsilon/c_\eta)^{1/k_\eta}$ for
some $j$, and if $k_\eta=0$ it is impossible for $\epsilon<c_\eta$. Cover
$\Lambda$ by finitely many $N_\eta$ and take the largest $k_\eta$ as $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
If \eqref{alg:eq:T} holds, every family is $H_i=u_i+B$, and every complex $u$
is the first entry of a history, so $\cT$ is the surface $y=u+B(x)$. Suppose
that \eqref{alg:eq:T} fails. Each curve $u=c$, $y=c+B(x)$ from $\cE$ lies in
$\cT$ over the punctured disc. Let $\Gamma$ be any other algebraic curve.

Cover the points of $\Gamma$ with $0<|x|<1$, except finitely many points (the
singular points, the zeros and poles of a nonconstant $u$ and the poles of $y$),
by countably many discs $\Delta$ in local parameters $s$, with $x,u,y$
holomorphic on a neighborhood of $\overline\Delta$ and $|x|\le r<1$ there.
Label the histories over $\Delta$ as follows. If $u=c$ is constant, let
$\Lambda$ be the compact set of histories with $u_0=c$. If $u$ is not constant,
fix a branch $\log u$ on $\Delta$, and let $\Lambda$ be the compact set of
sequences of roots of unity with $\eta_0=1$, $\eta_{i+1}^t=\eta_i$, so that
$u_i=\eta_i\exp(t^{-i}\log u)$. For $\eta\in\Lambda$ let $g_\eta(s)$ be the
transported value at $x(s)$ of the history labeled $\eta$, minus $y(s)$. It is
holomorphic on $\Delta$ and continuous in $\eta$.

If some $g_\eta$ vanishes identically, then $\eta$ is a realizing choice and
$\Gamma$ is a listed curve by Proposition~\ref{cur:prop:realized}. Otherwise
Lemma~\ref{cur:lem:cover} applies on a compact subdisc $K$. If two labels agree
through level $n$, their $n$-th families have the same center and are bounded
near $0$, so they differ by $O(|z|)$ there. Composing with
$P^{[n]}(x,\cdot)$, which has Lipschitz constant $O(C^n)$ on bounded sets,
gives
\[
  |g_\eta-g_{\eta'}|\le\epsilon_n:=C^{n+1}r^{d^n}\quad\text{on }K.
\]
Choose one label for each of the at most $t^n$ prefixes of length $n$. Every
point of $\cT\cap\Gamma$ over $K$ lies in $\{|g_{\eta'}|\le\epsilon_n\}$ for one of
these labels, so it is covered by $t^nL'$ discs of radius
$C'\epsilon_n^{1/L}$. For every $\delta>0$,
$t^nL'(2C'\epsilon_n^{1/L})^\delta\to0$, since $\epsilon_n$ decays doubly
exponentially. So the intersection over $K$ has Hausdorff dimension $0$, and so
does $\Gamma\cap\cT$, a countable union of such sets and finitely many points.

If $x$ and $u$ are both constant on $\Gamma$, then $y$ is not, and no $g_\eta$
is identically zero, so the same argument applies.

Finally, a curve with a relatively open arc in $\cT$ has an intersection of
positive dimension, so it has a realizing choice on some chart, and it is a
listed curve.
\end{proof}

The theorem asserts neither discreteness nor finiteness of the intersections.
Countably many isolated points fit the alternative of dimension zero.

\begin{corollary}\label{cur:cor:trdeg}
Let $p=T^t$ and let \eqref{alg:eq:T} fail. Let $\gamma\mapsto(x,u,y)(\gamma)$ be
a nonconstant holomorphic map from a disc into $\cT$ whose image does not lie on
a listed curve. Then the three coordinate functions have transcendence degree at
least $2$ over $\C$.
\end{corollary}

\begin{proof}
Transcendence degree $0$ means a constant map. If it were $1$, the Zariski
closure of the image would be an algebraic curve containing a relatively open
arc of the image, which lies in $\cT$. By Theorem~\ref{thm:C} the curve is a
listed one.
\end{proof}

The corollary concerns the three functions together. It does not assert that
they are independent.

\begin{corollary}\label{cur:cor:match}
Let $p=T^t$ and let \eqref{alg:eq:T} fail. Let $|c|>1$ and $s\ne0,1$. Let
$x\mapsto(u(x),y(x))$ be holomorphic near $0$ with $u(0)=y(0)=c$, with
$(x,u(x),y(x))\in\cT$ for small $x\ne0$, and with $y-c=s(u-c)$. Then $u$ and
$y$ are transcendental over $\C(x)$.
\end{corollary}

Such solutions exist for every labeling, by the construction in the proof of
Corollary~\ref{ari:cor:line}.

\begin{proof}
If one of $u,y$ is algebraic over $\C(x)$, so is the other. Then the germ of
$x\mapsto(x,u(x),y(x))$ lies on an algebraic curve with an open arc in $\cT$, a
listed curve. So $u$ is constant and equal to a periodic point of $T^t$, which
has modulus $0$ or $1$. This contradicts $u(0)=c$.
\end{proof}
\section{A moving nonzero center}\label{sec:unit}

This section proves the local statement used at the end of the proof of
Proposition~\ref{cur:prop:realized}. A moving center that stays away from $0$
admits no loop with nonzero winding, so the monodromy argument gives nothing.
Instead we read the Taylor coefficients of the transported value with a
valuation at a prime dividing $t$. The exponents of the center that occur in the
universal family acquire larger and larger powers of that prime in their
denominators, and the order at which a new power first appears is multiplied by
$d$ at each step. This forces coefficients whose valuations decrease faster than
linearly, which an algebraic function does not have.

\begin{theorem}\label{uni:thm:unit}
Let $P\in\C[z,T]$ be monic of degree $t$ in $T$ with $P(0,T)=T^t$, and assume
that \eqref{alg:eq:T} fails for every $B\in\C[z]$. Let $x$ and $u$ be
nonconstant algebraic functions on a complex curve near a point $\gamma_0$ with
$x(\gamma_0)=0$ and $u(\gamma_0)=c\ne0$. Let $u_i$ be holomorphic functions near
$\gamma_0$ with $u_0=u$ and $u_{i+1}^t=u_i$. Then the transported value
$y=H_0(x)$ of the history $(u_i)$ is transcendental over the function field of
the curve.
\end{theorem}

\subsection{Normal form}
Choose a local parameter $s$ at $\gamma_0$ with
\[
  u=c(1+s^e),\qquad x=as^bL(s),\qquad a\ne0,\ L(0)=1,\ b,e\ge1.
\]
This is possible by extracting an $e$-th root of a unit. Since $s$ is algebraic
over $\C(u)$, the function field of the curve and $\C(s)$ have the same
algebraic closure, and it suffices to show that $y$ is transcendental over
$\C(s)$. The functions $x$ and $L$ are algebraic over $\C(s)$. The coherent roots
are given by a homomorphism $\chi:\Z[1/t]\to\C^*$ with $\chi(1)=c$, through
\[
  u_i=\chi(t^{-i})(1+s^e)^{1/t^i}.
\]
For $r\in\Z[1/t]$ we interpret $Y^r$ as $\chi(r)(1+s^e)^r$, expanded by the
binomial series.

\subsection{First appearances of denominators}
Let $\mathcal R=\bigcup_i\C[Y^{1/t^i}]$. Define $A_j\in\mathcal R$ by
\[
  H(X,Y)=\sum_{j\ge0}A_j(Y)X^j=P\bigl(X,H(X^d,Y^{1/t})\bigr),\qquad A_0=Y.
\]
This is the universal family of Section~\ref{sec:fibers} with $U_i=Y^{1/t^i}$.
For $j>0$ every exponent $r$ occurring in $A_j$ satisfies $0\le r<1$. Indeed, a
term of positive order coming from $T^t$ uses at least one factor of positive
order, whose exponents are less than $1/t$ by induction, and the lower powers
$T^k$ give exponents at most $k/t$.

\begin{lemma}\label{uni:lem:spec}
On a small disc in $s$, $y(s)=\sum_jA_j(u(s))x(s)^j$, the series converging
uniformly. In particular $[s^N]y$ is a finite sum of contributions of the terms
with $j\le N/b$.
\end{lemma}

\begin{proof}
On a small closed disc the roots $u_i(s)$ are bounded uniformly in $i$. By
Proposition~\ref{his:prop:interp} the families of the histories $(u_i(s))$ are
bounded by a constant $C_1$ on $|X|\le r_0$, uniformly in $s$. Their
coefficients are the specializations $A_j(u(s))$, so
$|A_j(u(s))|\le C_1r_0^{-j}$. For $|x(s)|\le r_0/2$ the series converges
uniformly in $s$, and each term is holomorphic. The term of order $j$ vanishes to
order $bj$ at $s=0$.
\end{proof}

If no exponent in $(0,1)$ occurs, then $H=Y+B(X)$ with constant coefficients,
and the functional equation becomes $P(X,T+B(X^d))=T^t+B(X)$ with
$T=Y^{1/t}$. By \eqref{alg:eq:Bcand} $B$ is a polynomial, which we excluded. So
some exponent in $(0,1)$ occurs. Its reduced denominator is a power of $t$
greater than $1$. Fix a prime $\ell$ dividing it and put $V=v_\ell(t)\ge1$.

Give $r\in\Z[1/t]$ the \emph{level} $\max(0,-v_\ell(r))$. The level of a sum is
at most the largest level of the summands. Replacing $Y$ by $Y^{1/t}$ raises a
positive level by exactly $V$ and turns level $0$ into a level at most $V$. For
$m\ge1$ let $J(m)$ be the least $j$ such that $A_j$ has a term of level at least
$m$. It is nondecreasing in $m$.

\begin{lemma}\label{uni:lem:J}
For $m\ge1$, $J(m+V)=dJ(m)$. All $J(m)$ are finite. The part of level at least
$m+V$ of $A_{dJ(m)}$ is $t\sum c_rY^{1+(r-1)/t}$, where $\sum c_rY^r$ is the part
of level at least $m$ of $A_{J(m)}$.
\end{lemma}

\begin{proof}
A term of $A_j$ of level at least $m+V$ must use a factor
$A_{j'}(Y^{1/t})X^{dj'}$ with a term of level at least $m$ in $A_{j'}$, since the
coefficients of $P$ have exponent $0$ and level $0$ becomes at most $V$. So
$j\ge dJ(m)$. At order $j=dJ(m)$ such a factor can only be combined with factors
of order $0$, and with the coefficient of $X^0$ in $P$. Since $P(0,T)=T^t$, this
gives $tY^{(t-1)/t}A_{J(m)}(Y^{1/t})$. A term $c_rY^r$ of level $m'\ge m$ becomes
$tc_rY^{1+(r-1)/t}$, of level exactly $m'+V$, and distinct $r$ give distinct
exponents. All other terms of order $dJ(m)$ have level less than $m+V$. This
proves the formula and $J(m+V)=dJ(m)$. Since an exponent of positive level
occurs, $J(1)<\infty$, and $J(m)\le J(1+kV)=d^kJ(1)$ for $1+kV\ge m$.
\end{proof}

Extend $j_l=J(l)$ to all integers $l$ by $j_{l+V}=dj_l$. These are positive real
numbers, $j_l\to0$ as $l\to-\infty$, and $j_l$ grows exponentially as
$l\to\infty$. Choose $R>J(1)$ outside the countable set of numbers
$(j_l-j_{l'})/(l-l')$. Then $Rl-j_l$ tends to $-\infty$ at both ends and has a
unique maximum at some integer $m$. Since $R-j_1>0>Rl-j_l$ for $l\le0$, we have
$m\ge1$. Since $R(m+1)-j_{m+1}<Rm-j_m$, we have $j_{m+1}>j_m$. So at order
$J=j_m$ the largest level occurring is exactly $m$. Let
\[
  C(Y)=\sum_{r\in I}c_rY^r
\]
be the part of level $m$ of $A_J$, with $I$ finite and $c_r\ne0$. For $n\ge1$ put
\[
  m_n=m+nV,\qquad J_n=Jd^n,\qquad \theta_r=1+\frac{r-1}{t^n}\quad(r\in I).
\]
By Lemma~\ref{uni:lem:J}, $J(m_n)=J_n$ and $J(m_n+1)=d^nj_{m+1}\ge J_n+d^n$.

Recall from Section~\ref{sec:histories} that $P^{[n]}(X,T)$ is the composition of
$P$ with inputs $X,X^d,\dots,X^{d^{n-1}}$, the earliest outside. Then
$P^{[n]}(0,T)=T^{t^n}$.

\begin{lemma}\label{uni:lem:part}
Modulo $X^{J_n+d^n}$ the part of level $m_n$ of $H$ is
\begin{equation}\label{uni:eq:part}
  X^{J_n}C\bigl(Y^{1/t^n}\bigr)\,\partial_TP^{[n]}\bigl(X,Y^{1/t^n}\bigr),
\end{equation}
and $H$ has no terms of level greater than $m_n$ there. The coefficient of
$X^{J_n}$ in \eqref{uni:eq:part} is $t^n\sum_{r\in I}c_rY^{\theta_r}$.
\end{lemma}

\begin{proof}
Iterating the functional equation gives
$H(X,Y)=P^{[n]}(X,H(X^{d^n},Y^{1/t^n}))$. Write
$H(X^{d^n},Y^{1/t^n})=Y^{1/t^n}+\delta$ with
$\delta=\sum_{j\ge1}A_j(Y^{1/t^n})X^{d^nj}$, and expand $P^{[n]}$ in powers of
$\delta$. The coefficients $\partial_T^kP^{[n]}(X,Y^{1/t^n})$ have exponents in
$t^{-n}\Z_{\ge0}$, of level at most $nV$. Modulo $X^{d^n(J+1)}$ only the terms of
$\delta$ with $j\le J$ matter, and a term with $j=J$ can occur only linearly. The
terms of $A_j$ with $j<J$ have level less than $m$, so after the substitution
their level is less than $m_n$. A term $c_rY^r$ of $A_J$ of level $m$ becomes a
term of level exactly $m_n$, and multiplying it by $Y^{q/t^n}$ with
$q\in\Z_{\ge0}$ keeps the level $m_n$, because $v_\ell(r)<0\le v_\ell(q)$. Terms
of $A_J$ of lower level give lower levels. This proves \eqref{uni:eq:part}. The
absence of higher levels is $J(m_n+1)\ge J_n+d^n$. Finally
$\partial_TP^{[n]}(0,T)=t^nT^{t^n-1}$.
\end{proof}

\subsection{Valuations}
Extend $v_\ell$ to a real-valued nonarchimedean valuation $v$ of $\C$, for
instance by a Gauss valuation on a transcendence basis of $\C$ over $\Q$ and an
extension to the algebraic closure. We apply $v$ only to finite algebraic
expressions in the formal coefficients, never to a complex limit. Since
$\chi(r)^{t^i}=c^{rt^i}$ for $r\in t^{-i}\Z$, we have $v(\chi(r))=rv(c)$, which
is bounded for $0\le r\le1$.

\begin{lemma}\label{uni:lem:alg}
If $f(s)=\sum f_is^i\in\C[[s]]$ is algebraic over $\C(s)$, then
$v(f_i)\ge-C(i+1)$ for some $C$. In particular $v([s^q]L^j)\ge-Cq$ for all $j$.
\end{lemma}

\begin{proof}
Let $D(s,T)$ be the minimal polynomial of $f$ over $\C(s)$, with coefficients in
$\C[s]$, and $h=\ord_sD_T(s,f)$. Write $f=f_{<k}+s^kg$ with $k>h$. Then
$D_T(s,f_{<k})$ has order exactly $h$ and $D(s,f_{<k})$ has order at least
$k+h$. Hence
$\hat D(s,W)=s^{-k-h}D(s,f_{<k}+s^kW)$ is a polynomial whose linear coefficient
in $W$ is a unit and whose higher coefficients vanish at $s=0$. So $g$ is the
solution of $\hat D(s,g)=0$ given by the implicit function theorem. Write
$g=g(0)+W'$ and solve for $W'$:
$W'=\sum\beta_{iq}s^qW'^i$, a finite sum over pairs $(i,q)$ with $q\ge1$, or with
$q=0$ and $i\ge2$. Substitute $W'=\lambda W''$ and $s=\mu s''$. Choose
$\lambda$ with $v(\beta_{i0}\lambda^{i-1})\ge0$ for $i\ge2$, and then $\mu$ with
$v(\beta_{iq}\lambda^{i-1}\mu^q)\ge0$ for $q\ge1$. All coefficients of the new
equation are integral, and its coefficient recursion for $W''$ expresses each
coefficient through earlier ones. So $W''$ has integral coefficients, and
$v(g_i)\ge v(\lambda)-iv(\mu)$. This proves the bound for $f$. For $L$, which
is algebraic with $L(0)=1$, the same bound shows that $L(\mu s)$ has integral
coefficients for a suitable $\mu$, hence so has $L(\mu s)^j$.
\end{proof}

\begin{lemma}\label{uni:lem:coef}
There is $C\ge0$ such that for all $j,\delta,h,n$,
\begin{equation}\label{uni:eq:coef}
  v\bigl([Y^r]A_j\bigr)\ge-Cj,\qquad
  v\bigl([X^\delta T^h]\,t^{-n}\partial_TP^{[n]}\bigr)\ge-C\delta.
\end{equation}
\end{lemma}

\begin{proof}
Write $P=T^t+\sum_{k<t}p_k(X)T^k$ with $p_k(0)=0$, and let $C_0\ge0$ bound
$-v$ of the coefficients of the $p_k$. In the recursion for $A_j$ the top power
$T^t$ has coefficient $1$, and every other choice uses a coefficient of some
$p_k$ of positive degree in $X$. Counting these choices gives the first bound
with $C=C_0$. Next,
$t^{-n}\partial_TP^{[n]}=\prod_{i<n}t^{-1}P_T(X^{d^i},Q^{(i)})$ with inner
compositions $Q^{(i)}$. In $t^{-1}P_T(X,W)=W^{t-1}+\sum_{k<t}(k/t)p_k(X)W^{k-1}$
the top coefficient is $1$, and each other coefficient costs at most $V+C_0$
and at least one degree in $X$. The same count inside each $Q^{(i)}$ gives the
second bound with $C=V+C_0$.
\end{proof}

\subsection{A large coefficient}
Let $n$ be large and put
\[
  N=bJ_n+ek=RbnVd^n+O(1),
\]
for $|I|$ consecutive values of $k$. In $[s^N]y$, the term of order $J_n$ with
the factor $L^{J_n}(0)=1$ and the part of level $m_n$ contributes, by
Lemma~\ref{uni:lem:part},
\begin{equation}\label{uni:eq:main}
  t^na^{J_n}\sum_{r\in I}c_r\chi(\theta_r)\binom{\theta_r}{k}.
\end{equation}

\begin{lemma}\label{uni:lem:vdm}
For at least one of the $|I|$ values of $k$, the valuation of
\eqref{uni:eq:main} is
\begin{equation}\label{uni:eq:val}
  nV+J_nv(a)-m_nk-v(k!)+O(1).
\end{equation}
\end{lemma}

\begin{proof}
Each $\theta_r$ has level $m_n$, so $v(\theta_r-j)=-m_n$ for every integer $j$.
Multiply the sum for $k$ by $\ell^{m_nk}k!$, and put $Z_r=\ell^{m_n}\theta_r$, a
unit. If the first value is $k_0$, factor
$F_r=c_r\chi(\theta_r)\prod_{j<k_0}(Z_r-\ell^{m_n}j)$ out of the $r$-th term.
These factors have bounded valuations. The remaining matrix has entries
$\pi_i(Z_r)$, where
$\pi_i(Z)=\prod_{j=0}^{i-1}(Z-\ell^{m_n}(k_0+j))$ is monic of degree $i$ with
integral coefficients. Its determinant is the Vandermonde determinant of the
$Z_r$, and $v(Z_r-Z_{r'})=m_n+v_\ell(r-r')-nV=m+v_\ell(r-r')$ does not depend on
$n$. So the inverse matrix has entries of valuation bounded below, and the
vector of row sums, which is the matrix times $(F_r)$, cannot have all its
entries of large valuation. Each row sum has valuation at least
$\min_rv(F_r)$.
\end{proof}

\subsection{Separation from the other contributions}
A term of $[s^N]y$ comes from an order $j$, an exponent $r$ of $A_j$ of some
level $m'$, an extra degree $q\ge0$ from $L^j$, and the binomial index
$k'=(N-bj-q)/e$, which must be a nonnegative integer. Its valuation is
\[
  v([Y^r]A_j)+v(\chi(r))+jv(a)+v([s^q]L^j)+v\tbinom r{k'}.
\]
For $m'\ge1$ the last term is exactly $-m'k'-v(k'!)$, and for $m'=0$ it is at
least $-v(k'!)$. We show that every term other than those in
\eqref{uni:eq:main} has valuation larger than \eqref{uni:eq:val} by a quantity
tending to infinity.

\emph{Level $m_n$, order $J_n+\delta$ with $0\le\delta<d^n$.} Here
$e(k-k')=b\delta+q$, and $k-k'\ge1$ unless the term belongs to
\eqref{uni:eq:main}. By Lemma~\ref{uni:lem:part} and \eqref{uni:eq:coef} the
coefficient has valuation at least $nV-C\delta$. Using
$v(k!)\ge v(k'!)$ and Lemma~\ref{uni:lem:alg}, the difference from
\eqref{uni:eq:val} is at least $m_n(k-k')-C(\delta+q)-O(1)\ge(m_n-Ce)(k-k')-O(1)$,
which tends to infinity.

\emph{Level $m_n$, order $j\ge J_n+d^n$.} The first bound in \eqref{uni:eq:coef}
loses $C(J_n+\delta+q)+nV$ instead. Since $\delta\ge d^n$ we have
$J_n\le J\delta$, so this loss is at most $C(J+1)e(k-k')+nV$, while the gain is
$m_n(k-k')$ with $k-k'\ge d^n/e$. The difference tends to infinity.

\emph{Other levels.} Let $\gamma=1/(\ell-1)$, so $v(k'!)\le\gamma k'$ and
$v(k!)=\gamma k+O(\log N)$. Terms of bounded level have valuation at least
$-O(N)$, while \eqref{uni:eq:val} is at most $-cnN$ for some $c>0$. For a level
$m'\ne m_n$ beyond a fixed bound, a term of order $j\ge J(m')$ has valuation at
least $-C(j+q)-(m'+\gamma)(N-bj-q)/e$. Each extra unit of $j-J(m')$ or $q$ gains
a multiple of $m'$ and costs a bounded amount, so the valuation is at least
\begin{equation}\label{uni:eq:other}
  -(m'+\gamma)\bigl(N-bJ(m')\bigr)/e-CJ(m')-C.
\end{equation}
Write $m'=nV+l$, so $J(m')=d^nj_l$, and only levels with $bJ(m')\le N$ occur,
which gives $|l|=O(n)$. A direct computation gives
\begin{align*}
  &\frac{(m_n+\gamma)(N-bJ_n)-(m'+\gamma)(N-bJ(m'))}{bd^n}\\
  &\qquad=nV\bigl[(Rm-j_m)-(Rl-j_l)\bigr]+(l+\gamma)j_l-(m+\gamma)j_m
  +O\Bigl(\frac{|l-m|}{d^n}\Bigr).
\end{align*}
The bracket divided by $1+j_l$ has a positive lower bound $\eta$ over $l\ne m$,
by the strict maximum and the behavior of $Rl-j_l$ at both ends. The term
$(l+\gamma)j_l$ is bounded below. So the left side is at least
$\eta nV(1+j_l)-O(1)$. Comparing \eqref{uni:eq:other} with \eqref{uni:eq:val},
written as $-(m_n+\gamma)(N-bJ_n)/e+O(J_n+n+\log N)$, the remaining costs
$O(d^n(1+j_l)+n+\log N)$ are absorbed by the gain
$bd^n\eta nV(1+j_l)/e$.

\begin{proof}[Proof of Theorem~\ref{uni:thm:unit}]
For the value of $k$ given by Lemma~\ref{uni:lem:vdm}, the coefficient $[s^N]y$
has valuation \eqref{uni:eq:val}. Since $k\sim RbnVd^n/e$ and $N\sim RbnVd^n$,
this valuation divided by $N$ tends to $-\infty$. This contradicts
Lemma~\ref{uni:lem:alg} if $y$ is algebraic over $\C(s)$.
\end{proof}

The proof uses arbitrarily many Taylor coefficients of a moving center. It
requires no inequality between $d$ and $t$, and it says nothing about the
evaluation of one fixed history.
\section{Central degeneration}\label{sec:center}

We prove Theorem~\ref{thm:D}. Throughout, $p(T)=T^t$ and $\alpha$ is a complex
number with $0<|\alpha|<1$. The only center history with $u_0=0$ is the zero
history, and its first function is the normalized solution $F$ of
$F(z)=P(z,F(z^d))$, $F(0)=0$. We write $F_j=F(x_j)$, $\kappa=\log(1/|\alpha|)$,
and use the notation $P_j$, $Q_{i,n}$, $Q_n$ of Section~\ref{sec:histories}.

\subsection{Logarithmic leaves}
Fix roots of unity $\eta_j$ with $\eta_0=1$ and $\eta_{j+1}^t=\eta_j$, and put
\[
  u_j(s)=\eta_je^{s/t^j},\qquad y_j(s)=\lim_{n\to\infty}Q_{j,n}\bigl(u_n(s)\bigr),
  \qquad h(s)=y_0(s).
\]
So $y(s)=\Phi_\alpha(u(s))$, and $h(s)$ is the marked value of the center history
$u(s)$ with $u_0=e^s$. Every center history with $u_0\ne0$ arises on some leaf.
Continuing once around $u_0=0$ replaces $s$ by $s+2\pi i$. The $j$-th tail
$s\mapsto y_j(s)$ is a logarithmic leaf for the mark $x_j$, in the parameter
$s/t^j$ shifted by a constant.

\begin{lemma}\label{cen:lem:leaf}
Each leaf $h$ is an entire function of $s$, and uniformly in the labels and in
$\Im s$,
\begin{equation}\label{cen:eq:asym}
  h(s)\to F_0\ (\Re s\to-\infty),\qquad e^{-s}h(s)\to1\ (\Re s\to+\infty),
  \qquad |h(s)|\le C\max(1,e^{\Re s}).
\end{equation}
\end{lemma}

\begin{proof}
On compact sets of $s$ the centers are bounded, and the truncations
$Q_n(u_n(s))$ are holomorphic and converge locally uniformly by the proof of
Proposition~\ref{his:prop:interp}. So $h$ is entire. Let $N\ge n$ and consider
the two monic polynomials $Q_N(T)$ and $Q_n(T^{t^{N-n}})$ of degree $t^N$. For
$|T|=1$, $T$ is the $N$-th entry of a history with $|u_0|=1$, and
$Q_N(T)=Q_n(Q_{n,N}(T))$. By the bounds in the proof of
Proposition~\ref{his:prop:interp} at the point $z=x_n$,
$|Q_{n,N}(T)-T^{t^{N-n}}|\le\sum_{h\ge0}L^{h+1}|x_{n+h}|$, and $Q_n$ has Lipschitz
constant at most $L^n$ on the relevant disc. So
$|Q_N(T)-Q_n(T^{t^{N-n}})|\le\epsilon_n$ on $|T|=1$, with $\epsilon_n\to0$
independent of $N$. The difference has degree less than $t^N$. The maximum
principle inside the unit circle, and for the difference divided by $T^{t^N}$
outside it, gives
$|Q_N(T)-Q_n(T^{t^{N-n}})|\le\epsilon_n\max(1,|T|^{t^N})$. Put $T=u_N(s)$, so that
$|T|^{t^N}=e^{\Re s}$, and let $N\to\infty$:
\[
  \bigl|h(s)-Q_n(u_n(s))\bigr|\le\epsilon_n\max(1,e^{\Re s}).
\]
For fixed $n$, $Q_n(u_n(s))\to Q_n(0)$ as $\Re s\to-\infty$ and
$e^{-s}Q_n(u_n(s))\to1$ as $\Re s\to+\infty$, uniformly in the labels, and
$Q_n(0)\to F_0$ as $n\to\infty$. This gives \eqref{cen:eq:asym}.
\end{proof}

\begin{lemma}\label{cen:lem:asym}
$F_0$ is the only finite asymptotic value of $h$. It is attained along the
negative real axis.
\end{lemma}

\begin{proof}
Let $s(\tau)$ be a path tending to infinity with $h(s(\tau))\to b\ne F_0$. By
\eqref{cen:eq:asym}, for large $\tau$ the path stays in a strip
$|\Re s|\le K$. Choose $s_k=s(\tau_k)\to\infty$. The functions
$w\mapsto h(s_k+w)$ are locally bounded by \eqref{cen:eq:asym}, so a subsequence
converges locally uniformly to an entire $g$ with $g(0)=b$. By
\eqref{cen:eq:asym} again $g$ is not constant. Choose $\rho>0$ with $g\ne b$ on
$|w|=\rho$. For large $k$, $|h-b|$ is bounded below on the circle
$|s-s_k|=\rho$, which the path must cross after $\tau_k$. This contradicts
$h(s(\tau))\to b$.
\end{proof}

If \eqref{alg:eq:T} holds, then $F=B$ and $h(s)=e^s+B(\alpha)=F_0+e^s$. From now
on we assume that \eqref{alg:eq:T} fails.

\subsection{The recentered law}
Put
\[
  D(z,W)=P\bigl(z,F(z^d)+W\bigr)-F(z)=\sum_{k=1}^tb_k(z)W^k,\qquad
  G_j=y_j-F_j.
\]
Then $G_j=D(x_j,G_{j+1})$ and $b_t=1$. The constant term vanishes by the
functional equation of $F$. Each nonzero $b_k$ has a first term $a_kz^{\nu_k}$,
with $a_k\ne0$, and $\nu_k>0$ for $k<t$ because $P(0,T)=T^t$. Below, sums and
minima over $k$ run over the indices with $b_k\ne0$. (In this section $a_k$
denotes these coefficients. The letter $\alpha$ is reserved for the mark.) Let
$m$ be the least such index.

\begin{lemma}\label{cen:lem:m}
$m<t$. If $m>1$, then $F$ is a polynomial.
\end{lemma}

\begin{proof}
If $m=t$, then $P(z,T)=F(z)+(T-F(z^d))^t$, and comparing the coefficients of
$T^{t-1}$ shows that $F$ is a polynomial. Then \eqref{alg:eq:T} holds with
$B=F$. If $m>1$, then $b_1=P_T(z,F(z^d))$ vanishes identically, so $F(z^d)$ is
algebraic over $\C(z)$, and so is $F$. By Theorem~\ref{thm:A} applied to the
zero history, $F$ is a polynomial.
\end{proof}

The converse fails: the law $z-z^{dt}+T^t$ has $F=z$ and $m=1$
(Example~\ref{mon:ex:matched}).

\subsection{Exact returns}
Put $\gamma=\min_{k<t}\nu_k/(t-k)>0$. Fix a logarithm of $\alpha$ and use it for
all powers $x_j^\gamma$.

\begin{lemma}\label{cen:lem:return}
On every leaf there are centers $e^s\ne0$, tending to $0$, with $h(s)=F_0$ and
$y_j(s)=F_j$ for $j\le N$, for arbitrarily large $N$.
\end{lemma}

\begin{proof}
Parametrize the leaf near level $N+1$ by $u_{N+1}=x_N^\gamma w$, with $w$ in a
compact disc avoiding $0$. This is a holomorphic change of variable
$s=t^{N+1}\log(x_N^\gamma w/\eta_{N+1})$. We claim
$G_{N+1}/x_N^\gamma\to w$ uniformly. Fix $H\ge1$ with $\gamma/t^{H-1}<d^H$. Then
$|u_{N+H}|\asymp|x_N|^{\gamma/t^{H-1}}$, which is larger than $|x_{N+H}|=|x_N|^{d^H}$
by an unbounded factor. Since $y_j=u_j+O(|x_j|)$ and $F_j=O(|x_j|)$, we get
$G_{N+H}=u_{N+H}(1+o(1))$. For $N<j<N+H$ we have
$|u_{j+1}|/|x_j|^\gamma\to\infty$, so in $D(x_j,G_{j+1})$ every term
$b_k(x_j)G_{j+1}^k$ with $k<t$ is negligible against $G_{j+1}^t$. Descending
gives the claim. Consequently
\[
  \frac{G_N}{x_N^{t\gamma}}\longrightarrow w^t+\sum_{k<t,\ \nu_k=\gamma(t-k)}a_kw^k
\]
uniformly. The limit is not a monomial, so it has a nonzero root. Take the disc
about such a root, with zero-free boundary. By Rouch\'e's theorem $G_N$ has a
zero inside for large $N$, and then $G_j=D(x_j,0)=0$ for all $j\le N$. As
$N\to\infty$ the centers $e^s=u_{N+1}^{t^{N+1}}$ tend to $0$.
\end{proof}

These centers need not be algebraic. No lower bound for $|h(s)-F_0|$ holds
uniformly over all small nonzero centers.

\subsection{Value distribution and critical values}
\begin{lemma}\label{cen:lem:values}
Every leaf and every tail of a leaf takes every complex value infinitely often.
\end{lemma}

\begin{proof}
Suppose $h-b$ has finitely many zeros. Then $h-b=A(s)e^{g(s)}$ with a nonzero
polynomial $A$ and an entire $g$. By \eqref{cen:eq:asym},
$\Re g\le O(1+|s|)$ on large circles. The mean of $\Re g$ over a circle is
$\Re g(0)$, so the mean of $|\Re g|$ is $O(1+|s|)$. The Fourier coefficients of
$\Re g$ on circles of radius $\rho$ give $|[s^n]g|\rho^n=O(\rho)$, so $g$ is
linear. Since $h$ is bounded on the imaginary axis, the linear coefficient is
real and $A$ is constant. Then \eqref{cen:eq:asym} gives $h=F_0+e^s$, which never
takes the value $F_0$. This contradicts Lemma~\ref{cen:lem:return}. The tails
are leaves for the marks $x_j$, so the same holds for them.
\end{proof}

\begin{lemma}\label{cen:lem:crit}
For every leaf,
\begin{equation}\label{cen:eq:deriv}
  h'(s)=e^s\prod_{j\ge0}\frac{P_j'(y_{j+1}(s))}{t\,u_{j+1}(s)^{t-1}},
\end{equation}
the product converging locally uniformly. The critical values of $h$ are exactly
the elements of $\cB=\bigcup_{j\ge0}Q_{j+1}(\Crit P_j)$, and they tend to $F_0$
as $j\to\infty$.
\end{lemma}

\begin{proof}
On compact sets of $s$, $y_n-u_n=O(|x_n|)$, and by Cauchy's estimate the same
holds for the derivatives. Since $u_n'=u_n/t^n$ and $|x_n|$ decays doubly
exponentially, $y_n'/u_n'\to1$. The chain rule applied to $h=Q_n(y_n)$, together
with $\prod_{j<n}tu_{j+1}^{t-1}\cdot u_n'=u_n^{t^n}=e^s$, gives
\[
  h'(s)=e^s\prod_{j<n}\frac{P_j'(y_{j+1})}{tu_{j+1}^{t-1}}\cdot\frac{y_n'}{u_n'}.
\]
The factors are $1+O(|x_j|)$ locally uniformly, because
$P_j'(T)/t=T^{t-1}+O(|x_j|)$ in its coefficients and $y_{j+1}$ is close to the
nonzero $u_{j+1}$. This proves \eqref{cen:eq:deriv}. So $h'(s)=0$ exactly when
$y_{j+1}(s)\in\Crit P_j$ for some $j$, and then
$h(s)=Q_{j+1}(y_{j+1}(s))\in\cB$. Conversely every point of $\Crit P_j$ is a
value of the tail $y_{j+1}$ by Lemma~\ref{cen:lem:values}. The critical points of
$P_j$ are $O(|x_j|^{1/(t-1)})$, as is their distance to $F_{j+1}=O(|x_{j+1}|)$.
Through the maps $P_0,\dots,P_j$, which are Lipschitz with a common constant $M$
on a tube of radius one about the normalized history, this distance grows at
most by $M^{j+1}$. So the critical values of level $j$ are within
$M^{j+1}O(|x_j|^{1/(t-1)})$ of $F_0$.
\end{proof}

\begin{lemma}\label{cen:lem:acc}
For all large $j$ some element of $Q_{j+1}(\Crit P_j)$ differs from $F_0$. In
particular $\cB$ is infinite and $F_0$ is its unique accumulation point.
\end{lemma}

\begin{proof}
Put $\sigma=\max_{k>m}(\nu_m-\nu_k)/(k-m)$, which is positive because $k=t$
gives $\nu_m/(t-m)>0$, and $\delta=\nu_m+m\sigma$. Then $\nu_k+k\sigma\ge\delta$
for all $k\ge m$, with equality for $k=m$ and for at least one $k>m$. So
\[
  x_j^{-\delta}D(x_j,x_j^\sigma w)\longrightarrow\Lambda(w)
  =\sum_{\nu_k+k\sigma=\delta}a_kw^k
\]
uniformly on compact sets, with derivatives. The polynomial $\Lambda$ has a zero
of order $m$ at $0$ and another distinct root. Counting the zeros of $\Lambda'$
at the roots of $\Lambda$ gives at most $\deg\Lambda-2$ of them, so some
critical point $w_*$ of $\Lambda$ has $\Lambda(w_*)\ne0$. By Hurwitz's theorem
$D(x_j,\cdot)$ has a critical point $W_j\sim x_j^\sigma w_*$ with value
$V_j\sim x_j^\delta\Lambda(w_*)$. Now $F_{j+1}+W_j\in\Crit P_j$, and its image
under $Q_{j+1}$ is $F_0+G_0$, where $G_{j}=V_j$ and $G_i=D(x_i,G_{i+1})$ for
$i<j$.

We show $G_0\ne0$. For a small fixed $\epsilon$ and all late levels $i$, the
term $b_m(x_i)W^m$ dominates the sum of the others by a factor two when
$0<|W|\le\epsilon|x_i|^\sigma$, by the inequalities defining $\sigma$. Then
$D(x_i,W)\ne0$ and $|D(x_i,W)|\le C\epsilon^m|x_i|^\delta\le\epsilon|x_{i-1}|^\sigma$,
because $|x_i|^\delta=|x_{i-1}|^{d\delta}$ and $d\delta>\sigma$. Since
$|V_j|/|x_{j-1}|^\sigma\to0$, the values $G_i$ stay nonzero down to a fixed
level $i_0$. At the finitely many levels below $i_0$ the inputs tend to $0$ as
$j\to\infty$, and each $D(x_i,\cdot)$ has an isolated zero at $0$. So $G_0\ne0$
for large $j$. Together with Lemma~\ref{cen:lem:crit} this proves the claim.
\end{proof}

\subsection{The rate on radii}
Let $\beta=\log(dm)/\log(dt)$, which is less than $1$ by Lemma~\ref{cen:lem:m}.

\begin{lemma}\label{cen:lem:rate}
For $\lambda\in(0,1)$ outside a countable set, put
$R_N=\lambda\kappa(dt)^N$. There are $C>c>0$ such that for all large $N$, every
leaf and every $s$ with $\Re s=-R_N$,
\[
  \exp(-CR_N^\beta)\le|h(s)-F_0|\le\exp(-cR_N^\beta).
\]
\end{lemma}

\begin{proof}
Put $L_i=-\log|G_i|$ and $S_i=L_i/(\kappa d^i)$. On $\Re s=-R_N$ we have
$|u_N|=e^{-R_N/t^N}=|x_N|^\lambda$, and $G_N=u_N+O(|x_N|)$, so $S_N\to\lambda$.
Let $f(q)=\min_k(\nu_k+dkq)$. If a single $k$ attains this minimum at $S_{i+1}$,
its term dominates $D(x_i,G_{i+1})$ and $S_i$ is close to $f(S_{i+1})$. The
function $f$ is strictly increasing and piecewise linear with finitely many
ties, and we take $\lambda$ outside the countable set of iterated preimages of
the ties. Then $S_{N-h}\to f^{\circ h}(\lambda)$ for each fixed $h$, uniformly.
Since $f(q)\ge dq$, we may fix $h$ with $f^{\circ h}(\lambda)$ above any given
threshold $\Theta$.

If $\Theta$ is large and $i$ is a late level with $S_{i+1}\ge\Theta$, then
$|G_{i+1}|\le\epsilon|x_i|^\sigma$, and the dominance used in the proof of
Lemma~\ref{cen:lem:acc} gives
\[
  L_i=mL_{i+1}+\nu_m\kappa d^i+O(1).
\]
In particular $S_i\ge S_{i+1}$, so the threshold is kept, and the last two terms
lie between $0$ and $C_1d^i$. Iterating from $L_{N-h}\asymp d^N$ down to a fixed
level $i_1$ gives $L_{i_1}\asymp(dm)^N$, by a geometric sum. At the finitely
many levels $i<i_1$ we have $L_i=m_iL_{i+1}+O(1)$, where $m_i\ge1$ is the order
of $D(x_i,\cdot)$ at $0$, for small nonzero inputs. So
$L_0=-\log|h(s)-F_0|\asymp(dm)^N\asymp R_N^\beta$.
\end{proof}

The lower bound holds only on the radii $R_N$. It is compatible with the exact
returns of Lemma~\ref{cen:lem:return}.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Entireness and \eqref{cen:eq:asym} are Lemma~\ref{cen:lem:leaf}. Part (i) is
Lemma~\ref{cen:lem:asym} together with the translation case. Parts (ii), (iii)
and (iv) are Lemmas~\ref{cen:lem:values}, \ref{cen:lem:crit}, \ref{cen:lem:acc}
and~\ref{cen:lem:return}. Part (v) is Lemma~\ref{cen:lem:rate}, and the
statement about $m>1$ is Lemma~\ref{cen:lem:m}.
\end{proof}
\section{Inverse monodromy}\label{sec:monodromy}

We prove Theorem~\ref{thm:E}. Here $p(T)=T^t$, \eqref{alg:eq:T} fails, and $h$ is
a logarithmic leaf at a mark $\alpha$. By Lemmas~\ref{cen:lem:crit}
and~\ref{cen:lem:acc} the set $S=\{F_0\}\cup\cB$ is closed and countable. The
loops considered here are loops in the plane of the marked value $y$. They are
different from the loops of the center, which shift $s$ by $2\pi i$.

\subsection{Path lifting and the tree of prefixes}
\begin{lemma}\label{mon:lem:lift}
Every local inverse of $h$ at a point $y_*\notin S$ continues analytically along
every path in $\C\setminus S$ starting at $y_*$.
\end{lemma}

\begin{proof}
Let $\gamma:[0,1]\to\C\setminus S$ be a path and suppose the lift $s(\tau)$
exists for $\tau<\tau_1$ but not at $\tau_1$. If $s(\tau)$ has a finite cluster
point $s^*$ as $\tau\to\tau_1$, then $h(s^*)=\gamma(\tau_1)\notin S$, so $s^*$ is
not a critical point, and $h$ maps a neighborhood $U$ of $s^*$ biholomorphically
onto a disc about $\gamma(\tau_1)$. A tail of $\gamma$ stays in this disc, and a
lift that visits $U$ there must follow the inverse of $h|_U$ by uniqueness of
lifts, so it continues past $\tau_1$. Otherwise $s(\tau)\to\infty$, and
$\gamma(\tau_1)$ is a finite asymptotic value of $h$ outside $S$, which
contradicts Lemma~\ref{cen:lem:asym}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}(i)]
The path lifting is Lemma~\ref{mon:lem:lift}. Fix $n$ and $y_*\notin S$. Since
$Q_n(y_n(s))=h(s)$, the map $s\mapsto y_n(s)$ sends $h^{-1}(y_*)$ to
$Q_n^{-1}(y_*)$. It is surjective, because the tail $y_n$ takes every value by
Lemma~\ref{cen:lem:values}. It intertwines continuation, since continuing $s$
along a path continues $y_n(s)$ along the same path through $Q_n$. By the chain
rule the finite critical values of $Q_n$ are the points $Q_{j+1}(c)$ with
$c\in\Crit P_j$ and $j<n$, which lie in $S$. A loop at $y_*$ avoiding these
finitely many values can be replaced, in its homotopy class in their complement,
by a polygonal loop avoiding $S$. Indeed, once a vertex is fixed outside $S$,
the next vertices for which the segment meets a given point of $S$ form a set of
planar measure zero, and $S$ is countable. So every monodromy permutation of
$Q_n$ over $y_*$ is induced by a loop in $\C\setminus S$, and by Lemma
\ref{mon:lem:lift} and the intertwining it is attained on $h^{-1}(y_*)$.

If $y_n(s)=y_n(s')$ for all $n$, then $s$ and $s'$ have the same marked
history, hence the same center history by Proposition~\ref{his:prop:interp}.
Then $e^{(s-s')/t^n}=1$ for all $n$, which forces $s=s'$. So the action of the
loops on $h^{-1}(y_*)$ is faithfully represented on the rooted tree of marked
prefixes.
\end{proof}

Surjectivity at every finite level does not mean that a single leaf realizes
every infinite path of the tree.

\subsection{A small loop at the normalized value}
Now let $P=T^t+R(z)$ with $R\in\Qbar[z]$, $R(0)=0$, $0<\alpha<1$ and
$r_j=R(x_j)>0$ for all $j$. Identity \eqref{alg:eq:T} fails, since by
\eqref{alg:eq:Bcand} it would force $B=0$ and $R=0$. Each $P_j(T)=T^t+r_j$ is
strictly increasing on $[0,\infty)$. Its only finite critical point is $0$, with
critical value $r_j$. Put $b_j=Q_{j+1}(0)=Q_j(r_j)$. Then
$b_{j+1}=Q_{j+1}(r_{j+1})>Q_{j+1}(0)=b_j$, and $b_j\to F_0$. So $\cB=\{b_j\}$ is a
strictly increasing sequence of positive numbers, and the finite critical values
of $Q_n$ are $b_0,\dots,b_{n-1}$. All tails have the same properties.

\begin{proof}[Proof of Theorem~\ref{thm:E}(ii)]
Fix $N\ge1$ and $\delta_N$ with $F_0-b_N<\delta_N<F_0-b_{N-1}$, and let $D_N$ be the
open disc of radius $\delta_N$ about $F_0$. Its closure contains no critical value
of $Q_N$, so the $t^N$ inverse branches of $Q_N$ are univalent on a neighborhood
of $\overline{D_N}$ and have disjoint images. Let $w_N$ be the branch with
$w_N(F_0)=F_N$. It maps $D_N\cap\mathbb R$ to positive reals. Take a radius
$\delta'$ with $F_0-b_N<\delta'<\delta_N$, the loop $\partial D(F_0,\delta')$ traversed
positively, and the basepoint $y_*=F_0+\delta'$, which is not in $S$.

The finite critical values of the tail $Q_{N,N+k}$ are $Q_{N,j+1}(0)$ for
$N\le j<N+k$. They are positive, and $Q_N$ maps them to $b_j\in D(F_0,\delta')$, so
they equal $w_N(b_j)$ and lie in $w_N(D_N)$. Over the image of every other
branch the tail polynomial is unramified on a simply connected domain, so the
loop fixes every subtree below depth $N$ except the one below the vertex
$w_N(y_*)$. The curve $w_N(\partial D(F_0,\delta'))$ is a Jordan curve enclosing
all finite critical values of $Q_{N,N+k}$. So the monodromy of $Q_{N,N+k}$ along
it equals the monodromy along a large circle, which is a single cycle of length
$t^k$, the local degree at infinity. This holds for one loop at every depth $k$
at once.

The children of a vertex at depth $j$ are the $t$ roots of
$T^t=y_j-r_j$. Multiplication by $e^{2\pi i/t}$ permutes them cyclically and
commutes with continuation, so every loop acts on the children of each vertex by
a rotation. Hence the local group on the subtree through $k$ further levels lies
in the iterated wreath product of $k$ copies of $C_t$. We show equality by
induction on $k$. Passing from $k$ to $k+1$ levels, take a small loop about
$b_{N+k}$, joined to $y_*$ by a path in $D_N\setminus S$. The composite
$Q_{N+k}$ is unramified over $b_{N+k}$, and exactly one of its preimages, namely
$r_{N+k}$, is the critical value of the new step $P_{N+k}$. This parent lies in
the subtree below $w_N(y_*)$. Around the small loop $y_{N+k}-r_{N+k}$ winds once
about $0$ at that parent, and stays away from $0$ at the others. So the loop
rotates the children of one parent by a full $t$-cycle and fixes all other
vertices at depth $N+k+1$. Conjugating by powers of the boundary loop, which acts
transitively on the depth $N+k$ vertices of the subtree, gives independent
rotations at all parents. This is the kernel of the restriction to $k$ levels,
and the induction is complete.

Finally take compatible basepoints and connecting paths along the real ray
$y>F_0$. As $N$ grows, the selected vertices are the positive branches, with
limits $F_1,F_2,\dots$, and the supports are nested. They select the normalized
marked history as a limit of prefixes. By Proposition~\ref{his:prop:interp} it
comes only from the zero center, so no finite $s$ realizes it.
\end{proof}

\begin{example}\label{mon:ex:matched}
For all $d,t\ge2$ and $0<\alpha<1$, compare
\[
  P_1=z+T^t,\qquad P_2=z-z^{dt}+T^t,\qquad P_3=z+(T-z^d)^t.
\]
The laws $P_1$ and $P_2$ satisfy the hypotheses of Theorem~\ref{thm:E}(ii),
since $x_j>0$ and $x_j-x_j^{dt}>0$. So they have the same finite groups, nested
supports and orbit lengths, up to identification of the trees. Both have $m=1$
and the same exponent $\beta=\log d/\log(dt)$ in Theorem~\ref{thm:D}(v), because
$F(z)=z+O(z^2)$ and the recentered coefficient is $b_1(z)=tF(z^d)^{t-1}\ne0$. The
law $P_2$ has the polynomial section $F=z$. For $P_1$ the degree bound of
Theorem~\ref{thm:A} is $C=0$, so a polynomial section would be constant, which is
impossible. Hence $F$ is transcendental for $P_1$. The law $P_3$ is a
translation, $P_3(z,T+z^d)=T^t+z$, with $F=z$ and $h=\alpha+e^s$. It has no
critical values and no return to $F_0$.
\end{example}

So the monodromy data of Theorem~\ref{thm:E} do not detect a polynomial section.
Equal finite groups and nested supports do not mean that the critical values are
equal as functions of $\alpha$, and indeed they differ for $P_1$ and $P_2$.
Section~\ref{sec:positions} uses the positions of the critical values.
\section{A rank estimate at one mark}\label{sec:rank}

This section proves a lower bound for the transcendence degree of the values at
one algebraic mark of a tuple of functions that satisfy a polynomial transition
in the root direction. It is an interpolation determinant in the style of the
full independence theorem for triangular systems \cite[Theorem~2.18]{MT},
whose proof is in \cite[\S7.4]{MT}. Two features of the applications in
Section~\ref{sec:positions} require changes. The transitions have rational
coefficients, and the numerical locus at the late mark is described by an
explicit lift rather than by a transported relation. The level degree $t^n$ of
the lift is paid once, because every late coordinate is a rational expression in
one terminal scalar and the initial tuple.

Throughout, $k\subset\C$ is a number field, $q\in k[z]$ with $q(0)\ne0$, and
$k[z]_{(q)}$ denotes the ring of rational functions whose denominators are powers
of $q$. For a width vector $h=(h_0,h_1)$ with $h_0\ge h_1\ge0$ let
$\mathcal P(h)\subset\C[z,Y_1,\dots,Y_r]$ be the span of the monomials $z^iY^\nu$
with $i\le h_0$ and $|\nu|\le h_1$, let $\mathcal P_k(h)$ be its part over $k$,
and put $B(h)=\max(1,h_0)\max(1,h_1)^r$. These are the boxes of \cite[\S7.2]{MT}
for a system with one block.

\subsection{Zero estimate and Taylor spanning for rational transitions}
\begin{lemma}\label{rk:lem:boxes}
Let $D\ge2$ and let $f=(f_1,\dots,f_r)\in k[[z]]^r$ satisfy
$f(z)=\Phi(z,f(z^D))$ with $\Phi\in k[z]_{(q)}[Y]^r$. Assume that
$z,f_1,\dots,f_r$ are algebraically independent over $\C$. Put
$\gamma(z)=(z,f(z))$.
\begin{enumerate}
\item The map $\Psi(z,Y)=(z,\Phi(z,Y))$, regular on $D(q)$, is dominant, and
there is a nonzero $B_0\in k[z,Y]$ divisible by $q$ such that
$\Psi^{-1}(D(B_0))\to D(B_0)$ is finite.
\item There is $C_B\ge1$ with $\ord_0H(\gamma)\le C_BB(h)$ for every width
vector $h$ and every nonzero $H\in\mathcal P(h)$.
\item There is $c_1\in(0,1]$ such that for every width vector $h$ and every
integer $1\le M\le1+c_1B(h)$ the map $\mathcal P_k(h)\to k[[z]]/(z^M)$,
$H\mapsto H(\gamma)\bmod z^M$, is surjective.
\end{enumerate}
\end{lemma}

For $q=1$ the system is a triangular system over $z^D$ with one block, and the
three statements are the finiteness lemma \cite[Lemma~7.6]{MT}, the zero
estimate in boxes \cite[Theorem~7.5]{MT} and the Taylor spanning in boxes
\cite[Proposition~7.8]{MT}. Their proofs use the polynomiality of $\Phi$ at
three places only: the finiteness of $\Psi$ in \cite[Lemma~7.6]{MT}, the
transport of equations in Step~4 of the contact induction
\cite[Proposition~7.7]{MT}, and the transport of varieties and points in its
Step~6. We give the changes at
these places. Everything else in those proofs uses only the germ $\gamma$ and
the independence of $z,f_1,\dots,f_r$.

\begin{proof}
(1) The coordinates of $\gamma_1(z)=(z,f(z^D))$ are algebraically independent
over $\C$. Indeed, if $R(z,f(z^D))=0$ with $R\ne0$, then
$\prod_{\zeta^D=1}R(\zeta z,Y)=\tilde R(z^D,Y)$ is a nonzero polynomial vanishing
at $(z^D,f(z^D))$, so $\tilde R(z,f(z))=0$. Since $\Psi(\gamma_1)=\gamma$, a
polynomial $H$ with $H\circ\Psi=0$ satisfies $H(\gamma)=0$, so $H=0$. Thus
$\Psi^*$ is injective and $\Psi$ is dominant, and $k(z,Y)$ is a finite extension
of $\Psi^*k(z,Y)$. Each of $z,Y_1,\dots,Y_r,1/q$ satisfies a monic equation with
coefficients in $\Psi^*(k[z,Y][1/B_0])$ for a suitable nonzero $B_0$, which we
may take divisible by $q$. Since $\Psi^*q=q$, the function $\Psi^*B_0$ is
divisible by $q$, and $k[z,Y][1/\Psi^*B_0]$, the coordinate ring of
$\Psi^{-1}(D(B_0))$, is generated by these elements over
$\Psi^*(k[z,Y][1/B_0])$. So it is finite.

Let $\kappa_0$ be such that $q(z)^{\kappa_0}B_0(\Psi(z,Y))$ is a polynomial. The
product
\[
  \prod_{\zeta^D=1}q(\zeta z)^{\kappa_0}B_0\bigl(\Psi(\zeta z,Y)\bigr)
\]
is invariant under $z\mapsto\zeta z$, hence equals $G_0(z^D,Y)$ for a nonzero
$G_0\in k[z,Y]$, and $e_0=\ord_0G_0(\gamma)$ is finite. This replaces the
polynomial $G_0$ of \cite[Lemma~7.6]{MT}.

(2) Write $\Phi=\tilde\Phi/q^\kappa$ with $\tilde\Phi\in k[z,Y]^r$ of degrees at
most $c_P$ in $z$ and in $Y$.

\emph{Transport of equations} (Step~4 of \cite[Proposition~7.7]{MT}). Let $H\in\mathcal P(\lfloor uh\rfloor)$ and put
$E=\lfloor uh_1\rfloor$. Then
\[
  q(z)^{\kappa E}H\bigl(z,\Phi(z,Y)\bigr)=\sum_{l=0}^{D-1}z^lH_l(z^D,Y)
\]
with $H_l\in\mathcal P(\lfloor T_0uh\rfloor)$, where $T_0=1+c_P+\kappa\deg q$.
Indeed a monomial $z^iY^\nu$ of $H$ becomes
$z^iq^{\kappa(E-|\nu|)}\tilde\Phi^\nu$, of degree at most
$uh_0+\kappa\deg q\,uh_1+c_Puh_1\le T_0uh_0$ in $z$ and at most $c_Puh_1$ in $Y$.
Substituting $Y=f(z^D)$ gives
$q(z)^{\kappa E}H(\gamma)=\sum_lz^l(H_l(\gamma))(z^D)$. Since $q(0)\ne0$, the
left side has the order of $H(\gamma)$, and the orders of the terms on the right
are distinct modulo $D$. So $\ord H_l(\gamma)\ge(\ord H(\gamma)-D+1)/D$, as in
the polynomial case. The constant $T_0$ replaces the constant $T$ of
that step.

\emph{Transport of varieties} (Step~6 of \cite[Proposition~7.7]{MT}, with $D(q)$
in place of affine space). Let $C$ be the component chosen in that step. There $z$ is not constant on $C$, and the closeness
$c(C)$ of $C$ to $\gamma$ exceeds $e_0$. Let
$C'=\{(z,Y):(z^D,Y)\in C\}$. If the $H_l$ vanish on $C$, then
$q^{\kappa E}\cdot(H\circ\Psi)$ vanishes on $C'$, so $H\circ\Psi$ vanishes on
$C'\cap D(q)$. No component $C''$ of $C'$ lies in $\{q=0\}$, since $z$ is not
constant on $C''$. As in the polynomial case $G_0$ does not vanish on $C$, so
the factor $q(z)^{\kappa_0}B_0(\Psi(z,Y))$ does not vanish identically on any
$C''$. So $C''\cap D(q)\cap\Psi^{-1}(D(B_0))$ is a nonempty open subset of
$C''$, its image is closed in $D(B_0)$ of the same dimension by (1), and the
closure $Z'$ of $\Psi(C''\cap D(q))$ is irreducible of dimension $\dim C$. So
if $H\in\mathcal P(\lfloor uh\rfloor)$ has all $H_l$ vanishing on $C$, then $H$
vanishes on $Z'$. With Step~4 of \cite[Proposition~7.7]{MT} this gives
$Z'\subset V_u$, the set of that step.

\emph{Transport of points} (also in Step~6). Let $(v(z),Y(z))$ be a point of $C$ with
coordinates in the valuation ring $\mathcal O$ of the Puiseux field and
closeness $l$ to $\gamma$. Write $v(z^D)=z^D(1+w)$ and $x=z(1+w)^{1/D}$. The
point $\xi=(x,Y(z^D))$ lies on a component $C''$ of $C'$. Since $x$ has positive
order, $q(x)$ is a unit of $\mathcal O$, so $\xi\in D(q)$, and
$\Psi(\xi)=(x,\Phi(x,Y(z^D)))$ has coordinates in $\mathcal O$. The coefficients
of $\Phi$ are power series in $z$, because $q(0)\ne0$. So the coordinates of
$\Psi(\xi)-\gamma$ have order at least
$\min(\ord(x-z),\ord(Y(z^D)-f(z^D)))$, exactly as in the polynomial case. With
these three changes the contact induction and the proof of the zero estimate go
through unchanged, with $D$ in place of $d$, and give (2).

(3) The proof of \cite[Proposition~7.8]{MT} uses only the zero estimate
(2) and linear algebra over $k$. It applies verbatim.
\end{proof}

For polynomial transitions, such as the state used for Theorem~\ref{thm:F}(F1),
one may cite \cite[Theorem~7.5 and Proposition~7.8]{MT} directly.

\subsection{The estimate}
Let $f=(f_1,\dots,f_r)$ be algebraically independent over $\C(z)$, with
coefficients in $k$. Let $\alpha\in k$ with $0<|\alpha|<1$, put $x_n=\alpha^{d^n}$,
$L=d^n$, $\rho=\log_dt$ and $\theta=\rho/(1+\rho)$, and let $n$ run through the
multiples of a fixed period $m\ge1$. Consider the hypotheses:
\begin{enumerate}
\item[(R1)] $f(z)=\Phi(z,f(z^{d^m}))$ with $\Phi\in k[z]_{(q)}[Y]^r$, $q(0)\ne0$.
\item[(R2)] For every $b$ there is a power series $D_b\in k[[z]]$ with
$D_b(0)\ne0$ such that the series $D_bz^if^\nu$, $0\le i\le3b$, $|\nu|\le b$,
are analytic on the open unit disc at every place of $k$, integral outside a
finite set $S$ of finite places independent of $b$, and satisfy
$\log^+|D_bz^if^\nu|_{v,e^{-u}}\le Cbu^{-\rho}$ for $0<u\le1$ at the places in
$S$ and the archimedean places. Here $|g|_{v,e^{-u}}$ is the Gauss norm at
radius $e^{-u}$ at a finite place and the maximum on $|z|=e^{-u}$ at an
archimedean one. Moreover $|D_b(x_n)|\ge c>0$ at the given embedding whenever
$b\le L$.
\item[(R3)] Let $s=\trdeg_{\Qbar}\Qbar(f(\alpha))$. For all large $n$ and $b$
there is a subspace $\Xi_{n,b}$ of the space of linear forms on the monomials
$Y^\nu$, $|\nu|\le b$, defined over a fixed number field $F\supset k$, of
dimension $O(t^nb^s)$, whose complex extension contains the evaluation form
$Y^\nu\mapsto f(x_n)^\nu$, and which is spanned over $\Qbar$ by forms of
projective height $O(bL)$.
\end{enumerate}

\begin{theorem}\label{rk:thm:rank}
Under (R1), (R2) and (R3),
\[
  r-s\le\rho(1+r\theta).
\]
\end{theorem}

No comparison of $\rho$ with $1$ is assumed.

\begin{proof}
Suppose $r-s>\rho(1+r\theta)$, choose $\rho/(r-s)<a<1/(1+r\theta)$, and let
$b=\lfloor L^a\rfloor$. Take the columns $z^iY^\nu$ with $0\le i\le3b$ and
$|\nu|\le b$, and $M=\lfloor c_2b^{r+1}\rfloor$ with $c_2$ small enough that
$M\le c_1B(2b,b)$. Consider the rows
\[
  T_\mu(H)=[z^\mu]D_b(z)H(\gamma)\quad(\mu<M),\qquad
  E_\xi(z^iY^\nu)=x_n^i\xi(Y^\nu)\quad(\xi\in\Xi_{n,b}).
\]
The evaluation $E(H)=H(x_n,f(x_n))$ is a complex combination of the $E_\xi$, and
$E=D_b(x_n)^{-1}\sum_{\mu\ge0}x_n^\mu T_\mu$ entrywise.

\emph{Independence.} The rows $T_0,\dots,T_{M-1}$ and $E_{\xi_1},\dots,E_{\xi_e}$,
for a basis $\xi_1,\dots,\xi_e$ of $\Xi_{n,b}$, are linearly independent over
$\C$. Indeed, let $\sum c_\mu T_\mu+E_\xi=0$ with $\xi$ in the complex extension.
For $H\in\mathcal P(2b,b)$ the product $(z-x_n)H$ is a combination of the columns
and $E_\xi((z-x_n)H)=0$. By Lemma~\ref{rk:lem:boxes}(3) with $D=d^m$, the series
$H(\gamma)$ fill $\C[[z]]/(z^M)$, and multiplication by $D_b(z)(z-x_n)$ is
bijective there. So all $c_\mu$ vanish, and then $\xi(Y^\nu)=E_\xi(Y^\nu)=0$ for
all $\nu$. Choose $M+e$ columns on which these rows have a nonzero minor $\Delta$.
Its entries lie in $F$, so $\Delta$ is a nonzero element of $F$.

\emph{Local bounds.} Put $u=(b/M)^{1/(1+\rho)}$ and $\Lambda=b^{1-\theta}M^\theta$, so
that $Mu=bu^{-\rho}=\Lambda$. At a place in $S$ or an archimedean place, Cauchy's
inequality at radius $e^{-u}$ and (R2) bound every entry of $T_\mu$ by
$\exp(\mu u+Cbu^{-\rho})$, hence by $\exp((1+C)\Lambda)$. At the other
finite places the entries are integral. The Laplace expansion along the last
$e$ rows gives
$|\Delta|_v\le\prod_\mu\|T_\mu\|_v\cdot\|E_{\xi_1}\wedge\dots\wedge E_{\xi_e}\|_v$,
with Euclidean norms at archimedean places and maximum norms at finite places.

At the given embedding we do better. Let $o_1=E/\|E\|$ and extend it to an
orthonormal basis $o_1,\dots,o_e$ of the complex span of the $E_{\xi_j}$. Then
$\Delta=\det(a_{jl})\Delta'$, where $E_{\xi_j}=\sum_la_{jl}o_l$,
$|\det(a_{jl})|=\|E_{\xi_1}\wedge\dots\wedge E_{\xi_e}\|$, and $\Delta'$ is the
minor of $T_0,\dots,T_{M-1},o_1,\dots,o_e$ on the same columns. Replacing $o_1$
by $(\|E\|D_b(x_n))^{-1}\sum_{\mu\ge M}x_n^\mu T_\mu$ does not change
$\Delta'$. The entry of $E$ at the monomial $1$ is $1$, so $\|E\|\ge1$, and
$|D_b(x_n)|\ge c$. With the same $u$, the new row has entries at most
$2|x_n|^Me^{(1+C)\Lambda}$ for large $n$. By Hadamard's inequality,
\[
  \log|\Delta|\le\sum_{\mu<M}\log\|T_\mu\|
  +\log\|E_{\xi_1}\wedge\dots\wedge E_{\xi_e}\|
  -ML\log\frac1{|\alpha|}+O(\Lambda+\log b).
\]

\emph{The product formula.} The span of the rows $E_\xi$ is defined over $F$,
and its height is at most $h(\Xi_{n,b})+e(3b\,h(x_n)+\log(3b+1))$, as in the
proof of the full independence theorem in \cite[\S7.4]{MT}. Since $\Xi_{n,b}$ is spanned
over $\Qbar$ by forms of height $O(bL)$, wedging an independent subset gives
$h(\Xi_{n,b})=O(ebL)$, and this height does not depend on the choice of basis.
Summing the local bounds over all places with the product formula gives
\begin{equation}\label{rk:eq:main}
  ML\ll M\Lambda+ebL+M\log b,
\end{equation}
with constants depending only on the fixed data. Now $M\asymp b^{r+1}$ and
$e=O(t^nb^s)=O(L^\rho b^s)$, so $ebL/(ML)=O(L^\rho b^{s-r})\to0$ because
$a(r-s)>\rho$. Also $\Lambda\asymp b^{1+r\theta}=o(L)$ because $a(1+r\theta)<1$.
This contradicts \eqref{rk:eq:main}.
\end{proof}

\subsection{The arithmetic row space}
Both applications construct the space of (R3) in the same way, from all lifts of
algebraic points of the locus of the initial values.

\begin{proposition}\label{rk:prop:rows}
Let $f$ and $\alpha$ be as above, let $W\subset\mathbb A^r$ be the Zariski
closure over $\Qbar$ of the point $f(\alpha)$, of dimension $s$, and let $Y$ be
a polynomial function of degree one on $\mathbb A^r$. Let $F\supset k$ be a number field over which
$W$ is defined, and assume:
\begin{enumerate}
\item there are $A_j,B_j\in F$ with $B_j\ne0$ such that, with
$P_j(T)=A_j+B_jT^t$ and $Q_{i,n}=P_i\circ\dots\circ P_{n-1}$, the terminal scalar
$V_n\in\C$ satisfies $Q_{0,n}(V_n)=Y(f(\alpha))$;
\item $Y(f(\alpha))\ne Q_{0,j}(0)$ for $1\le j\le n$;
\item $f(x_n)=R_n(V_n,f(\alpha))$ for rational functions $R_n$ over $F$ with a
common denominator $\Delta_n$, $\Delta_n(V_n,f(\alpha))\ne0$, of degree $O(t^n)$
in $V$ and $O(1)$ in the coordinates of $W$;
\item for every algebraic $w\in W$ of height at most a fixed bound, and every $V$
with $Q_{0,n}(V)=Y(w)$ and $\Delta_n(V,w)\ne0$, the point $R_n(V,w)$ has height
$O(L)$.
\end{enumerate}
Then (R3) holds.
\end{proposition}

\begin{proof}
Let $\Omega\subset W$ be the open set where $Y\ne Q_{0,j}(0)$ for $1\le j\le n$,
and $X_n=\{(V,w):w\in\Omega,\ Q_{0,n}(V)=Y(w)\}$. The polynomial $Q_{0,n}$ has
degree $T=t^n$ and nonzero constant leading coefficient. Its derivative at $V$
is a nonzero constant times $\prod_{j\ge1}Q_{j,n}(V)^{t-1}$, and $Q_{j,n}(V)=0$
would give $Y=Q_{0,j}(0)$. So $X_n\to\Omega$ is finite and \'etale, and free with
basis $1,V,\dots,V^{T-1}$. Let $X_n^\circ=X_n\cap\{\Delta_n\ne0\}$. By (2) and
(3) the point $(V_n,f(\alpha))$ lies in $X_n^\circ$.

Let $\Xi_{n,b}$ be the span of the forms $Y^\nu\mapsto R_n(P)^\nu$ over all
algebraic points $P\in X_n^\circ$. It is stable under $\mathrm{Gal}(\Qbar/F)$,
hence defined over $F$. Since it is defined over $\Qbar$, its complex
annihilator is spanned by forms with algebraic coefficients. Such a form
$\sum\lambda_\nu Y^\nu$ annihilating $\Xi_{n,b}$ gives a regular function $\sum\lambda_\nu R_n^\nu$ on $X_n^\circ$ vanishing
at all algebraic points, hence everywhere, in particular at $(V_n,f(\alpha))$.
So the complex extension of $\Xi_{n,b}$ contains the evaluation form at
$f(x_n)$.

Multiply all monomials by $\Delta_n^b$. The functions $\Delta_n^bR_n^\nu$ are
polynomials of degree $O(bT)$ in $V$ and $O(b)$ in $w$. Reducing them modulo
$Q_{0,n}(V)-Y$ gives polynomials of degree less than $T$ in $V$ whose
coefficients have degree $O(b)$ in $w$, since each reduction trades $T$ powers
of $V$ for one factor $Y$. Their restrictions to $X_n$ span a space of dimension
at most $T$ times the value of the Hilbert function of $W$ at $O(b)$, which is
$O(Tb^s)$. This bounds $\dim\Xi_{n,b}$.

Finally, choose a finite linear projection $\pi:W\to\mathbb A^s$ defined over
$F$. The points of $\mathbb A^s$ whose coordinates are roots of unity are
Zariski dense, and their preimages in $W$ have uniformly bounded height, since
they are roots of fixed monic equations. These preimages are dense in $W$,
because $\pi$ is finite and surjective, and they remain dense in $\Omega$. Their
lifts are dense in $X_n$, because a finite \'etale map is open, and so their
lifts in $X_n^\circ$ are dense there. The forms of these lifts therefore span
$\Xi_{n,b}$, by the annihilator argument above. By (4) they have projective
height $O(bL)$. When $s=0$ one uses the point $f(\alpha)$ itself.
\end{proof}
\section{Arithmetic of the critical positions}\label{sec:positions}

We prove Theorem~\ref{thm:F}. In this section $P=T^t+R(z)$ is additive, so the
normalized solution satisfies $F(z)=R(z)+F(z^d)^t$, $F(0)=0$, and $\alpha$ is
real with $0<\alpha<1$ and $R(x_i)>0$ for all $i$. As in
Section~\ref{sec:monodromy}, $P_i(T)=R(x_i)+T^t$, and the critical values of the
logarithmic leaves are the \emph{positions}
\[
  C_{0,n}=Q_{0,n}(0),\qquad\text{more generally}\quad C_{i,n}=Q_{i,n}(0),
\]
with $C_{i,i}=0$ and $C_{i,n}=R(x_i)+C_{i+1,n}^t$. They increase strictly to
$F_i=F(x_i)$ as $n\to\infty$, and they are algebraic numbers when $\alpha$ is
algebraic. Every number constructed below is a limit of explicit expressions in
these positions. The positions at the mark $\alpha$ alone recover the whole
array, since
\[
  R(x_i)=C_{i,i+1},\qquad C_{i+1,n}=\bigl(C_{i,n}-C_{i,i+1}\bigr)^{1/t}
\]
with nonnegative roots. This uses the depths of the positions and $t$.

\subsection{Two numbers from the gaps}
Assume now that $R(z)=zg(z)$ with $g\in\Qbar[z]$ and $g=1+O(z^{dt-1})$, and that
$g(x_j)>0$ for all $j$. Put $U=F/z$, so that $U=g+z^{dt-1}U(z^d)^t$, and write
$U_j=U(x_j)$. Let
\[
  c_{i,n}=C_{i,n}/x_i,\qquad c_n=c_{0,n},\qquad
  l_j=t^j\alpha^{(dt-1)(d^j-1)/(d-1)},\qquad c=\frac{t-1}2,
\]
and
\[
  K(z)=\prod_{j\ge1}U(z^{d^j})^{t-1},\qquad
  A(z)=\sum_{j\ge1}\frac{K(z^{d^j})/U(z^{d^j})-1}{l_j(z)},\qquad
  l_j(z)=t^jz^{(dt-1)(d^j-1)/(d-1)}.
\]
Note that $l_j=l_j(\alpha)=\prod_{i<j}tx_i^{dt-1}$.

\begin{proposition}\label{pos:prop:gaps}
With $K_j=K(x_j)$, we have $K(\alpha)>0$ and
\begin{equation}\label{pos:eq:gaps}
  K(\alpha)=\lim_{n\to\infty}\frac{t(c_{n+1}-c_n)}{l_n},\qquad
  cA(\alpha)=\lim_{n\to\infty}\Bigl(\frac{K(\alpha)}{c_{n+1}-c_n}-\frac t{l_n}
  -c\sum_{j=1}^{n-1}\frac1{l_j}\Bigr).
\end{equation}
\end{proposition}

The second formula subtracts an increasing number of divergent terms from the
reciprocal gaps and keeps the finite remainder. The subtraction uses only
$\alpha$, $d$, $t$ and the first limit.

\begin{proof}
Put $V_i=K_i/U_i$, $w_i=(U_i-c_{i,n})/K_i$ and $\phi(v)=(1-(1-v)^t)/(tv)$, with
$\phi(0)=1$. Since $c_{i,n}=g(x_i)+x_i^{dt-1}c_{i+1,n}^t$ and
$K_i=U_{i+1}^{t-1}K_{i+1}$,
\[
  w_i=tx_i^{dt-1}w_{i+1}\,\phi(V_{i+1}w_{i+1}),
\]
because $U^t-(U-\epsilon)^t=tU^{t-1}\epsilon\,\phi(\epsilon/U)$ and
$\epsilon/U_{i+1}=V_{i+1}w_{i+1}$. All $V_iw_i$ lie in $[0,1]$, and $V_nw_n=1$
since $c_{n,n}=0$. On $[0,1]$ we have $1/\phi(v)=1+cv+O(v^2)$, and the $V_i$ are
positive and bounded. Dividing the recursion by $l_{i+1}=l_itx_i^{dt-1}$ and
taking reciprocals gives
\[
  \frac1{l_iw_i}=\frac1{l_{i+1}w_{i+1}}+\frac{cV_{i+1}}{l_{i+1}}
  +O\Bigl(\frac{w_{i+1}}{l_{i+1}}\Bigr),\qquad
  \frac1{l_{n-1}w_{n-1}}=\frac{tV_n}{l_n},
\]
the last because $\phi(1)=1/t$. Telescoping from $i=0$, where $l_0=1$ and
$1/w_0=K_0/(U_0-c_n)$,
\[
  \frac{K_0}{U_0-c_n}=\frac{tV_n}{l_n}+c\sum_{j=1}^{n-1}\frac{V_j}{l_j}
  +O\Bigl(\sum_{j=1}^{n-1}\frac{w_j}{l_j}\Bigr).
\]
For $j<n$ we have $c_{j,n}\ge g(x_j)$ and $U_j-g(x_j)=x_j^{dt-1}U_{j+1}^t$, so
$w_j=O(x_j^{dt-1})$ uniformly, and each fixed $w_j$ tends to $0$. Also
$V_j-1=O(x_j^{dt-1})$, and
\[
  \frac{x_j^{dt-1}}{l_j}=t^{-j}\alpha^{(dt-1)((d-2)d^j+1)/(d-1)}\le t^{-j}.
\]
Dominated convergence, also for $d=2$, shows that the error term tends to $0$,
that $t(V_n-1)/l_n\to0$, and that $c\sum_{j<n}(V_j-1)/l_j\to cA(\alpha)$. This is
the second formula with $U_0-c_n$ in place of the gap. Since the ratios
$l_{j+1}/l_j$ tend to $0$, the sum of the $1/l_j$ for $j<n$ is $o(1/l_n)$, so
$U_0-c_n\sim K_0l_n/t$. Replacing $U_0-c_n$ by the gap $c_{n+1}-c_n$ changes the
reciprocal by $O(l_{n+1}/l_n^2)=O(x_n^{dt-1}/l_n)=o(1)$. This proves both
formulas.
\end{proof}

For the control $g=1-z^{dt-1}$ we have $F=z$, so $U=1$, $K=1$ and $A=0$.

\subsection{Periodic products}
Return to a general $R\in\Qbar[z]$ with lowest term $r_0z^\ell$, $\ell\ge1$. Let
$B\in\Qbar[z]$ have the same lowest term, with $B(x_i)\ne0$ for all $i$, and put
$U=F/B$. The choice $B=r_0z^\ell$ is always possible. Define
\begin{equation}\label{pos:eq:M}
  M_i[B]=\lim_{n\to\infty}\frac{C_{i,n+1}-C_{i,n}}
  {B(x_n)^t\prod_{j=i+1}^{n-1}tB(x_j)^{t-1}}.
\end{equation}

\begin{lemma}\label{pos:lem:M}
The limit \eqref{pos:eq:M} exists and equals $\prod_{j>i}U(x_j)^{t-1}$. For a
periodic sequence $w=(w_j)_{j\ge1}$ of nonnegative integers put
$D_w(z)=\prod_{j\ge1}U(z^{d^j})^{w_j}$. Then
\[
  \prod_{j\ge1}\bigl(M_{j-1}[B]/M_j[B]\bigr)^{w_j}=D_w(\alpha)^{t-1}.
\]
\end{lemma}

\begin{proof}
Since $C_{j,n}=R(x_j)+C_{j+1,n}^t$ and $C_{n,n+1}-C_{n,n}=R(x_n)$,
\[
  C_{i,n+1}-C_{i,n}=R(x_n)^t\prod_{j=i+1}^{n-1}\delta_j,
\]
where $\delta_j=\sum_{k<t}a^kb^{t-1-k}$ is the divided difference of $T^t$ at
$a=C_{j,n+1}$ and $b=C_{j,n}$. Both lie between $R(x_j)$ and $F_j$, and
$R/B$ and $F/B$ are $1+O(z)$. So $\delta_j/(tB(x_j)^{t-1})=1+O(x_j)$ uniformly in
$n$, and it tends to $U(x_j)^{t-1}\ne0$ for each fixed $j$. Also
$R(x_n)/B(x_n)\to1$. Dominated convergence gives the first claim, and the
second follows from $M_{j-1}/M_j=U(x_j)^{t-1}$.
\end{proof}

So the numbers $D_w(\alpha)^{t-1}$ are products, over infinitely many levels, of
ratios measured from the positions at the one mark $\alpha$. At an algebraic mark
each finite position is algebraic, but an infinite product need not lie in the
field of its factors.

\begin{lemma}\label{pos:lem:free}
If $F$ is not a polynomial and $w_1,\dots,w_k$ are periodic weights that are
linearly independent over $\Q$, then $F,D_{w_1},\dots,D_{w_k}$ are
algebraically independent over $\C(z)$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:A}, applied to the zero history, $F$ is transcendental. A
monomial in the $D_{w_i}$ is $D_w$ with $w=\sum e_iw_i$, and distinct exponent
vectors give distinct weights. Suppose there is a relation
$\sum_{e\in E}c_e(z,F)D_{w_e}=0$ with coefficients in $\C(z,F)$, and take one
with the least number of terms. It has at least two terms. Let $H$ be a multiple
of a common period of the $w_i$, put $V=F(z^{d^H})$ and
$Q_{j,H}(z,T)=P^{[H-j]}(z^{d^j},T)$, so that $F(z^{d^j})=Q_{j,H}(z,V)$. Then
\[
  D_w(z)=\prod_{j=1}^H\Bigl(\frac{Q_{j,H}(z,V)}{B(z^{d^j})}\Bigr)^{w_j}D_w(z^{d^H}).
\]
The shifted relation $\sum c_e(z^{d^H},V)D_{w_e}(z^{d^H})=0$ is still a shortest
relation over $\C(z,V)$. Indeed, the shifted functions are series in
$z^{d^H}$, and $\C(z,V)=\bigoplus_{l<d^H}z^l\C(z^{d^H},V)$ because $V$ is
transcendental over $\C(z)$, so a shorter relation would split according to
the exponents modulo $d^H$. Substituting $F=Q_{0,H}(z,V)$ and the displayed
product into the original relation gives a second relation with the same
support. Two shortest relations with the same support are proportional.
Comparing two of their terms gives a nonzero $S\in\C(z,T)$, a nonzero periodic
integer weight $m$ independent of $H$, and a nonzero $c_H\in\C(z)$ with
\begin{equation}\label{pos:eq:div}
  S(z^{d^H},V)=S\bigl(z,Q_{0,H}(z,V)\bigr)\,c_H(z)\prod_{j=1}^HQ_{j,H}(z,V)^{m_j},
\end{equation}
an identity in the transcendental $V$.

The polynomials $Q_{j,H}(z,\cdot)$ for distinct $j$ have no common zero over an
algebraic closure of $\C(z)$: for $j<j'$ a common zero would make the nonempty
truncation $Q_{j,j'}(z,0)$ vanish, while its value at $\alpha$ is $C_{j,j'}>0$.
The critical positions $C_{0,j}(z)=Q_{0,j}(z,0)$ are distinct, since they
increase strictly at $\alpha$. Fix $j$ with $m_j\ne0$ such that $C_{0,j}(z)$ is
neither a zero nor a pole of $S(z,\cdot)$. At every zero $V^*$ of
$Q_{j,H}(z,\cdot)$ we have $Q_{0,H}(z,V^*)=Q_{0,j}(z,0)=C_{0,j}(z)$. So the right
side of \eqref{pos:eq:div} has zeros or poles of total multiplicity at least
$|m_j|t^{H-j}$, while the left side has bounded degree in $V$. Letting $H\to\infty$
gives a contradiction.
\end{proof}

The moving critical positions enter here: each new position contributes a
divisor that no fixed rational function can absorb.

\subsection{Functional freedom of the gap function}
\begin{proposition}\label{pos:prop:UKA}
In the setting of Proposition~\ref{pos:prop:gaps}, if $F$ is not a polynomial,
then $U$, $K$ and $A$ are algebraically independent over $\C(z)$.
\end{proposition}

\begin{proof}
The sum defining $A$ converges near $0$, and $A=O(z^{(d-1)(dt-1)})$. Write
$\sigma H(z)=H(z^d)$, $T=\sigma U$ and $J=\sigma K$. Then
\begin{equation}\label{pos:eq:rec}
  U=g+z^{dt-1}T^t,\qquad K=T^{t-1}J,\qquad \sigma A=tz^{dt-1}A+1-J/T,
\end{equation}
the last because $l_{j+1}(z)=tz^{dt-1}l_j(z^d)$. With $B=z$ we have
$K=D_w^{t-1}$ for the constant weight $w=(1,1,\dots)$, so $U$ and $K$ are
algebraically independent over $\C(z)$ by Lemma~\ref{pos:lem:free}.

Suppose $A$ is algebraic over $M=\C(z,U,K)$, of degree $\delta$, and let
$R_A(z,U,K)$ be its trace divided by $\delta$. Applying $\sigma$, the
element $\sigma A$ has degree $\delta$ over $\sigma M=\C(z^d,T,J)$, and also over
$\C(z,T,J)$, because the series $T$, $J$, $\sigma A$ lie in $\C[[z^d]]$ and a
shorter relation over $\C(z,T,J)$ would split according to the exponents modulo
$d$. Its normalized trace there is $R_A(z^d,T,J)$. By \eqref{pos:eq:rec}, $M$ is a
subfield of $\C(z,T,J)$, and $A$ is an affine function of $\sigma A$ over
$\C(z,T,J)$. So $A$ also has degree $\delta$ over $\C(z,T,J)$, its normalized
trace there is $R_A(z,U,K)$, and
\[
  R_A(z^d,T,J)=tz^{dt-1}R_A\bigl(z,g+z^{dt-1}T^t,T^{t-1}J\bigr)+1-J/T.
\]
Here $T$ and $J$ are independent variables over $\C(z)$. Take the constant term
of the Laurent expansion in $J$ at $J=0$. It is a rational function
$r\in\C(z,U)$, and
\[
  r(z^d,T)=tz^{dt-1}r\bigl(z,g+z^{dt-1}T^t\bigr)+1.
\]
Comparing rational degrees in $T$ gives $\deg r=t\deg r$, so $r=r(z)$. Comparing
orders at $z=0$ excludes a pole, and then $r(0)=1$. The coefficient of
$z^{dt-1}$ is $0$ on the left, since $d\nmid dt-1$, and $tr(0)=t$ on the right.
This contradiction proves that $A$ is transcendental over $\C(z,U,K)$.
\end{proof}

The constant $1$ in the recursion for $A$, which comes from the subtraction in
\eqref{pos:eq:gaps}, is what prevents a rational trace.

\subsection{Values at one algebraic mark}
\begin{proof}[Proof of Theorem~\ref{thm:F}(F1)]
The formulas are Proposition~\ref{pos:prop:gaps}, and part (a) is
Proposition~\ref{pos:prop:UKA}. For part (b), consider the state
\[
  Y_1=\frac{U-1}{z^{dt-1}},\qquad Y_2=\frac{K-1}{z^{dt-1}},\qquad
  Y_3=\frac{KA}{z^{dt-1}}.
\]
With $T=1+z^{d(dt-1)}\sigma Y_1$ and $J=1+z^{d(dt-1)}\sigma Y_2$, the relations
\eqref{pos:eq:rec} become
\begin{equation}\label{pos:eq:state}
\begin{aligned}
  Y_1&=\frac{g-1}{z^{dt-1}}+T^t,\qquad
  Y_2=\frac{T^{t-1}J-1}{z^{dt-1}},\\
  Y_3&=\frac{z^{(d-2)(dt-1)}}t\Bigl(T^{t-1}\sigma Y_3+T^{t-2}J(\sigma Y_2-\sigma Y_1)\Bigr).
\end{aligned}
\end{equation}
The quotients are polynomials in $z$ and $\sigma Y$, because $g-1$ is divisible
by $z^{dt-1}$ and $T^{t-1}J-1$ by $z^{d(dt-1)}$. So \eqref{pos:eq:state} is a
triangular system over $z^d$ with polynomial coefficients over a number field and
own degrees $t,1,1$. Its Jacobian is triangular with diagonal entries
$tz^{d(dt-1)}T^{t-1}$, $z^{(d-1)(dt-1)}T^{t-1}$ and $z^{(d-2)(dt-1)}T^{t-1}/t$,
which are nonzero polynomials in the state for every $z\ne0$. The functions $U$,
$K$ and $KA$ are holomorphic on the unit disc. For $KA$ this holds because
$K(z)/U(z^{d^j})$ is a product of powers $U(z^{d^i})^{t-1}$ and
$U(z^{d^j})^{t-2}$, and the series converges locally uniformly. So $Y_1,Y_2,Y_3$
are holomorphic on the disc, agree there with the continuation given by
\eqref{pos:eq:state}, and their values at $\alpha$ are given by the products and
the sum in \eqref{pos:eq:gaps}. Since $K(0)=1$, the functions $z,Y_1,Y_2,Y_3$
are algebraically independent over $\C$ exactly when $U,K,A$ are algebraically
independent over $\C(z)$, which is part (a). Since $\alpha$ is algebraic and
$K(\alpha)>0$, the values $Y(\alpha)$ generate the same field over $\Qbar$ as
$F(\alpha),K(\alpha),A(\alpha)$.

We verify the hypotheses of Theorem~\ref{rk:thm:rank} for $f=(Y_1,Y_2,Y_3)$ with
period $m=1$ and $q=1$. (R1) is \eqref{pos:eq:state}. For (R2) take $D_b=1$. The Taylor
coefficients lie in a fixed number field and are integral outside a finite set of
places, by the polynomial recursion. At the remaining places, with Gauss norms or
maxima on $|z|=e^{-u}$, the first equation gives
$\log^+|Y_1|_{e^{-u}}\le t\log^+|Y_1|_{e^{-du}}+O(1)$, and iterating down to a
fixed radius gives $O(u^{-\rho})$. The second and third equations are linear in
$\sigma Y_2$ and $\sigma Y_3$, so the corresponding bounds add $O((d^ju)^{-\rho})$
at each step, and the geometric sums are again $O(u^{-\rho})$. For (R3) we apply
Proposition~\ref{rk:prop:rows} with the degree one function
$U_0=1+\alpha^{dt-1}Y_1$ and the terminal scalar $V=U_n$. The steps are
$U_j=g(x_j)+x_j^{dt-1}U_{j+1}^t$, of the form required, and with
$A_j=A(x_j)$
\[
  K_j=K_0\Big/\prod_{h=1}^jU_h^{t-1},\qquad
  A_{j+1}=tx_j^{dt-1}A_j+1-K_{j+1}/U_{j+1}.
\]
These express the state at $x_n$ rationally in $V$ and the state at $\alpha$, with
a common denominator dividing a power of $K_0\prod_{h=1}^nU_h$, of degree
$O(t^n)$ in $V$ and $O(1)$ in the initial state. The condition $U_0\ne c_{0,j}$
holds because the positions increase strictly, and the denominators are positive
at the actual point. For algebraic lifts over initial points of bounded height,
$th(U_{j+1})\le h(U_j)+O(d^j)$, so $h(U_j)=O(d^j)$. The products for $K_j$ cost
$O(d^j)$ in height and the affine step for $A_{j+1}$ costs $O(d^{j+1})$, so the
state at $x_n$ has height $O(d^n)$. Theorem~\ref{rk:thm:rank} gives
\[
  3-s\le\rho\Bigl(1+\frac{3\rho}{1+\rho}\Bigr).
\]
If $s\le1$, this says $4\rho^2-\rho-2\ge0$. So $s\ge2$ when $4\rho^2-\rho-2<0$,
for instance for $(d,t)=(7,4)$, where $\rho=\log4/\log7$. For $d=t=2$ the bound
gives $s\ge1$.

If $2\rho^2<1$, apply the full independence theorem for triangular systems
\cite[Theorem~2.18]{MT} to \eqref{pos:eq:state}, with the definition of
triangular systems in \cite[Definition~2.17]{MT}. Its condition \cite[(2.4)]{MT}
reads $\rho(\rho+\rho)<1$, that is $2\rho^2<1$, because only the first block has
own degree greater than $1$. Its other hypotheses were verified above: holomorphy on the disc,
algebraic independence of $z,Y_1,Y_2,Y_3$, and dominance at every nonzero input.
So $s=3$.
\end{proof}

For the pure forcing $g=1$ the law is not a polynomial section, since the
degree bound of Theorem~\ref{thm:A} is $C=0$. Table~\ref{pos:tab:F1} records what
the theorem gives at an algebraic mark.

\begin{table}[ht]
\centering
\begin{tabular}{llp{6.2cm}}
law & $\trdeg_{\Qbar}\Qbar(F(\alpha),K(\alpha),A(\alpha))$ & consequence\\
\hline
$g=1$, $(d,t)=(8,4)$ & $3$ & full independence\\
$g=1$, $(d,t)=(7,4)$ & at least $2$ & if $F(\alpha)\in\Qbar$, then $K(\alpha)$ and $A(\alpha)$ are algebraically independent\\
$g=1$, $d=t=2$ & at least $1$ & if $F(\alpha)\in\Qbar$, one of $K(\alpha),A(\alpha)$ is transcendental\\
$g=1-z^{dt-1}$ & $0$ & $F(\alpha)=\alpha$, $K(\alpha)=1$, $A(\alpha)=0$
\end{tabular}
\caption{What Theorem~\ref{thm:F}(F1) gives at an algebraic mark $\alpha\in(0,1)$.}\label{pos:tab:F1}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:F}(F2)]
The recovery of the array was shown at the beginning of this section, and the
limits are Lemma~\ref{pos:lem:M}. Part (a) is Lemma~\ref{pos:lem:free}.

(b) Let $m$ be a common period of the weights, put $Y=F/(r_0z^\ell)$ and
$B_*=B/(r_0z^\ell)$, a polynomial with $B_*(0)=1$. Then
$Y=R/(r_0z^\ell)+r_0^{t-1}z^{\ell(dt-1)}Y(z^d)^t$ is a polynomial transition, and
\[
  D_w(z)=\prod_{j=1}^m\Bigl(\frac{Y(z^{d^j})}{B_*(z^{d^j})}\Bigr)^{w_j}
  D_w(z^{d^m}).
\]
Expressing $Y(z^{d^j})$ through $Y(z^{d^m})$, the tuple $f=(Y,D_{w_1},\dots,D_{w_k})$
satisfies (R1) with period $m$ and $q=\prod_{j=1}^mB_*(z^{d^j})$, and it is
algebraically independent by part (a). For (R2), write $D_w=N_w/E_w$ with
$N_w=\prod_jY(z^{d^j})^{w_j}$ and $E_w=\prod_jB_*(z^{d^j})^{w_j}$. Both are
holomorphic on the disc with constant term $1$, and we take
$D_b=(\prod_iE_{w_i})^b$. Then $D_b(x_n)=1+O(bx_{n+1})$, which is bounded below
for $b\le L$. The Taylor coefficients lie in a fixed number field and are
integral outside a fixed finite set of places. At the other places,
$\log^+|Y|_{e^{-u}}=O(u^{-\rho})$ by the recursion, and summing over $d^ju$, with
$\log^+|Y|_{e^{-d^ju}}=O(e^{-d^ju})$ for large $d^ju$, gives
$O(u^{-\rho})$ for $N_w$ and $E_w$. So the columns cost $O(bu^{-\rho})$. For (R3)
apply Proposition~\ref{rk:prop:rows} with the degree one function
$F(\alpha)=r_0\alpha^\ell Y(\alpha)$, the steps $F_j=R(x_j)+F_{j+1}^t$ and the
terminal scalar $V=F_n$, for $n$ a multiple of $m$. Then
\[
  D_{w_i}(x_n)=D_{w_i}(\alpha)\prod_{j=1}^n\Bigl(\frac{B(x_j)}{Q_{j,n}(V)}\Bigr)^{w_{i,j}},
\]
with denominators that are nonzero on the open set of
Proposition~\ref{rk:prop:rows} and of degree $\sum_jt^{n-j}w_{i,j}=O(t^n)$. For
lifts of bounded-height points, $th(F_{j+1})\le h(F_j)+O(d^j)$ gives
$h(F_j)=O(d^j)$, and the products cost $O(d^n)$. Theorem~\ref{rk:thm:rank} gives
(b).

(c) Take the indicators $w_i$ of the residue classes $i$ modulo $k$. Dropping
$F(\alpha)$ from (b) loses at most one, which gives
$(k+1)(1-\rho^2/(1+\rho))-\rho-1$. For $d=t=2$ this is $(k-3)/2$.

(d) If $F$ is a polynomial, then $B=F$ is admissible, $U=1$, and all products are
$1$. If $F$ is not a polynomial, then for every admissible $B$ the bound in (c)
tends to infinity with $k$ when $\rho^2/(1+\rho)<1$, that is, when
$\rho<(1+\sqrt5)/2$.

(e) Let $F$ be nonpolynomial and $F(\alpha)$ algebraic. For $\rho<1$ and one
nonzero weight $w$, (b) with $r=2$ gives a transcendence degree at least
$2-\rho-2\rho^2/(1+\rho)>0$, so $D_w(\alpha)$ is transcendental. For $\rho=1$ and
the indicators of the even and odd indices, (b) with $r=3$ gives at least
$1/2$, so one of the two products is transcendental.
\end{proof}

\begin{remark}\label{pos:rem:scope}
The products use infinitely many limits at one mark. No step commutes a Galois
action with a limit, and no estimate says that an algebraic $F(\alpha)$ makes
$K(\alpha)$, $A(\alpha)$ or a product algebraic. The full independence for
$2\rho^2<1$ rests on \cite[Theorem~2.18]{MT}. Nothing is claimed for
laws with several critical points. The threshold $(1+\sqrt5)/2$ in (d) comes from
the quadratic $\rho^2-\rho-1$, which also gives the golden-ratio threshold for
arithmetic interpolation in \cite[Theorems~A and~B]{G1}. Neither result depends on the other.
\end{remark}
\section{Questions}\label{sec:questions}

The following questions are open.

\begin{question}\label{q:two-ends}
Does $\cA_0\cap\Phi_\alpha^{-1}(\cA_\alpha)=\cE\cap\cA_0$ hold for all $d,t\ge2$
and every algebraic $\alpha$ with $0<|\alpha|<1$?
\end{question}

This is Theorem~\ref{thm:B} without the condition $d>t^6$. For $P=z+T^t$ the set
$\cE$ is empty, and the zero history lies in $\cA_0$. So a positive answer
contains the transcendence of $F(\alpha)$ for the normalized solution of
$F(z)=z+F(z^d)^t$ at every algebraic $\alpha$, which \cite[Theorem~1.2]{MT}
proves for $d>t^{\sqrt2}$. It also asserts that no nonperiodic center history
can have algebraic values at both ends.

\begin{question}\label{q:which}
For $F(z)=z+F(z^7)^4$ and an algebraic $\alpha\in(0,1)$, Theorem~\ref{thm:F}
shows that at least two of $F(\alpha),K(\alpha),A(\alpha)$ are algebraically
independent. Which of the three can be algebraic?
\end{question}

\begin{question}\label{q:curves}
Does the classification of algebraic curves in the endpoint set
(Theorem~\ref{thm:C}) hold when $p$ is not conjugate to a power map?
\end{question}

The proof of Theorem~\ref{thm:C} uses the power map in two places: all roots
continue along loops avoiding the zeros and poles of the center, and the local
argument of Section~\ref{sec:unit} reads the denominators of the exponents of a
power. Lemma~\ref{cur:lem:loop} and the case of constant centers hold for every
monic $p$.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol
and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Adamczewski19}
Boris Adamczewski, \emph{{Mahler's method}}, Doc. Math. \textbf{Extra Vol.
  Mahler Selecta} (2019), 95--122.

\bibitem{Becker93}
Paul-Georg Becker, \emph{{Transcendence of the values of functions satisfying
  generalized {M}ahler type functional equations}}, J. Reine Angew. Math.
  \textbf{440} (1993), 111--128.

\bibitem{BB93}
Paul-Georg Becker and Walter Bergweiler, \emph{{Transcendency of local
  conjugacies in complex dynamics and transcendency of their values}},
  Manuscripta Math. \textbf{81} (1993), 329--337.

\bibitem{BB95}
\bysame, \emph{{Hypertranscendency of conjugacies in complex dynamics}}, Math.
  Ann. \textbf{301} (1995), 463--468.

\bibitem{BombieriGubler}
Enrico Bombieri and Walter Gubler, \emph{{Heights in {D}iophantine Geometry}},
  New Mathematical Monographs, vol.~4, Cambridge University Press, Cambridge,
  2006.

\bibitem{EremenkoLyubich92}
Alexandre~E. Eremenko and Mikhail~Yu. Lyubich, \emph{{Dynamical properties of
  some classes of entire functions}}, Ann. Inst. Fourier (Grenoble) \textbf{42}
  (1992), 989--1020.

\bibitem{Greuel}
Bernd Greuel, \emph{{Algebraic independence of the values of {Mahler} functions
  satisfying implicit functional equations}}, Acta Arith. \textbf{93} (2000),
  1--20.

\bibitem{Jones13}
Rafe Jones, \emph{{Galois representations from pre-image trees: an arboreal
  survey}}, Publications Math{\'e}matiques de Besan{\c{c}}on. Alg{\`e}bre et
  Th{\'e}orie des Nombres (2013), 107--136.

\bibitem{Kubota77}
K.~K. Kubota, \emph{{On the algebraic independence of holomorphic solutions of
  certain functional equations and their values}}, Math. Ann. \textbf{227}
  (1977), 9--50.

\bibitem{G1}
Sean Litsey, \emph{{A golden-ratio threshold for arithmetic interpolation}},
  Hexagon 2612.11813, 2026.

\bibitem{Litsey04497}
\bysame, \emph{{A {L}indemann-type measure for {B}{\"o}ttcher values}}, Hexagon
  2612.04497, 2026.

\bibitem{MT}
\bysame, \emph{{Algebraic independence of values of nonlinear {M}ahler towers
  at every place}}, Hexagon 2612.07039, 2026.

\bibitem{Litsey05010}
\bysame, \emph{{Ax--Schanuel for inverse B{\"o}ttcher coordinates: pairs,
  curves and inputs that leave the disk}}, Hexagon 2612.05010, 2026.

\bibitem{Mahler69}
Kurt Mahler, \emph{{Remarks on a paper by W. Schwarz}}, J. Number Theory
  \textbf{1} (1969), 512--521.

\bibitem{MNS}
Alice Medvedev, Khoa~D. Nguyen, and Thomas Scanlon, \emph{{Skew-invariant
  curves and the algebraic independence of {Mahler} functions}},
  \href{https://arxiv.org/abs/2203.05083}{arXiv:2203.05083}, 2022.

\bibitem{MedvedevScanlon14}
Alice Medvedev and Thomas Scanlon, \emph{{Invariant varieties for polynomial
  dynamical systems}}, Ann. of Math. (2) \textbf{179} (2014), 81--177.

\bibitem{Nekrashevych05}
Volodymyr Nekrashevych, \emph{{Self-Similar Groups}}, Mathematical Surveys and
  Monographs, vol. 117, American Mathematical Society, Providence, RI, 2005.

\bibitem{Nguyen13}
Khoa~D. Nguyen, \emph{{Algebraic independence of local conjugacies and related
  questions in polynomial dynamics}}, Proc. Amer. Math. Soc. \textbf{143}
  (2015), 1491--1499.

\bibitem{Nguyen21}
\bysame, \emph{{Transcendence of polynomial canonical heights}}, Math. Ann.
  \textbf{387} (2023), 1--15.

\bibitem{Nishioka82}
Kumiko Nishioka, \emph{{On a problem of Mahler for transcendency of function
  values}}, J. Austral. Math. Soc. Ser. A \textbf{33} (1982), 386--393.

\bibitem{Nishioka90acta}
\bysame, \emph{{On an estimate for the orders of zeros of Mahler type
  functions}}, Acta Arith. \textbf{56} (1990), 249--256.

\bibitem{Nishioka96}
\bysame, \emph{{Mahler Functions and Transcendence}}, Lecture Notes in
  Mathematics, vol. 1631, Springer, Berlin, 1996.

\bibitem{Pakovich}
Fedor Pakovich, \emph{{Polynomial semiconjugacies, decompositions of
  iterations, and invariant curves}}, Ann. Sc. Norm. Super. Pisa Cl. Sci. (5)
  \textbf{17} (2017), 1417--1446,
  \href{https://arxiv.org/abs/1505.06351}{arXiv:1505.06351}.

\bibitem{Pink13}
Richard Pink, \emph{{Profinite iterated monodromy groups arising from quadratic
  polynomials}}, \href{https://arxiv.org/abs/1307.5678}{arXiv:1307.5678}, 2013.

\bibitem{Sadahiro}
Atsuo Sadahiro, \emph{{Sharp local recovery of a tail coefficient from finitely
  many critical-value gaps}}, Hexagon 2612.06391, 2026.

\bibitem{Saleh26}
Sina Saleh, \emph{{Bialgebraic geometry of {B}{\"o}ttcher coordinates}},
  \href{https://arxiv.org/abs/2606.24553}{arXiv:2606.24553}, 2026.

\bibitem{Topfer95acta}
Thomas T{\"o}pfer, \emph{{Algebraic independence of the values of generalized
  {Mahler} functions}}, Acta Arith. \textbf{70} (1995), 161--181.

\bibitem{Topfer98}
\bysame, \emph{{Zero order estimates for functions satisfying generalized
  functional equations of {Mahler} type}}, Acta Arith. \textbf{85} (1998),
  1--12.

\bibitem{Xie22}
Junyi Xie, \emph{{Algebraicity criteria, invariant subvarieties and
  transcendence problems from arithmetic dynamics}}, Peking Math. J. \textbf{7}
  (2024), 345--398.

\bibitem{Zannier98}
Umberto Zannier, \emph{{On a functional equation relating a {L}aurent series
  $f(x)$ to $f(x^m)$}}, Aequationes Math. \textbf{55} (1998), 15--43.

\bibitem{Zorin13}
Evgeniy Zorin, \emph{{Algebraic independence and normality of the values of
  {M}ahler's functions}},
  \href{https://arxiv.org/abs/1309.0105}{arXiv:1309.0105}, 2013.

\end{thebibliography}
\end{document}